\documentclass[11pt]{amsart}
\usepackage{fullpage}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{Navy}{RGB}{30, 70, 235}
\definecolor{Green}{RGB}{0, 128, 0}
\IfFormatAtLeastTF{2026-06-01}{%
  \newcommand{\newsharedtheorem}[2]{\newtheorem{#1}[theorem]{#2}}%
}{%
  \usepackage{aliascnt}
  \newcommand{\newsharedtheorem}[2]{%
    \newaliascnt{#1}{theorem}%
    \newtheorem{#1}[#1]{#2}%
    \aliascntresetthe{#1}}%
}
\usepackage{algorithm}
\usepackage{algpseudocode}
\usepackage[colorlinks=true,citecolor=Green,linkcolor=Navy,urlcolor=blue]{hyperref}
\makeatletter
\renewcommand{\theHALG@line}{\arabic{algorithm}.\arabic{ALG@line}}
\makeatother
\usepackage[nameinlink,noabbrev]{cleveref}

\newtheorem{theorem}{Theorem}[section]
\newsharedtheorem{lemma}{Lemma}
\newsharedtheorem{proposition}{Proposition}
\newsharedtheorem{corollary}{Corollary}
\theoremstyle{definition}
\newsharedtheorem{definition}{Definition}
\theoremstyle{remark}
\newsharedtheorem{remark}{Remark}

\numberwithin{equation}{section}

\crefname{equation}{}{}
\crefname{theorem}{Theorem}{Theorems}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{Definition}{Definitions}
\crefname{algorithm}{Algorithm}{Algorithms}
\crefname{remark}{Remark}{Remarks}
\crefname{section}{Section}{Sections}
\crefname{subsection}{Section}{Sections}
\crefname{enumi}{}{}

\newcommand{\eps}{\varepsilon}
\newcommand{\E}{\mathbb{E}}
\newcommand{\RR}{\mathbb{R}}
\DeclareMathOperator{\cl}{cl}
\DeclareMathOperator{\NBC}{NBC}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\Fl}{Fl}
\DeclareMathOperator{\Tr}{Tr}
\newcommand{\Lat}{\mathcal{L}}          
\newcommand{\Hy}{\mathcal{H}}           
\newcommand{\Co}{\mathcal{K}}           
\newcommand{\Ord}{\mathcal{I}_{\mathrm{ord}}}
\newcommand{\Bset}{\mathcal{B}}
\newcommand{\Tset}{\mathcal{T}}
\newcommand{\Vsp}{\mathcal{V}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\minus}{\setminus}
\allowdisplaybreaks

\title[Counting NBC bases in soft-quadratic oracle complexity]{A soft-quadratic independence-oracle FPRAS for no-broken-circuit bases}
\author{}
\date{}

\begin{document}

\begin{abstract}
Let $M$ be a matroid of rank $r$ on $n$ elements given by an independence oracle.
We give a fully polynomial randomised approximation scheme for the number $b(M)$ of no-broken-circuit bases of $M$ using
\begin{align*}
  O\!\left(n+nr\log(r+1)\log\!\left(2+\frac{nr}{\eps}\right)\eps^{-2}\log\frac{2}{\delta}\right)
\end{align*}
independence-oracle calls in the worst case for relative error $\eps\in(0,1]$ and failure probability $\delta\in(0,1)$, and in particular $\widetilde O(n^2\eps^{-2}\log(1/\delta))$ oracle calls.
Ordinary computation and random-bit complexity are polynomial in $n$, $1/\eps$, and $\log(1/\delta)$.
The algorithm simulates annealing along a geometric corank-fugacity schedule by running a non-reversible birth-and-death queue on a single ordered independent tuple.
Each step locates the first prefix spanning a requested element by binary search in $O(\log(r+1))$ oracle queries and never tests the no-broken-circuit condition.
To analyse this process without a global mixing-time bound, we intertwine it with a Markov chain on complete flags of flats, embed the flag chain into Euclidean basis-pair spaces where its generator becomes self-adjoint, and prove a variance bound for flat projections via pair-space compression and a Poincar\'e inequality on the lattice of flats.
\end{abstract}

\maketitle

\section{Introduction}

Let $M$ be a matroid of rank $r$ on a finite ground set $E$ of size $n$ equipped with a linear order $\prec$.
A \emph{broken circuit} of $M$ is a circuit with its least element under $\prec$ removed, and a subset of $E$ is \emph{no-broken-circuit} (NBC) if it contains no broken circuit.
The NBC subsets form a pure simplicial complex, the \emph{broken-circuit complex}~\cite{Whi32,Bry77,Bjo92}, whose facets are the set $\NBC(M)$ of \emph{NBC bases}.
Let $b(M)=|\NBC(M)|$.
When $M$ has a loop, the empty set is a broken circuit and $b(M)=0$.
When $M$ is loopless, $b(M)$ is positive, independent of the chosen linear order $\prec$, and satisfies
\begin{align*}
  b(M)=(-1)^r\mu_M(\varnothing,E)=T_M(1,0),
\end{align*}
where $\mu_M$ is the M\"obius function of the lattice of flats $\Lat(M)$ and $T_M$ is the Tutte polynomial~\cite{Rot64,Bry77,BO92}.
For the cycle matroid of a connected loopless multigraph $G$, the invariant $b(M)$ counts the acyclic orientations of $G$ with a unique source at a prescribed vertex~\cite[Theorem~7.3]{GZ83}.
Over the complex numbers, $\NBC(M)$ also indexes the standard basis of the top-degree component of the Orlik--Solomon algebra~\cite{OS80}.

Exact computation of $b(M)$ is $\#\mathbf{P}$-hard even for graphic matroids~\cite{Lin86,JVW90}, motivating approximate counting in the independence-oracle model, where an algorithm accesses $M$ solely by querying whether subsets of $E$ are independent.
For the set of \emph{all} bases of a matroid ($T_M(1,1)$), Anari, Liu, Oveis Gharan and Vinzant~\cite{ALOV24} proved rapid mixing of the basis-exchange walk via Lorentzian polynomials~\cite{BH20} and local-to-global variance contraction on simplicial complexes~\cite{KO20,AL20,GM20}, with optimal mixing bounds established in~\cite{CGM21,ALOVV21}.
Evaluating $T_M(x,y)$ along $y=0$ lies outside the Lorentzian regime $y\ge1$~\cite{BH20,ALOV24}, and finding a fully polynomial randomised approximation scheme (FPRAS) for $T_G(1,0)$ and for the number $T_G(2,0)$ of acyclic orientations of a graph~\cite{Sta73} was a long-standing open problem~\cite{AFW94,OW02,Bor04,BCT10}.
Abdolazimi, Lindberg and Oveis Gharan~\cite{ALO23} initiated the study of approximate counting for $\NBC(M)$.
They showed that simplicial links of the broken-circuit complex can have exponentially small spectral gap, and that approximating the number of NBC bases containing a prescribed set or weighted by an external field is $\mathbf{NP}$-hard.
See also Leake, Lindberg and Oveis Gharan~\cite{LLO25} for related walks on flags of flats.

In the independence-oracle model, testing whether a candidate basis exchange preserves the NBC condition requires checking circuits across elements outside the current independent set.
Such direct NBC transitions take $\Omega(n)$ oracle calls per step, leading to cubic or higher query complexity when combined with simulated annealing or deletion reductions~\cite{SVV09,GLYYZ26}.
Our main result gives an FPRAS for $b(M)$ using $\widetilde O(n^2)$ independence-oracle calls in the worst case.

\begin{theorem}\label{thm:main}
There is a fully polynomial randomised approximation scheme for the number of NBC bases of a matroid given by an independence oracle.
More precisely, given a matroid $M$ of rank $r$ on $n$ elements via an independence oracle, rational $0<\eps\le1$, and $0<\delta<1$, \Cref{alg:fpras} returns a rational estimate $\widehat b$ satisfying
\begin{align*}
  \Pr\bigl[(1-\eps)b(M)\le\widehat b\le(1+\eps)b(M)\bigr]\ge1-\delta
\end{align*}
using at most
\begin{align*}
  O\!\left(n+nr\log(r+1)\log\!\left(2+\frac{nr}{\eps}\right)\eps^{-2}\log\frac{2}{\delta}\right)
\end{align*}
calls to the independence oracle in the worst case, together with $\mathrm{poly}(n,1/\eps,\log(1/\delta))$ bit operations and random bits.
\end{theorem}

Since $r\le n$, the query bound in \Cref{thm:main} is
\begin{align*}
  O\!\left(n^2\log(n+1)\log\!\left(2+\frac{n}{\eps}\right)\eps^{-2}\log\frac{2}{\delta}\right)
\end{align*}
in the worst case.
No simplicity, representability, or removal of parallel elements is needed, and loops and the empty matroid are handled exactly.

Via a cone construction on multigraphs and matroid duality, \Cref{thm:main} also gives FPRASes for acyclic orientations and for the dual Tutte evaluation $T_M(0,1)$.

\begin{corollary}\label{cor:consequences}
\begin{enumerate}[label=(\alph*)]
\item\label{it:cor-acyclic} There is an FPRAS for the number of acyclic orientations of a multigraph $G=(V,E)$, running in time polynomial in $|V|$, $|E|$, $1/\eps$, and $\log(1/\delta)$.
\item\label{it:cor-dual} Given a matroid $M$ of rank $r$ on $n$ elements by an independence oracle, $0<\eps\le1$, and $0<\delta<1$, there is an FPRAS for $T_M(0,1)$ using at most
\begin{align*}
  O\!\left(n^2+n^2(n-r)\log(n-r+1)\log\!\left(2+\frac{n(n-r)}{\eps}\right)\eps^{-2}\log\frac{2}{\delta}\right)
\end{align*}
independence-oracle calls in the worst case.
\end{enumerate}
\end{corollary}

\begin{proof}
We deduce~\ref{it:cor-acyclic} by reducing to a simple graph and adding a cone vertex, and~\ref{it:cor-dual} by simulating the independence oracle of the dual matroid $M^*$.

For~\ref{it:cor-acyclic}, let $G=(V,E)$ be a multigraph.
If $V=\varnothing$, return $1$, and if $G$ has a loop, return $0$.
In any acyclic orientation, parallel edges between the same two vertices must carry the same direction, since opposite directions form a directed two-cycle.
Deleting duplicate parallel edges in $O(|V|+|E|)$ time preserves the count, so we may assume $G$ is simple.
Form the cone $G^+$ by adding a vertex $v_*$ adjacent to every $u\in V$, giving a connected simple graph on $|V|+1$ vertices and $m'=|E|+|V|$ edges whose cycle matroid $M(G^+)$ has rank $|V|$.
Directing every cone edge $v_*u$ away from $v_*$ puts the acyclic orientations of $G$ in bijection with the acyclic orientations of $G^+$ having $v_*$ as unique source, whose number equals $b(M(G^+))$ by~\cite[Theorem~7.3]{GZ83}.
Each independence query on $M(G^+)$ tests forest acyclicity in $O(|V|+m')$ time, so \Cref{thm:main} yields~\ref{it:cor-acyclic}.

For~\ref{it:cor-dual}, the dual matroid $M^*$ on $E$ has rank function $r_{M^*}(S)=|S|-r+r_M(E\minus S)$ and rank $r(M^*)=n-r$.
Substituting $A=E\minus S$ into $T_M(x,y)=\sum_{A\subseteq E}(x-1)^{r-r_M(A)}(y-1)^{|A|-r_M(A)}$ gives $T_M(x,y)=T_{M^*}(y,x)$, and in particular
\begin{align*}
  T_M(0,1)=T_{M^*}(1,0)=\sum_{S\subseteq E:\,r_{M^*}(S)=r(M^*)}(-1)^{|S|-r(M^*)}.
\end{align*}
If $M^*$ has a loop $e$ (a coloop of $M$), then $r_{M^*}(S+e)=r_{M^*}(S)$ for all $S\subseteq E-e$, so pairing $S$ with $S+e$ cancels every term above and gives $T_M(0,1)=0=b(M^*)$.
If $M^*$ is loopless, then $T_{M^*}(1,0)=b(M^*)$ by \Cref{prop:nbc-char}\ref{it:nbc-tutte}.

Thus $T_M(0,1)=b(M^*)$ in all cases.
Compute $r=r_M(E)$ once by the greedy algorithm using $n$ independence queries to $M$.
Thereafter, a subset $S\subseteq E$ satisfies
\begin{align*}
  S\text{ is independent in }M^*\iff r_{M^*}(S)=|S|\iff r_M(E\minus S)=r,
\end{align*}
which can be tested greedily on $E\minus S$ in at most $n$ independence queries to $M$.
Applying \Cref{thm:main} to $M^*$ proves~\ref{it:cor-dual}.
\end{proof}

\subsection{Proof overview}

Suppose $M$ is loopless of rank $r\ge1$.
Rather than walking on $\NBC(M)$ directly, our algorithm anneals the NBC face partition function
\begin{align*}
  Z_M(z)=\sum_{I\text{ NBC in }M}z^{r-|I|}=\sum_{F\in\Lat(M)}b_Fz^{j_F}\qquad(z>0),
\end{align*}
where $b_F=b(M|F)$ and $j_F=r-r_M(F)$ is the corank of $F$ (\Cref{sec:prelim}).
At large fugacity $z_0=100n/\eps_0$, the empty set carries nearly all of $Z_M(z_0)$, whereas at small fugacity $z_*\le\eps_0/(100r)$, $Z_M(z_*)$ is within $e^{\eps_0/100}$ of $b(M)$ (\Cref{lem:endpoint-bounds}).
We sample and reweight $Z_M(z)$ through a Markov chain on \emph{ordinary} ordered independent tuples $T=(b_1,\dots,b_k)$ that never tests for broken circuits.
The proof of \Cref{thm:main} proceeds in six steps.
\begin{enumerate}
\item \emph{The ordered independent-tuple queue (\Cref{alg:queue-update,lem:queue-oracle,prop:queue-stationary}, \Cref{sec:queue}).} For an ordered independent tuple $T=(b_1,\dots,b_k)$ with prefix flats $F_i(T)=\cl_M(\{b_1,\dots,b_i\})$, the weight $\rho_z(T)=z^{r-k}/\prod_{i=1}^k|F_i(T)|$ has normalising constant $Z_M(z)$ and flat marginal $\pi_z(F)=b_Fz^{j_F}/Z_M(z)$.
A birth-and-death queue $Q_z$ preserves $\nu_z=\rho_z/Z_M(z)$ and updates $T$ in at most $1+\lceil\log_2r\rceil$ oracle calls by binary search on the prefix flats $F_i(T)$.
\item \emph{Intertwining with complete prefix flags (\Cref{lem:shadow-flag,lem:flag-intertwining}, \Cref{sec:queue}).} Under any distribution uniform on the ordered transversals of each complete flag $\mathcal F$, the queue $Q_z$ preserves conditional transversal uniformity.
Consequently, $Q_z$ intertwines with a Markov chain $K_z$ on complete flags of flats.
\item \emph{Self-adjoint basis-pair representation (\Cref{lem:pair-frame,lem:copying-overlap,lem:generator-intertwining}, \Cref{sec:pair-space}).} Mapping each flag $\mathcal F$ of $M|F$ to a normalised indicator vector $a_{\mathcal F}$ of ordered pairs of bases in $U_F=\RR^{\Bset(M|F)\times\Bset(M|F)}$ intertwines $n(I-K_z)$ with a self-adjoint operator $L_z$ on $\Vsp=\bigoplus_{F\in\Lat(M)}V_F$.
\item \emph{Variance bound for flat projections (\Cref{lem:cover-projection,cor:flat-source}, \Cref{sec:pair-space}).} Pair-space compression (\Cref{thm:compression}) and a Poincar\'e inequality on $\Lat(M)$ (\Cref{thm:flat-poincare}) bound the variance $\Var_{\pi_z}[m(u)]$ of the flat projections $m_F(u_F)=\langle u_F,\kappa_F\rangle/b_F$ by $\langle u,L_zu\rangle_z/Z_M(z)$.
\item \emph{Discrete simulated annealing (\Cref{lem:path-identities,prop:annealing-concentration,alg:fpras}, \Cref{sec:annealing}).} Along a geometric schedule $z_0>z_1>\dots>z_{k_*}$ driven by the lazy queue $P_{z_i}=\frac12(I+Q_{z_i})$, the square-root moment $\E[\sqrt{R_W}]$ reduces to a forward evolution $y_i=S_{z_i}y_{i-1}$ by contractions on $\Vsp$.
A discrete energy telescope controls the Hellinger drift in $k_*=\widetilde O(nr\eps^{-2})$ steps, proving \Cref{thm:main,cor:consequences}.
\item \emph{Hyperplane quadratic forms and compression (\Cref{thm:affine-positivity,cor:hyperplane-positivity}, \Cref{sec:hyperplane,sec:compression}).} An affine family $F_v(N)$ of hyperplane quadratic forms, built using Crapo's beta invariant~\cite{Cra67}, proves both $\Omega_N\succeq0$ (giving \Cref{thm:flat-poincare} via truncations of $M\oplus M$) and $\Gamma_N^{\mathrm{w}}\succeq0$ (closing the rank induction for \Cref{thm:compression}).
\end{enumerate}

Three main obstacles shape this argument.
First, although the spanned flat $F_k(T)$ has stationary law $\pi_z$ and determines the annealing weight through $r-k=j_{F_k(T)}$, the flat coordinate $F_k(T)$ is not Markov on its own: the rate at which a death moves $F_k(T)$ to a hyperplane $H\lessdot F_k(T)$ depends on the sizes of all layers $F_i(T)\minus F_{i-1}(T)$.
Passing to the full prefix flag $\Phi(T)=(F_0(T)<\dots<F_k(T))$ restores the Markov property, because every birth, death, and hold preserves uniformity of $T$ over the ordered transversals of $\Phi(T)$ (\Cref{lem:flag-intertwining}).

Second, both $Q_z$ and its induced flag chain $K_z$ are non-reversible, and vectors in $\Vsp$ carry internal flag variations orthogonal to $\kappa_F$ within each flat $F$.
Embedding flags into basis-\emph{pair} spaces $U_F$ resolves both issues.
In $K_z$, a death transition from $\mathcal F$ to its shadow $\mathcal F|H$ has rate proportional to the squared layer size $|L_j(\mathcal F)|^2$ (\Cref{lem:shadow-flag}).
Representing flags on ordered pairs of bases $(B,C)$ lets each coordinate supply one factor of $|L_j(\mathcal F)|$ under the adjoint of the isometric copying map $\iota_{F,H}$ (\Cref{lem:pair-frame}\ref{it:pf-copy}).
This makes $L_z$ self-adjoint, turning $\E[\sqrt{R_W}]$ into the symmetric vector inner product $\langle\psi_{z_{k_*}},y_{k_*}\rangle$ (\Cref{lem:path-identities}), while pair-space compression (\Cref{thm:compression}) projects away the components orthogonal to $\kappa_F$ inside each cover form $Q_F$ without loss (\Cref{lem:cover-projection}).

Third, proving \Cref{thm:flat-poincare,thm:compression} requires establishing positive semidefiniteness of both the unweighted hyperplane form $\Omega_N$ and the corank-weighted form $\Gamma_N^{\mathrm{w}}$.
Under deletion and contraction of an element $q$, $\Omega_N$ acquires a negative variance term $-V_q(N,u)$ between the hyperplane means of $N\minus q$ and $N/q$ (\Cref{lem:omega-dc}), whereas rooting at a single element destroys the symmetric corank weights needed by $\Gamma_N^{\mathrm{w}}$.
Introducing the element-weighted affine family $F_v(N)$ bridges the two (\Cref{sec:hyperplane}): because $F_v(N)$ is a linear combination of contraction forms $\Omega_{N/A}$, it is invariant under cut shifts $c^{(q)}$ (\Cref{lem:cut-invariance}).
When $v_q=0$, shifting along $c^{(q)}$ equalises the deletion and contraction means to kill $-V_q(N,u)$ (\Cref{lem:Fv-recursion}), and averaging over two elements of a circuit extends positivity to all $v\in[1,\infty)^{E(N)}$ (\Cref{thm:affine-positivity}).

\section{Preliminaries and the NBC partition function}\label{sec:prelim}

In this section we set up matroid operations and establish the combinatorial identities underlying $Z_M(z)$.
We record preservation of low-rank flats under truncation (\Cref{lem:truncation}), hyperplane pencils (\Cref{lem:pencil}), the M\"obius and cone identities for NBC counts (\Cref{lem:nbc-suffix,prop:nbc-char}), and the variance and endpoint bounds for $Z_M(z)$ (\Cref{lem:corank-var,lem:endpoint-bounds}).

\subsection{Matroids, flats, and hyperplane pencils}

For standard matroid terminology we refer to Oxley~\cite{Oxl11}.
For a set $S$ and an element $x$, let $S+x=S\cup\{x\}$ and $S-x=S\minus\{x\}$.
For a statement $\mathsf A$, let $[\mathsf A]\in\{0,1\}$ denote its indicator.

Let $N$ be a finite matroid on ground set $E(N)$ with rank function $r_N$ and closure operator $\cl_N(S)=\{e\in E(N):r_N(S+e)=r_N(S)\}$.
Let $\Bset(N)$ denote the set of bases of $N$.
A \emph{loop} is an element $e$ with $r_N(\{e\})=0$, and a \emph{coloop} is an element belonging to every basis of $N$, equivalently satisfying $r_N(E(N)-e)=r_N(E(N))-1$.
In a loopless matroid of rank zero, $E(N)=\varnothing$ and $\Bset(N)=\{\varnothing\}$.

A \emph{flat} of $N$ is a subset $X\subseteq E(N)$ satisfying $\cl_N(X)=X$.
Ordered by inclusion, the flats form a geometric lattice $\Lat(N)$ with M\"obius function $\mu_N$.
Let $X\le Y$ and $X<Y$ denote weak and strict inclusion in $\Lat(N)$, and let $H\lessdot F$ denote that $F$ covers $H$, meaning $H<F$ and $r_N(F)=r_N(H)+1$.
When $N$ is loopless, the minimum flat is $\varnothing$, and two elements $e,e'\in E(N)$ are \emph{parallel} if $r_N(\{e,e'\})=1$.
A loopless matroid with no distinct parallel elements is \emph{simple}.
A \emph{hyperplane} of $N$ is a flat of rank $r_N(E(N))-1$, and a \emph{coline} is a flat of rank $r_N(E(N))-2$.
Let $\Hy(N)$ and $\Co(N)$ denote the sets of hyperplanes and colines of $N$, respectively.
For $H\lessdot F$ in $\Lat(N)$, let $c_{F,H}=|F\minus H|\ge1$.

For $X\subseteq E(N)$, the \emph{restriction} $N|X$ and \emph{deletion} $N\minus X=N|(E(N)\minus X)$ have rank function $r_{N|X}(S)=r_N(S)$, and the \emph{contraction} $N/X$ on $E(N)\minus X$ has rank function $r_{N/X}(S)=r_N(S\cup X)-r_N(X)$.
We retain parallel elements as distinct elements under restriction and contraction.
If $N$ is loopless and $A\le F$ in $\Lat(N)$, then $(N|F)/A$ is loopless of rank $r_N(F)-r_N(A)$, and $X\mapsto X\minus A$ is a rank-shifting lattice isomorphism from $[A,F]=\{X\in\Lat(N):A\le X\le F\}$ onto $\Lat((N|F)/A)$.

Given matroids $N_1$ and $N_2$ on disjoint ground sets $E_1$ and $E_2$, their \emph{direct sum} $N_1\oplus N_2$ on $E_1\sqcup E_2$ has rank function $r_{N_1\oplus N_2}(S)=r_{N_1}(S\cap E_1)+r_{N_2}(S\cap E_2)$.
Its flat lattice is $\Lat(N_1\oplus N_2)=\{F_1\sqcup F_2:F_1\in\Lat(N_1),\,F_2\in\Lat(N_2)\}\cong\Lat(N_1)\times\Lat(N_2)$.
We also use matroid truncation in \Cref{sec:flat-poincare-proof}.

\begin{lemma}[Rank-$s$ truncation]\label{lem:truncation}
Let $N$ be a loopless matroid of rank $r_0$ on $E(N)$, and let $2\le s\le r_0$ be an integer.
Define $r_{\Tr_s(N)}(S)=\min\{s,r_N(S)\}$ for $S\subseteq E(N)$.
Then $r_{\Tr_s(N)}$ is the rank function of a loopless matroid $\Tr_s(N)$ of rank $s$ on $E(N)$ whose flats of rank strictly less than $s$ coincide with the flats $X\in\Lat(N)$ of rank $r_N(X)<s$, with $(\Tr_s(N))|X=N|X$ for every such flat $X$.
\end{lemma}

\begin{proof}
Let $r_1=r_{\Tr_s(N)}$.
For every $S\subseteq E(N)$ we have $0\le r_1(S)\le r_N(S)\le|S|$, and $r_1(S)\le r_1(T)$ whenever $S\subseteq T\subseteq E(N)$.
For any $A,B\subseteq E(N)$, submodularity $r_1(A)+r_1(B)\ge r_1(A\cup B)+r_1(A\cap B)$ holds across all cases:
\begin{itemize}
\item if $r_N(A)<s$ and $r_N(B)<s$, then $r_1(A)+r_1(B)=r_N(A)+r_N(B)\ge r_N(A\cup B)+r_N(A\cap B)\ge r_1(A\cup B)+r_1(A\cap B)$,
\item if $r_N(A)\ge s$ and $r_N(B)\ge s$, then $r_1(A)+r_1(B)=2s\ge r_1(A\cup B)+r_1(A\cap B)$,
\item if $r_N(A)\ge s>r_N(B)$ (or symmetrically $r_N(B)\ge s>r_N(A)$), then $r_N(A\cap B)\le r_N(B)<s$, so $r_1(A)+r_1(B)=s+r_N(B)\ge r_1(A\cup B)+r_1(A\cap B)$.
\end{itemize}
Since $s\ge2$ and $N$ is loopless, $r_1(\{e\})=\min\{s,1\}=1$ for all $e\in E(N)$ and $r_1(E(N))=s$, so $\Tr_s(N)$ is loopless of rank $s$.

Finally, let $X\subseteq E(N)$ satisfy $r_1(X)=t<s$.
Because $t+1\le s$, we have $r_1(X)=t$ if and only if $r_N(X)=t$, and for every $e\in E(N)\minus X$ we have $r_1(X+e)>t$ if and only if $r_N(X+e)>t$.
Thus $X$ is a rank-$t$ flat of $\Tr_s(N)$ if and only if $X$ is a rank-$t$ flat of $N$, and $r_1(S)=r_N(S)$ for all $S\subseteq X$, giving $(\Tr_s(N))|X=N|X$.
\end{proof}

For a coline $K\in\Co(N)$, let
\begin{align*}
  \Hy_K(N)=\{H\in\Hy(N):K\lessdot H\}
\end{align*}
denote the \emph{pencil} of hyperplanes of $N$ containing $K$, and let $h_K=|\Hy_K(N)|$.

\begin{lemma}[Hyperplane pencils]\label{lem:pencil}
Let $K$ be a coline of a matroid $N$.
\begin{enumerate}[label=(\alph*)]
\item\label{it:pencil-partition} The sets $H\minus K$ for $H\in\Hy_K(N)$ partition $E(N)\minus K$.
In particular, for every $e\in E(N)\minus K$, the flat $\cl_N(K+e)$ is the unique hyperplane in $\Hy_K(N)$ containing $e$.
\item\label{it:pencil-size} We have $h_K\ge2$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~\ref{it:pencil-partition}, let $e\in E(N)\minus K$.
Since $K$ is a flat of rank $r_N(E(N))-2$ and $e\notin K$, the flat $\cl_N(K+e)$ has rank $r_N(K)+1=r_N(E(N))-1$ and lies in $\Hy_K(N)$.
Any $H\in\Hy_K(N)$ containing $e$ contains $\cl_N(K+e)$ and has the same rank, forcing $H=\cl_N(K+e)$ and proving~\ref{it:pencil-partition}.

For~\ref{it:pencil-size}, $E(N)\minus K$ is nonempty because $r_N(K)<r_N(E(N))$, so $h_K\ge1$ by~\ref{it:pencil-partition}.
If $\Hy_K(N)=\{H\}$ were a singleton, then~\ref{it:pencil-partition} would imply $E(N)\minus K\subseteq H$ and $H=E(N)$, contradicting $r_N(H)=r_N(E(N))-1$.
\end{proof}

\subsection{NBC sets, characteristic polynomial, and partition function}

Let $N$ be a matroid on $E(N)$ equipped with a linear order $\prec$.
For $S\subseteq E(N)$ and $e\in E(N)$, let $S_{\succ e}=\{x\in S:x\succ e\}$ and $S_{\prec e}=\{x\in S:x\prec e\}$.
Recall that $S\subseteq E(N)$ is NBC if it contains no broken circuit $Z-z$ ($z=\min_\prec Z$).
Every NBC set is independent, since every circuit contains a broken circuit.

For any flat $X\in\Lat(N)$ carrying the induced order, a subset $S\subseteq X$ is NBC in $N|X$ if and only if $S$ is NBC in $N$.
Indeed, if $Z-z\subseteq S$ is a broken circuit of $N$ with least element $z=\min_\prec Z$, then $z\in\cl_N(Z-z)\subseteq\cl_N(S)\subseteq X$, so $Z\subseteq X$ is also a circuit of $N|X$.

\begin{lemma}[Suffix criterion]\label{lem:nbc-suffix}
Let $N$ be a matroid on $(E(N),\prec)$.
A subset $S\subseteq E(N)$ is NBC if and only if $e\notin\cl_N(S_{\succ e})$ for every $e\in E(N)$.
\end{lemma}

\begin{proof}
Suppose first that $e\in\cl_N(S_{\succ e})$ for some $e\in E(N)$.
If $e\in S$, then $e\in\cl_N(S_{\succ e})\subseteq\cl_N(S-e)$, so $S$ is dependent and not NBC.
If $e\notin S$, let $I\subseteq S_{\succ e}$ be a maximal independent subset, so $e\in\cl_N(S_{\succ e})=\cl_N(I)$.
Then $I+e$ contains a circuit $Z$ with $e\in Z\subseteq I+e\subseteq S_{\succ e}+e$, whose least element is $e$, so $Z-e\subseteq I\subseteq S$ is a broken circuit and $S$ is not NBC.

Conversely, if $S$ contains a broken circuit $Z-z$ ($z=\min_\prec Z$), then $Z-z\subseteq S_{\succ z}$ and $z\in\cl_N(Z-z)\subseteq\cl_N(S_{\succ z})$.
\end{proof}

For a loopless matroid $N$ of rank $r_0=r_N(E(N))$, define the characteristic polynomial
\begin{align}\label{eq:char-poly-def}
  \chi_N(q)=\sum_{X\in\Lat(N)}\mu_N(\varnothing,X)q^{r_0-r_N(X)},
\end{align}
and for flats $A\le X$ in $\Lat(N)$, define
\begin{align}\label{eq:b-interval-def}
  b_N(A,X)=(-1)^{r_N(X)-r_N(A)}\mu_N(A,X),\qquad b_N(X)=b_N(\varnothing,X),\qquad b(N)=b_N(E(N)).
\end{align}

\begin{proposition}[Broken-circuit expansions and hyperplane identities]\label{prop:nbc-char}
Let $N$ be a loopless matroid of rank $r_0$ on $(E(N),\prec)$.
\begin{enumerate}[label=(\alph*)]
\item\label{it:nbc-char} We have
\begin{align}\label{eq:char-subset-nbc}
  \chi_N(q)=\sum_{S\subseteq E(N)}(-1)^{|S|}q^{r_0-r_N(S)}=\sum_{I\text{ NBC in }N}(-1)^{|I|}q^{r_0-|I|}.
\end{align}
\item\label{it:nbc-tutte} The number $|\NBC(N)|$ of NBC bases of $N$ equals $b(N)=(-1)^{r_0}\mu_N(\varnothing,E(N))=T_N(1,0)>0$, independently of $\prec$.
More generally, $b_N(A,X)=b((N|X)/A)>0$ for every interval $A\le X$ in $\Lat(N)$.
\item\label{it:nbc-cone} If $r_0\ge1$ and $p\in E(N)$, then
\begin{align}\label{eq:cone-char}
  \chi_N(q)=(q-1)\sum_{X\in\Lat(N):\,p\notin X}\mu_N(\varnothing,X)q^{r_0-1-r_N(X)}
\end{align}
and
\begin{align}\label{eq:hyperplane-point-sum}
  \sum_{H\in\Hy(N):\,p\notin H}b_N(H)=b(N),\qquad
  \sum_{H\in\Hy(N)}|E(N)\minus H|\,b_N(H)=|E(N)|\,b(N).
\end{align}
\end{enumerate}
\end{proposition}

\begin{proof}
We prove~\ref{it:nbc-char} by M\"obius inversion and a sign-reversing involution, deduce~\ref{it:nbc-tutte} from constant terms and the greedy basis, and prove~\ref{it:nbc-cone} by ordering $p$ first.

For~\ref{it:nbc-char}, group subsets $S\subseteq E(N)$ by $X=\cl_N(S)\in\Lat(N)$ and let $c_X=\sum_{S:\,\cl_N(S)=X}(-1)^{|S|}$.
For every $F\in\Lat(N)$, we have $\cl_N(S)\subseteq F$ if and only if $S\subseteq F$, so $\sum_{X\le F}c_X=\sum_{S\subseteq F}(-1)^{|S|}=[F=\varnothing]$.
Since $\varnothing\in\Lat(N)$, M\"obius inversion gives $c_X=\mu_N(\varnothing,X)$, proving the first equality in~\eqref{eq:char-subset-nbc}.

For the second equality in~\eqref{eq:char-subset-nbc}, let $\mathcal D=\{S\subseteq E(N):S\text{ is not NBC}\}$.
By \Cref{lem:nbc-suffix}, each $S\in\mathcal D$ has a nonempty set $\{e\in E(N):e\in\cl_N(S_{\succ e})\}$.
Let $e(S)$ be the $\prec$-greatest element of this set, and define $\tau_{\mathrm{inv}}(S)=S\triangle\{e(S)\}$.
For every $e'\succeq e(S)$ we have $\tau_{\mathrm{inv}}(S)_{\succ e'}=S_{\succ e'}$, so $\tau_{\mathrm{inv}}(S)$ still lies in $\mathcal D$ with $e(\tau_{\mathrm{inv}}(S))=e(S)$ and $\tau_{\mathrm{inv}}(\tau_{\mathrm{inv}}(S))=S$.
Because $e(S)\in\cl_N(S_{\succ e(S)})\subseteq\cl_N(S-e(S))$, toggling $e(S)$ preserves closure and rank while reversing $(-1)^{|S|}$.
Cancelling all pairs $\{S,\tau_{\mathrm{inv}}(S)\}$ in $\mathcal D$ leaves the NBC sets $I$, which satisfy $r_N(I)=|I|$, proving~\ref{it:nbc-char}.

For~\ref{it:nbc-tutte}, comparing constant terms at $q=0$ in~\eqref{eq:char-poly-def} and~\eqref{eq:char-subset-nbc} gives $|\NBC(N)|=b(N)$ for every order $\prec$.
Evaluating $T_N(1,0)=\sum_{S\subseteq E(N):\,r_N(S)=r_0}(-1)^{|S|-r_0}=(-1)^{r_0}\chi_N(0)$ gives $b(N)=T_N(1,0)$.
To see $b(N)\ge1$, form a basis $B$ greedily by scanning $E(N)$ in increasing order of $\prec$ and adding each element preserving independence.
If $e\in B$, then $e\notin\cl_N(B-e)\supseteq\cl_N(B_{\succ e})$.
If $e\notin B$, the greedy rule gives $e\in\cl_N(B_{\prec e})$, so the unique circuit $Z$ of $B+e$ satisfies $Z\subseteq B_{\prec e}+e$.
Were $e\in\cl_N(B_{\succ e})$, we would also have $Z\subseteq B_{\succ e}+e$, forcing $Z=\{e\}$ and contradicting looplessness.
Thus $B\in\NBC(N)$ by \Cref{lem:nbc-suffix}, proving $b(N)>0$, and applying this to $(N|X)/A$ gives $b_N(A,X)=b((N|X)/A)>0$.

For~\ref{it:nbc-cone}, choose $\prec$ so that $p$ is the least element of $E(N)$.
For $I_0\subseteq E(N)-p$, \Cref{lem:nbc-suffix} implies that $I_0$ is NBC in $N$ if and only if $p\notin\cl_N(I_0)$ and $I_0+p$ is NBC in $N$ (since $(I_0+p)_{\succ e}=I_{0,\succ e}$ for all $e\in E(N)$).
Grouping these pairs $\{I_0,I_0+p\}$ by $X=\cl_N(I_0)$ (where $p\notin X$ and $I_0\in\NBC(N|X)$) in~\eqref{eq:char-subset-nbc} yields
\begin{align*}
  \chi_N(q)
  &=\sum_{X\in\Lat(N):\,p\notin X}\sum_{I_0\in\NBC(N|X)}(-1)^{|I_0|}\bigl(q^{r_0-|I_0|}-q^{r_0-1-|I_0|}\bigr)\\
  &=(q-1)\sum_{X\in\Lat(N):\,p\notin X}\mu_N(\varnothing,X)q^{r_0-1-r_N(X)},
\end{align*}
proving~\eqref{eq:cone-char}.
Evaluating~\eqref{eq:cone-char} at $q=0$ and multiplying by $(-1)^{r_0}$ gives the first identity in~\eqref{eq:hyperplane-point-sum}, and summing over $p\in E(N)$ gives the second.
\end{proof}

Throughout \Cref{sec:queue,sec:pair-space,sec:annealing} and \Cref{sec:flat-poincare-proof}, let $M$ be a loopless matroid of rank $r\ge1$ on $E$ with $|E|=n$, equipped with a fixed linear order $\prec$.
For $F\in\Lat(M)$, let $b_F=b_M(F)=b(M|F)$ (so $b_\varnothing=1$ and $b_E=b(M)$) and let $j_F=r-r_M(F)$ denote the corank of $F$.
Grouping NBC sets $I$ of $M$ by $F=\cl_M(I)\in\Lat(M)$ puts the NBC sets of $M$ in bijection with $\bigsqcup_{F\in\Lat(M)}\NBC(M|F)$, with $r-|I|=j_F$.
For $z>0$, the \emph{NBC partition function} is
\begin{align}\label{eq:Z-def}
  Z_M(z)=\sum_{F\in\Lat(M)}b_Fz^{j_F}=\sum_{I\text{ NBC in }M}z^{r-|I|}=(-1)^r\chi_M(-z).
\end{align}
Define the flat distribution $\pi_z$ on $\Lat(M)$, the corank observable $J:\Lat(M)\to\{0,\dots,r\}$, and the birth/death probabilities $p_z,t_z$ by
\begin{align}\label{eq:pz-tz-def}
  \pi_z(F)&=\frac{b_Fz^{j_F}}{Z_M(z)},\qquad J(F)=j_F\qquad(F\in\Lat(M)),\notag\\
  p_z&=\frac{1}{1+z},\qquad t_z=\frac{z}{1+z}=1-p_z.
\end{align}

\begin{lemma}[Corank log-derivative]\label{lem:corank-var}
For every $z>0$, we have
\begin{align*}
  z\frac{\mathrm d}{\mathrm dz}\E_{\pi_z}[J]=\Var_{\pi_z}[J].
\end{align*}
\end{lemma}

\begin{proof}
Differentiating $Z_M(z)=\sum_{F\in\Lat(M)}b_Fz^{j_F}$ gives $zZ_M'(z)=\sum_{F\in\Lat(M)}b_Fj_Fz^{j_F}=Z_M(z)\E_{\pi_z}[J]$.
Differentiating $\E_{\pi_z}[J]=Z_M(z)^{-1}\sum_{F\in\Lat(M)}b_Fj_Fz^{j_F}$ therefore gives
\begin{equation*}
\begin{aligned}
  z\frac{\mathrm d}{\mathrm dz}\E_{\pi_z}[J]
  &=\frac{\sum_{F\in\Lat(M)}b_Fj_F^2z^{j_F}}{Z_M(z)}-\frac{zZ_M'(z)}{Z_M(z)}\E_{\pi_z}[J]\\
  &=\E_{\pi_z}[J^2]-\bigl(\E_{\pi_z}[J]\bigr)^2
  =\Var_{\pi_z}[J].
\end{aligned}\qedhere
\end{equation*}
\end{proof}

\begin{lemma}[Endpoint bounds for $Z_M(z)$]\label{lem:endpoint-bounds}
For every loopless matroid $M$ of rank $r\ge1$ on $n$ elements and every $z>0$,
\begin{align*}
  1\le\frac{Z_M(z)}{z^r}\le\bigl(1+z^{-1}\bigr)^n\qquad\text{and}\qquad
  b(M)\le Z_M(z)\le b(M)(1+z)^r.
\end{align*}
\end{lemma}

\begin{proof}
For the first pair of bounds, the empty set contributes $z^r$ to~\eqref{eq:Z-def}, and for each $0\le k\le r$ there are at most $\binom{n}{k}$ NBC sets of size $k$, giving
\begin{align*}
  z^r\le Z_M(z)\le\sum_{k=0}^r\binom{n}{k}z^{r-k}\le z^r\sum_{k=0}^n\binom{n}{k}z^{-k}=z^r\bigl(1+z^{-1}\bigr)^n.
\end{align*}

For the second pair of bounds, $F=E$ in~\eqref{eq:Z-def} gives $Z_M(z)\ge b(M)$.
For the upper bound, we claim that every NBC set $I$ with $|I|<r$ extends to an NBC set $I+e$ where $e=\min_\prec(E\minus\cl_M(I))$.
Indeed, $I+e$ is independent because $e\notin\cl_M(I)$.
If $I+e$ contained a broken circuit $Z-f$ ($f=\min_\prec Z$), then $Z-f\not\subseteq I$ since $I$ is NBC, forcing $e\in Z-f$ and $f\prec e$.
Because $I+e$ is independent, $f\notin I+e$, so $Z-e\subseteq I+f$ and $e\in\cl_M(Z-e)\subseteq\cl_M(I+f)$.
Since $e\notin\cl_M(I)$, this implies $f\notin\cl_M(I)$ with $f\prec e$, contradicting the choice of $e$.

Iterating this extension $r-|I|$ times assigns to each NBC set $I$ of $M$ an NBC basis $B(I)\in\NBC(M)$ containing $I$.
For each $0\le j\le r$, the map $I\mapsto(B(I),I)$ injects the NBC sets of size $r-j$ into $\{(B,I):B\in\NBC(M),\,I\subseteq B,\,|I|=r-j\}$, which has size $b(M)\binom{r}{j}$.
Summing over $0\le j\le r$ in~\eqref{eq:Z-def} yields
\begin{equation*}
  Z_M(z)\le\sum_{j=0}^rb(M)\binom{r}{j}z^j=b(M)(1+z)^r.\qedhere
\end{equation*}
\end{proof}

\section{The ordered independent-tuple queue and flag intertwining}\label{sec:queue}

In this section we introduce the birth-and-death queue $Q_z$ on ordered independent tuples $T=(b_1,\dots,b_k)$ of $M$ and show that each step uses at most $1+\lceil\log_2r\rceil$ independence-oracle calls (\Cref{alg:queue-update,lem:queue-oracle}).
We then prove stationarity of $\nu_z$ via an algebraic insertion telescope (\Cref{lem:insertion-telescope,prop:queue-stationary}).
Finally, we show that $Q_z$ intertwines with a Markov chain $K_z$ on complete flags of flats (\Cref{lem:shadow-flag,lem:flag-intertwining}).

\subsection{The queue transition and oracle implementation}

Let $N$ be a loopless matroid of rank $s$ on $E(N)$.
A \emph{complete flag} of $N$ is a chain of flats
\begin{align*}
  \mathcal F=(\varnothing=F_0<F_1<\dots<F_s=E(N))\qquad\text{with }r_N(F_i)=i\text{ for }0\le i\le s.
\end{align*}
Let $\Fl(N)$ denote the set of complete flags of $N$.
For $\mathcal F\in\Fl(N)$, define its layers, transversal count, prefix-size product, and flag weight by
\begin{align}\label{eq:flag-quantities}
  L_i(\mathcal F)=F_i\minus F_{i-1}\quad(1\le i\le s),\qquad
  \tau(\mathcal F)=\prod_{i=1}^s|L_i(\mathcal F)|,\qquad
  \phi(\mathcal F)=\prod_{i=1}^s|F_i|,\qquad
  \omega(\mathcal F)=\frac{\tau(\mathcal F)}{\phi(\mathcal F)},
\end{align}
where empty products equal $1$ in rank $s=0$.
An \emph{ordered transversal} of $\mathcal F$ is a tuple $(b_1,\dots,b_s)\in L_1(\mathcal F)\times\dots\times L_s(\mathcal F)$.
Since $b_i\in F_i\minus F_{i-1}$ and $r_N(F_i)=i$, induction on $i$ shows that $\{b_1,\dots,b_i\}$ is independent with closure $F_i$ for every $0\le i\le s$.
In particular, $\{b_1,\dots,b_s\}$ is a basis of $N$.
Because the layers $L_1(\mathcal F),\dots,L_s(\mathcal F)$ are pairwise disjoint, each basis $B\in\Bset(N)$ meeting every layer in one element admits a unique ordering in $L_1(\mathcal F)\times\dots\times L_s(\mathcal F)$.
Let $\Tset(\mathcal F)\subseteq\Bset(N)$ denote this set of unordered transversal bases, and let $\Tset_{\mathrm{ord}}(\mathcal F)=L_1(\mathcal F)\times\dots\times L_s(\mathcal F)$, so $|\Tset(\mathcal F)|=|\Tset_{\mathrm{ord}}(\mathcal F)|=\tau(\mathcal F)$.

\begin{lemma}[Total flag weight]\label{lem:flag-weight-sum}
For every loopless matroid $N$, we have
\begin{align}\label{eq:flag-weight-sum}
  \sum_{\mathcal F\in\Fl(N)}\omega(\mathcal F)=b(N).
\end{align}
\end{lemma}

\begin{proof}
We induct on $s=r_N(E(N))$.
When $s=0$, we have $E(N)=\varnothing$, $\Fl(N)=\{(\varnothing)\}$, and $\omega((\varnothing))=1=b(N)$.
Suppose $s\ge1$ and~\eqref{eq:flag-weight-sum} holds in rank $s-1$.
Every $\mathcal F=(F_0<\dots<F_{s-1}<E(N))\in\Fl(N)$ is uniquely the extension $\mathcal G+E(N)$ of $\mathcal G=(F_0<\dots<F_{s-1})\in\Fl(N|H)$ for the hyperplane $H=F_{s-1}\in\Hy(N)$, and~\eqref{eq:flag-quantities} gives
\begin{align*}
  \omega(\mathcal G+E(N))=\frac{|E(N)\minus H|}{|E(N)|}\,\omega(\mathcal G).
\end{align*}
Summing over $\mathcal G\in\Fl(N|H)$ and $H\in\Hy(N)$, and applying the induction hypothesis to $N|H$ together with the second identity in~\eqref{eq:hyperplane-point-sum}, gives
\begin{equation*}
\begin{aligned}
  \sum_{\mathcal F\in\Fl(N)}\omega(\mathcal F)
  &=\sum_{H\in\Hy(N)}\frac{|E(N)\minus H|}{|E(N)|}\sum_{\mathcal G\in\Fl(N|H)}\omega(\mathcal G)\\
  &=\frac{1}{|E(N)|}\sum_{H\in\Hy(N)}|E(N)\minus H|\,b_N(H)
  =b(N).
\end{aligned}\qedhere
\end{equation*}
\end{proof}

Returning to our loopless matroid $M$ of rank $r\ge1$ on $E$ ($|E|=n$), let $\Ord(M)$ denote the set of all ordered independent tuples $T=(b_1,\dots,b_k)$ of $M$ ($0\le k\le r$), including the empty tuple $()$.
For $T=(b_1,\dots,b_k)\in\Ord(M)$, let $|T|=k$, let $F_i(T)=\cl_M(\{b_1,\dots,b_i\})$ for $0\le i\le k$ (with $F_0(T)=\varnothing$), and let
\begin{align*}
  \Phi(T)=\bigl(F_0(T)<F_1(T)<\dots<F_k(T)\bigr)\in\Fl\bigl(M|F_k(T)\bigr)
\end{align*}
be the complete prefix flag spanned by $T$, so $T\in\Tset_{\mathrm{ord}}(\Phi(T))$.
Let $\Fl_{\le r}(M)=\bigsqcup_{F\in\Lat(M)}\Fl(M|F)$, and extend $J$ to $\Ord(M)$ by letting $J(T)=r-|T|=j_{F_{|T|}(T)}$.
For $z>0$, define the unnormalised tuple weight $\rho_z(T)$, tuple distribution $\nu_z(T)$, and flag distribution $\mu_z(\mathcal F)$ (for $\mathcal F\in\Fl(M|F)$) by
\begin{align}\label{eq:rho-nu-def}
  \rho_z(T)=\frac{z^{r-k}}{\prod_{i=1}^k|F_i(T)|}=\frac{z^{j_{F_k(T)}}}{\phi(\Phi(T))},\qquad
  \nu_z(T)=\frac{\rho_z(T)}{Z_M(z)},\qquad
  \mu_z(\mathcal F)=\frac{\omega(\mathcal F)z^{j_F}}{Z_M(z)}.
\end{align}

Recall $p_z=1/(1+z)$ and $t_z=z/(1+z)$ from~\eqref{eq:pz-tz-def}.
From a current tuple $T=(b_1,\dots,b_k)\in\Ord(M)$, one step of the \emph{ordered-tuple queue} $Q_z$ draws $e\in E$ uniformly at random and $\xi\sim\mathrm{Bernoulli}(p_z)$ independently, and updates $T$ as follows:
\begin{itemize}
\item if $\xi=1$ (\emph{birth}): append $e$ to obtain $(b_1,\dots,b_k,e)$ when $e\notin F_k(T)$, and hold at $T$ when $e\in F_k(T)$,
\item if $\xi=0$ (\emph{death}): when $e\in F_k(T)$, find the least index $j\in\{1,\dots,k\}$ with $e\in F_j(T)$ and delete $b_j$ to obtain $(b_1,\dots,b_{j-1},b_{j+1},\dots,b_k)$, and when $e\notin F_k(T)$, hold at $T$.
\end{itemize}
\Cref{alg:queue-update} ($\mathsf{QueueUpdate}(T,e,\xi)$) implements this deterministic update rule using only the independence oracle of $M$.

\begin{algorithm}[ht]
\caption{$\mathsf{QueueUpdate}(T,e,\xi)$: deterministic queue transition via independence oracle}\label{alg:queue-update}
\begin{algorithmic}[1]
\Require Ordered independent tuple $T=(b_1,\dots,b_k)\in\Ord(M)$ of a loopless matroid $M$ given by an independence oracle, requested element $e\in E$, indicator $\xi\in\{0,1\}$
\If{$e=b_{j_0}$ for some $j_0\in\{1,\dots,k\}$}\label{ln:qu-present-start}
  \If{$\xi=1$} \Return $T$
  \Else\ \Return $(b_1,\dots,b_{j_0-1},b_{j_0+1},\dots,b_k)$
  \EndIf
\EndIf\label{ln:qu-present-end}
\State Query the independence oracle on $\{b_1,\dots,b_k\}+e$.\label{ln:qu-span-query}
\If{$\{b_1,\dots,b_k\}+e$ is independent}
  \If{$\xi=1$} \Return $(b_1,\dots,b_k,e)$
  \Else\ \Return $T$
  \EndIf
\EndIf
\If{$\xi=1$} \Return $T$ \EndIf\label{ln:qu-birth-inside-end}
\State $(\ell_{\mathrm{lo}},\ell_{\mathrm{hi}})\gets(0,k)$\label{ln:qu-bs-init}
\While{$\ell_{\mathrm{hi}}-\ell_{\mathrm{lo}}>1$}\label{ln:qu-bs-start}
  \State $m_{\mathrm{mid}}\gets\lfloor(\ell_{\mathrm{lo}}+\ell_{\mathrm{hi}})/2\rfloor$
  \State Query the independence oracle on $\{b_1,\dots,b_{m_{\mathrm{mid}}}\}+e$.
  \If{$\{b_1,\dots,b_{m_{\mathrm{mid}}}\}+e$ is dependent} $\ell_{\mathrm{hi}}\gets m_{\mathrm{mid}}$
  \Else\ $\ell_{\mathrm{lo}}\gets m_{\mathrm{mid}}$
  \EndIf
\EndWhile\label{ln:qu-bs-end}
\State \Return $(b_1,\dots,b_{\ell_{\mathrm{hi}}-1},b_{\ell_{\mathrm{hi}}+1},\dots,b_k)$\label{ln:qu-return}
\end{algorithmic}
\end{algorithm}

\begin{lemma}[Normalisation, marginal, and oracle cost]\label{lem:queue-oracle}
Let $M$ be loopless of rank $r\ge1$ on $E$, and let $z>0$.
\begin{enumerate}[label=(\alph*)]
\item\label{it:qo-norm} We have $\sum_{T\in\Ord(M)}\rho_z(T)=Z_M(z)$, so $\nu_z$ is a probability distribution on $\Ord(M)$.
Under $T\sim\nu_z$, conditional on $\Phi(T)=\mathcal F$, the tuple $T$ is uniform on $\Tset_{\mathrm{ord}}(\mathcal F)$, the flag $\Phi(T)$ has marginal $\mu_z$, and the spanned flat $F_{|T|}(T)$ has marginal $\pi_z$.
\item\label{it:qo-action} For every $T\in\Ord(M)$, $e\in E$, and $\xi\in\{0,1\}$, \Cref{alg:queue-update} returns the exact birth/death update of $Q_z$ described above and preserves membership in $\Ord(M)$.
\item\label{it:qo-cost} Maintaining $T$ together with a lookup dictionary of its entries, each call to \Cref{alg:queue-update} makes at most $1+\lceil\log_2r\rceil$ calls to the independence oracle and takes $O(r)$ ordinary operations.
\end{enumerate}
\end{lemma}

\begin{proof}
For~\ref{it:qo-norm}, group $T\in\Ord(M)$ by $\mathcal F=\Phi(T)\in\Fl(M|F)$ and $F\in\Lat(M)$.
By~\eqref{eq:rho-nu-def}, $\rho_z(T)=z^{j_F}/\phi(\mathcal F)$ is constant across the $\tau(\mathcal F)$ tuples $T\in\Tset_{\mathrm{ord}}(\mathcal F)$, summing to $\tau(\mathcal F)z^{j_F}/\phi(\mathcal F)=\omega(\mathcal F)z^{j_F}$.
Summing over $\mathcal F\in\Fl(M|F)$ gives $b_Fz^{j_F}$ by \Cref{lem:flag-weight-sum}, and summing over $F\in\Lat(M)$ gives $Z_M(z)$ by~\eqref{eq:Z-def}, proving~\ref{it:qo-norm}.

For~\ref{it:qo-action}, suppose first that $e=b_{j_0}$ for some $j_0\in\{1,\dots,k\}$.
Because $\{b_1,\dots,b_k\}$ is independent, $b_{j_0}$ lies in $F_{j_0}(T)\subseteq F_k(T)$ and avoids $F_i(T)$ for all $0\le i<j_0$.
Hence $j_0$ is the least index $j$ with $e\in F_j(T)$, and lines~\ref{ln:qu-present-start}--\ref{ln:qu-present-end} return the stated update without an oracle call (checking entry membership first is essential because $\{b_1,\dots,b_k\}\cup\{b_{j_0}\}=\{b_1,\dots,b_k\}$ is independent even though $b_{j_0}\in F_k(T)$).

Suppose next that $e\notin\{b_1,\dots,b_k\}$.
Then the $(k+1)$-element set $\{b_1,\dots,b_k\}+e$ is dependent if and only if $e\in F_k(T)$, so lines~\ref{ln:qu-span-query}--\ref{ln:qu-birth-inside-end} handle all cases except $\xi=0$ with $e\in F_k(T)$ (which forces $k\ge1$ since $F_0(T)=\varnothing$).
When $\xi=0$ and $e\in F_k(T)$, the indicator $[e\in F_i(T)]=[\{b_1,\dots,b_i\}+e\text{ is dependent}]$ is monotone in $i\in\{0,\dots,k\}$, equals $0$ at $i=0$ because $M$ is loopless, and equals $1$ at $i=k$.
Lines~\ref{ln:qu-bs-init}--\ref{ln:qu-return} maintain the invariant $e\notin F_{\ell_{\mathrm{lo}}}(T)$ and $e\in F_{\ell_{\mathrm{hi}}}(T)$ until $\ell_{\mathrm{hi}}-\ell_{\mathrm{lo}}=1$, terminating at the least index $\ell_{\mathrm{hi}}\in\{1,\dots,k\}$ with $e\in F_{\ell_{\mathrm{hi}}}(T)$.
Appending $e\notin F_k(T)$ or deleting one entry preserves independence, proving~\ref{it:qo-action}.

For~\ref{it:qo-cost}, line~\ref{ln:qu-span-query} makes at most one oracle call.
Each iteration of lines~\ref{ln:qu-bs-start}--\ref{ln:qu-bs-end} replaces $d=\ell_{\mathrm{hi}}-\ell_{\mathrm{lo}}$ by at most $\lceil d/2\rceil$ starting from $k\le r$, which terminates in at most $\lceil\log_2k\rceil\le\lceil\log_2r\rceil$ oracle calls when $k\ge1$.
Updating the tuple array and dictionary takes $O(r)$ ordinary operations, proving~\ref{it:qo-cost}.
\end{proof}

\subsection{Stationarity via the insertion telescope}

To verify global balance for $Q_z$---and later to compute $\iota_H^*\kappa_N$ in \Cref{sec:pair-space}---we record a telescoping identity for inserting an outside element into an ordered independent tuple.

\begin{lemma}[Insertion telescope]\label{lem:insertion-telescope}
Let $N$ be a loopless matroid on $E(N)$, let $X\in\Lat(N)$ be a flat of rank $k$, let $T=(b_1,\dots,b_k)$ be an ordered transversal of $\mathcal G=(G_0<G_1<\dots<G_k=X)\in\Fl(N|X)$, and let $x\in E(N)\minus X$.
For each $1\le j\le k+1$, let $T^{(x,j)}=(b_1,\dots,b_{j-1},x,b_j,\dots,b_k)$ be obtained by inserting $x$ in position $j$.
Then each $T^{(x,j)}$ belongs to $\Ord(N)$ with span $\cl_N(X+x)$, the number of elements $e\in E(N)$ whose death transition on $T^{(x,j)}$ deletes position $j$ to leave $T$ equals $|\cl_N(G_{j-1}+x)|-|G_{j-1}|$, and
\begin{align}\label{eq:insertion-telescope}
  \sum_{j=1}^{k+1}\frac{|\cl_N(G_{j-1}+x)|-|G_{j-1}|}{\phi\bigl(\Phi(T^{(x,j)})\bigr)}=\frac{1}{\phi(\mathcal G)}.
\end{align}
\end{lemma}

\begin{proof}
Since $\{b_1,\dots,b_k\}$ spans $X$ and $x\notin X$, the set $\{b_1,\dots,b_k,x\}$ is independent of size $k+1$ and spans $\cl_N(X+x)$.
For fixed $j\in\{1,\dots,k+1\}$, the prefix flats $H_0<H_1<\dots<H_{k+1}$ of $T^{(x,j)}$ satisfy $H_i=G_i$ for $0\le i\le j-1$ and $H_i=\cl_N(G_{i-1}+x)$ for $j\le i\le k+1$.
By \Cref{lem:queue-oracle}\ref{it:qo-action}, a death request $e\in E(N)$ on $T^{(x,j)}$ deletes position $j$ if and only if $e\in H_j\minus H_{j-1}=\cl_N(G_{j-1}+x)\minus G_{j-1}$, which has size $|\cl_N(G_{j-1}+x)|-|G_{j-1}|$.

Let $g_i=|G_i|$ and $\widetilde g_i=|\cl_N(G_i+x)|$ for $0\le i\le k$.
Because $N$ is loopless, $g_0=|G_0|=0$, whereas $g_i\ge1$ for $1\le i\le k$ and $\widetilde g_i\ge1$ for $0\le i\le k$.
For $1\le j\le k+1$, let
\begin{align*}
  u_j=\frac{1}{\phi\bigl(\Phi(T^{(x,j)})\bigr)}=\left(\prod_{i=1}^{j-1}g_i\cdot\prod_{i=j-1}^k\widetilde g_i\right)^{-1}.
\end{align*}
For every $1\le j\le k$, we have
\begin{align*}
  u_j\widetilde g_{j-1}
  =\left(\prod_{i=1}^{j-1}g_i\cdot\prod_{i=j}^k\widetilde g_i\right)^{-1}
  =u_{j+1}g_j.
\end{align*}
Since $u_1g_0=0$ and $u_{k+1}\widetilde g_k=\bigl(\widetilde g_k\prod_{i=1}^kg_i\bigr)^{-1}\widetilde g_k=\phi(\mathcal G)^{-1}$, the sum in~\eqref{eq:insertion-telescope} telescopes to
\begin{equation*}
  \sum_{j=1}^{k+1}u_j(\widetilde g_{j-1}-g_{j-1})
  =u_{k+1}\widetilde g_k-u_1g_0+\sum_{j=1}^k(u_j\widetilde g_{j-1}-u_{j+1}g_j)
  =\frac{1}{\phi(\mathcal G)}.\qedhere
\end{equation*}
\end{proof}

\begin{proposition}[Stationarity of $\nu_z$]\label{prop:queue-stationary}
For every $z>0$, the distribution $\nu_z$ on $\Ord(M)$ is stationary for $Q_z$, that is, $\nu_zQ_z=\nu_z$.
\end{proposition}

\begin{proof}
We verify global balance $\sum_{T'\ne T}\rho_z(T')nQ_z(T',T)=\sum_{T''\ne T}\rho_z(T)nQ_z(T,T'')$ for every $T=(b_1,\dots,b_k)\in\Ord(M)$ by matching incoming births with outgoing deaths and incoming deaths with outgoing births.
Let $X=F_k(T)$ and $\mathcal G=\Phi(T)\in\Fl(M|X)$, so $\rho_z(T)=z^{r-k}/\phi(\mathcal G)$.

First compare incoming births to $T$ with outgoing deaths from $T$.
A death transition from $T$ moves to a tuple of length $k-1$ whenever $e\in X$ and holds otherwise, giving total outgoing death flow $t_z|X|\rho_z(T)$.
If $k=0$, then $X=\varnothing$ and both this outgoing death flow and the incoming birth flow to $()$ vanish.
If $k\ge1$, a birth transition from $T'\ne T$ reaches $T$ if and only if $T'=(b_1,\dots,b_{k-1})$ and $e=b_k\notin F_{k-1}(T')$, contributing incoming birth flow
\begin{align*}
  p_z\rho_z(b_1,\dots,b_{k-1})
  =p_z\cdot z|X|\rho_z(T)
  =t_z|X|\rho_z(T)
\end{align*}
since $p_zz=t_z$.

Next compare outgoing births from $T$ with incoming deaths to $T$.
A birth transition from $T$ moves to $(b_1,\dots,b_k,e)\ne T$ if and only if $e\in E\minus X$, giving outgoing birth flow $p_z(n-|X|)\rho_z(T)$.
Conversely, any tuple $T'\in\Ord(M)$ transitioning to $T$ by a death must delete one entry to leave $T$, so $T'=T^{(x,j)}$ for a unique element $x\in E\minus X$ and position $1\le j\le k+1$.
For each fixed $x\in E\minus X$, \Cref{lem:insertion-telescope} applied to $N=M$ gives incoming death flow
\begin{align*}
  &\sum_{j=1}^{k+1}\rho_z\bigl(T^{(x,j)}\bigr)\cdot t_z\bigl(|\cl_M(F_{j-1}(T)+x)|-|F_{j-1}(T)|\bigr)\\
  &\qquad=t_zz^{r-k-1}\sum_{j=1}^{k+1}\frac{|\cl_M(F_{j-1}(T)+x)|-|F_{j-1}(T)|}{\phi\bigl(\Phi(T^{(x,j)})\bigr)}
  =\frac{t_zz^{r-k-1}}{\phi(\mathcal G)}
  =p_z\rho_z(T)
\end{align*}
since $t_zz^{-1}=p_z$.
Summing over all $n-|X|$ elements $x\in E\minus X$ gives $p_z(n-|X|)\rho_z(T)$, matching the outgoing birth flow.
\end{proof}

Notice that $Q_z$ is generally non-reversible: births append at the end of $T$, whereas deaths can delete an interior entry of $T$.

\subsection{Shadow flags and intertwining with the complete-flag chain}

To track how a death transition alters the prefix flag $\Phi(T)$, we describe the intersection of a complete flag with a hyperplane.

\begin{lemma}[Shadow flags]\label{lem:shadow-flag}
Let $N$ be a loopless matroid of rank $k\ge1$ on $F=E(N)$, let $\mathcal F=(F_0<\dots<F_k=F)\in\Fl(N)$, and let $H\in\Hy(N)$.
\begin{enumerate}[label=(\alph*)]
\item\label{it:sf-miss} The hyperplane $H$ is disjoint from at least one layer $L_j(\mathcal F)$ ($1\le j\le k$).
If $H$ misses two or more layers of $\mathcal F$, then no $B\in\Bset(N|H)$ and $x\in F\minus H$ satisfy $B+x\in\Tset(\mathcal F)$.
\item\label{it:sf-unique} Suppose $H$ misses a unique layer $L_j(\mathcal F)$, meaning $L_j(\mathcal F)\cap H=\varnothing$ and $L_i(\mathcal F)\cap H\ne\varnothing$ for all $i\ne j$.
Then $F_i\subseteq H$ for $0\le i<j$, $F_j\cap H=F_{j-1}$, and omitting this single repeated flat gives a complete \emph{shadow flag}
\begin{align}\label{eq:shadow-flag}
  \mathcal F|H=\bigl(F_0<\dots<F_{j-1}<F_{j+1}\cap H<\dots<F_k\cap H=H\bigr)\in\Fl(N|H)
\end{align}
with layers $L_i(\mathcal F)$ for $1\le i<j$ and $L_i(\mathcal F)\cap H$ for $j<i\le k$.
Moreover, for $B\in\Bset(N|H)$ and $x\in F\minus H$, we have $B+x\in\Tset(\mathcal F)$ if and only if $B\in\Tset(\mathcal F|H)$ and $x\in L_j(\mathcal F)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~\ref{it:sf-miss}, if $H$ met every layer of $\mathcal F$, choosing one element from each $L_i(\mathcal F)\cap H$ would produce a basis in $\Tset(\mathcal F)$ contained in $H$, contradicting $r_N(H)=k-1$.
If $B+x\in\Tset(\mathcal F)$ for some $B\in\Bset(N|H)$ and $x\in F\minus H$, then $x$ lies in one layer $L_j(\mathcal F)$ and $B\subseteq H$ meets every other layer $L_i(\mathcal F)$ ($i\ne j$), which is impossible when $H$ misses two or more layers.

For~\ref{it:sf-unique}, assume $H$ misses the unique layer $L_j(\mathcal F)$.
Pick $c_i\in L_i(\mathcal F)\cap H$ for each $i\ne j$ and $b_j\in L_j(\mathcal F)\subseteq F\minus H$.
Then $(c_1,\dots,c_{j-1},b_j,c_{j+1},\dots,c_k)\in\Tset_{\mathrm{ord}}(\mathcal F)$, so $\{c_i:i\ne j\}$ is an independent subset of $H$ of size $k-1$ and spans $H$.
Consequently:
\begin{itemize}
\item for $0\le i\le j-1$, we have $F_i=\cl_N(\{c_1,\dots,c_i\})\subseteq H$,
\item at $i=j$, we have $F_{j-1}\subseteq F_j\cap H\subsetneq F_j$ because $b_j\in F_j\minus H$, forcing $F_j\cap H=F_{j-1}$ since $r_N(F_j)=r_N(F_{j-1})+1$,
\item for $j<i\le k$, the flat $F_i\cap H$ contains the independent set $\{c_\ell:1\le\ell\le i,\,\ell\ne j\}$ of size $i-1$ and avoids $b_j\in F_i$, forcing $r_N(F_i\cap H)=i-1$.
\end{itemize}
Thus $\mathcal F|H$ in~\eqref{eq:shadow-flag} belongs to $\Fl(N|H)$ with the stated layers.
Finally, for $B\in\Bset(N|H)$ and $x\in F\minus H$, if $B+x\in\Tset(\mathcal F)$, then $B\subseteq H$ meets all $k-1$ layers $L_i(\mathcal F)\cap H$ ($i\ne j$), giving $B\in\Tset(\mathcal F|H)$ and $x\in L_j(\mathcal F)$.
Conversely, if $B\in\Tset(\mathcal F|H)$ and $x\in L_j(\mathcal F)$, then $B+x$ meets every layer of $\mathcal F$ in one element, giving $B+x\in\Tset(\mathcal F)$.
\end{proof}

For $\mathcal F\in\Fl(M|F)$ ($r_M(F)\ge1$) and $H\lessdot F$, define the downward shadow multiplicity
\begin{align}\label{eq:d-FH-def}
  d_{\mathcal F,H}=
  \begin{cases}
    \dfrac{|L_j(\mathcal F)|^2\,\tau(\mathcal F|H)}{\tau(\mathcal F)} & \text{if }H\text{ misses a unique layer }L_j(\mathcal F)\text{ of }\mathcal F,\\[6pt]
    0 & \text{if }H\text{ misses two or more layers of }\mathcal F.
  \end{cases}
\end{align}
Define the uniform-transversal lifting kernel $\Lambda_{\mathrm{lift}}:\Fl_{\le r}(M)\times\Ord(M)\to[0,1]$ by
\begin{align*}
  \Lambda_{\mathrm{lift}}(\mathcal F,T)=\frac{[\Phi(T)=\mathcal F]}{\tau(\mathcal F)},
\end{align*}
and for $z>0$ define the matrix $K_z$ on $\Fl_{\le r}(M)$ from $\mathcal F\in\Fl(M|F)$ by:
\begin{itemize}
\item $K_z(\mathcal F,\mathcal F+G)=p_zc_{G,F}/n$ for each upper cover $G\gtrdot F$, where $c_{G,F}=|G\minus F|$,
\item $K_z(\mathcal F,\mathcal F|H)=t_zd_{\mathcal F,H}/n$ for each lower cover $H\lessdot F$ missing a unique layer of $\mathcal F$ (whose destinations $\mathcal F|H$ have distinct top flats $H$),
\item $K_z(\mathcal F,\mathcal F)=1-\bigl(p_z(n-|F|)+t_z|F|\bigr)/n$, and $0$ on all other pairs.
\end{itemize}

\begin{lemma}[Conditional-transversal intertwining]\label{lem:flag-intertwining}
For every $z>0$:
\begin{enumerate}[label=(\alph*)]
\item\label{it:fi-stoch} $K_z$ is a row-stochastic Markov transition matrix on $\Fl_{\le r}(M)$ satisfying
\begin{align}\label{eq:flag-intertwining}
  \Lambda_{\mathrm{lift}}Q_z=K_z\Lambda_{\mathrm{lift}}.
\end{align}
\item\label{it:fi-stat} The flag distribution $\mu_z$ satisfies $\mu_z^\top\Lambda_{\mathrm{lift}}=\nu_z^\top$ and $\mu_zK_z=\mu_z$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~\ref{it:fi-stoch}, fix $\mathcal F\in\Fl(M|F)$ of rank $k$ and draw $T=(b_1,\dots,b_k)\sim\Lambda_{\mathrm{lift}}(\mathcal F,\cdot)$ uniformly from $\Tset_{\mathrm{ord}}(\mathcal F)$.
We evaluate $(\Lambda_{\mathrm{lift}}Q_z)(\mathcal F,T')$ across three cases for $T'\in\Ord(M)$:
\begin{itemize}
\item \emph{Births ($|T'|=k+1$).} By \Cref{lem:queue-oracle}\ref{it:qo-action}, $T$ moves to length $k+1$ if and only if $\xi=1$ and $e\in E\minus F$, yielding $T'=(b_1,\dots,b_k,e)\in\Tset_{\mathrm{ord}}(\mathcal F+G)$ where $G=\cl_M(F+e)\gtrdot F$.
Conversely, for any $G\gtrdot F$ and $T'=(b_1,\dots,b_k,e)\in\Tset_{\mathrm{ord}}(\mathcal F+G)$, we have $(b_1,\dots,b_k)\in\Tset_{\mathrm{ord}}(\mathcal F)$, $e\in G\minus F$, and $\tau(\mathcal F+G)=c_{G,F}\tau(\mathcal F)$, so
\begin{align*}
  (\Lambda_{\mathrm{lift}}Q_z)(\mathcal F,T')
  =\frac{1}{\tau(\mathcal F)}\cdot\frac{p_z}{n}
  =\frac{p_zc_{G,F}}{n}\cdot\frac{1}{\tau(\mathcal F+G)}
  =K_z(\mathcal F,\mathcal F+G)\Lambda_{\mathrm{lift}}(\mathcal F+G,T').
\end{align*}
\item \emph{Deaths ($|T'|=k-1$, when $k\ge1$).} If $T\in\Tset_{\mathrm{ord}}(\mathcal F)$ deletes $b_j$ to leave $T'$ spanning $H\lessdot F$, then applying \Cref{lem:shadow-flag} to $M|F$ shows that $H$ misses the unique layer $L_j(\mathcal F)$ and $T'\in\Tset_{\mathrm{ord}}(\mathcal F|H)$.
Conversely, fix $H\lessdot F$ missing the unique layer $L_j(\mathcal F)$ and fix $T'=(c_1,\dots,c_{j-1},c_{j+1},\dots,c_k)\in\Tset_{\mathrm{ord}}(\mathcal F|H)$.
By \Cref{lem:shadow-flag}\ref{it:sf-unique}, a tuple $T\in\Tset_{\mathrm{ord}}(\mathcal F)$ deletes one entry to leave $T'$ if and only if $T=(c_1,\dots,c_{j-1},b_j,c_{j+1},\dots,c_k)$ with $b_j\in L_j(\mathcal F)$, giving $|L_j(\mathcal F)|$ choices of $T$.
For each such $T$, a death request $e\in E$ deletes position $j$ if and only if $e\in F_j(T)\minus F_{j-1}(T)=L_j(\mathcal F)$, giving $|L_j(\mathcal F)|$ choices of $e$, each with probability $t_z/n$.
Summing over these $|L_j(\mathcal F)|^2$ pairs $(T,e)$ and using~\eqref{eq:d-FH-def} gives
\begin{align}\label{eq:death-pair-count}
  (\Lambda_{\mathrm{lift}}Q_z)(\mathcal F,T')
  =\frac{|L_j(\mathcal F)|^2}{\tau(\mathcal F)}\cdot\frac{t_z}{n}
  =\frac{t_zd_{\mathcal F,H}}{n}\cdot\frac{1}{\tau(\mathcal F|H)}
  =K_z(\mathcal F,\mathcal F|H)\Lambda_{\mathrm{lift}}(\mathcal F|H,T').
\end{align}
\item \emph{Holds ($T'=T$).} For every $T\in\Tset_{\mathrm{ord}}(\mathcal F)$, the queue holds at $T$ when ($\xi=1$ and $e\in F$) or ($\xi=0$ and $e\in E\minus F$), which has probability
\begin{align*}
  \frac{p_z|F|+t_z(n-|F|)}{n}=1-\frac{p_z(n-|F|)+t_z|F|}{n}=K_z(\mathcal F,\mathcal F),
\end{align*}
giving $(\Lambda_{\mathrm{lift}}Q_z)(\mathcal F,T)=K_z(\mathcal F,\mathcal F)\Lambda_{\mathrm{lift}}(\mathcal F,T)$.
\end{itemize}
All other entries of both matrices vanish, proving~\eqref{eq:flag-intertwining}.
Since $p_z(n-|F|)+t_z|F|\le n$, all entries of $K_z$ are nonnegative, and multiplying~\eqref{eq:flag-intertwining} on the right by $\one_{\Ord(M)}$ gives $K_z\one_{\Fl_{\le r}(M)}=\one_{\Fl_{\le r}(M)}$, proving~\ref{it:fi-stoch}.

For~\ref{it:fi-stat}, \Cref{lem:queue-oracle}\ref{it:qo-norm} gives $\mu_z^\top\Lambda_{\mathrm{lift}}=\nu_z^\top$, so~\eqref{eq:flag-intertwining} and \Cref{prop:queue-stationary} yield
\begin{align*}
  (\mu_z^\top K_z)\Lambda_{\mathrm{lift}}=\mu_z^\top\Lambda_{\mathrm{lift}}Q_z=\nu_z^\top Q_z=\nu_z^\top=\mu_z^\top\Lambda_{\mathrm{lift}}.
\end{align*}
Because the rows of $\Lambda_{\mathrm{lift}}$ have disjoint nonempty supports $\Tset_{\mathrm{ord}}(\mathcal F)$ and sum to $1$, right-multiplication by $\Lambda_{\mathrm{lift}}$ is injective on row vectors, giving $\mu_z^\top K_z=\mu_z^\top$.
\end{proof}

\section{Positive pair-space representation and flat-projection variance}\label{sec:pair-space}

Although $K_z$ is Markov on $\Fl_{\le r}(M)$, it is non-reversible and retains internal flag coordinates within each flat $F$.
In this section we embed complete flags into Euclidean spaces indexed by ordered pairs of ordinary bases and prove the copying, stationary-vector, and overlap identities (\Cref{lem:pair-frame,lem:copying-overlap}).
We then construct a self-adjoint operator $L_z$ intertwined with $n(I-K_z)$ (\Cref{lem:generator-intertwining}) and deduce a variance inequality for flat observables (\Cref{lem:cover-projection,cor:flat-source}) from \Cref{thm:flat-poincare,thm:compression}.

\subsection{Pair frames, copying isometries, and overlaps}

In~\eqref{eq:d-FH-def}, a death transition from $\mathcal F$ to $\mathcal F|H$ carries the squared layer size $|L_j(\mathcal F)|^2$: one factor counts the deleted entry $b_j\in L_j(\mathcal F)$ and the second counts the requested element $e\in L_j(\mathcal F)$.
To realise this quadratic factor as the adjoint of an isometric upward map, we represent each flag $\mathcal F$ inside the tensor square of the basis space, indexed by ordered \emph{pairs} of bases $(B,C)$, so that each coordinate contributes one factor of $|L_j(\mathcal F)|$.

Let $N$ be a loopless matroid of rank $s$ on $E(N)$.
Let $U_N=\RR^{\Bset(N)\times\Bset(N)}$, equipped with the standard orthonormal basis $(e_{(B,C)})_{(B,C)\in\Bset(N)\times\Bset(N)}$ and Euclidean inner product $\langle\cdot,\cdot\rangle$.
For each complete flag $\mathcal F\in\Fl(N)$, define the flag pair vector $a_{\mathcal F}\in U_N$, the aggregate vector $\kappa_N\in U_N$, and the flag subspace $V_N\subseteq U_N$ by
\begin{align}\label{eq:pair-vectors-def}
  a_{\mathcal F}=\frac{1}{\tau(\mathcal F)}\sum_{B,C\in\Tset(\mathcal F)}e_{(B,C)},\qquad
  \kappa_N=\sum_{\mathcal F\in\Fl(N)}\omega(\mathcal F)a_{\mathcal F},\qquad
  V_N=\operatorname{span}\{a_{\mathcal F}:\mathcal F\in\Fl(N)\}.
\end{align}
Every $u\in V_N$ is uniquely determined by $(\langle a_{\mathcal F},u\rangle)_{\mathcal F\in\Fl(N)}$, since $\langle a_{\mathcal F},u\rangle=0$ for all $\mathcal F\in\Fl(N)$ implies $\langle u,u\rangle=0$ for $u\in\operatorname{span}\{a_{\mathcal F}\}$.

For each hyperplane $H\in\Hy(N)$, let $c_H=|E(N)\minus H|\ge1$ and define the \emph{copying map} $\iota_H:U_{N|H}\to U_N$ on basis elements $(B,C)\in\Bset(N|H)\times\Bset(N|H)$ by
\begin{align}\label{eq:copying-map-def}
  \iota_He_{(B,C)}=\frac{1}{c_H}\sum_{x,y\in E(N)\minus H}e_{(B+x,C+y)}.
\end{align}

\begin{lemma}[Pair-frame and copying identities]\label{lem:pair-frame}
Let $N$ be a loopless matroid of rank $s$ on $E(N)$, and let $H\in\Hy(N)$ when $s\ge1$.
\begin{enumerate}[label=(\alph*)]
\item\label{it:pf-copy} We have $\|a_{\mathcal F}\|=1$ for every $\mathcal F\in\Fl(N)$.
Moreover, $\iota_H:U_{N|H}\to U_N$ is an isometry ($\iota_H^*\iota_H=I_{U_{N|H}}$) satisfying
\begin{align}\label{eq:copy-flag}
  \iota_Ha_{\mathcal G}=a_{\mathcal G+E(N)}\quad(\mathcal G\in\Fl(N|H)),\qquad
  \iota_H^*a_{\mathcal F}=\frac{d_{\mathcal F,H}}{c_H}a_{\mathcal F|H}\quad(\mathcal F\in\Fl(N)),
\end{align}
where the right-hand side of the second identity is $0$ when $d_{\mathcal F,H}=0$.
In particular, $\iota_HV_{N|H}\subseteq V_N$ and $\iota_H^*V_N\subseteq V_{N|H}$.
\item\label{it:pf-kappa} For every $\mathcal G\in\Fl(N|H)$, we have $\sum_{\mathcal F\in\Fl(N):\,\mathcal F|H=\mathcal G}\omega(\mathcal F)d_{\mathcal F,H}=c_H\omega(\mathcal G)$, and consequently
\begin{align}\label{eq:copy-kappa}
  \iota_H^*\kappa_N=\kappa_{N|H}\qquad\text{and}\qquad
  \sum_{H'\in\Hy(N)}c_{H'}\iota_{H'}\kappa_{N|H'}=|E(N)|\,\kappa_N.
\end{align}
\item\label{it:pf-norm} For every $\mathcal F\in\Fl(N)$, we have
\begin{align*}
  \langle a_{\mathcal F},\kappa_N\rangle=1\qquad\text{and}\qquad\|\kappa_N\|^2=b(N).
\end{align*}
\end{enumerate}
\end{lemma}

\begin{proof}
We check~\ref{it:pf-copy} via \Cref{lem:shadow-flag}, deduce~\ref{it:pf-kappa} from the insertion telescope (\Cref{lem:insertion-telescope}), and prove~\ref{it:pf-norm} by induction on $s$.

For~\ref{it:pf-copy}, $a_{\mathcal F}$ has $\tau(\mathcal F)^2$ nonzero entries, each equal to $1/\tau(\mathcal F)$, so $\|a_{\mathcal F}\|^2=1$.
Assume $s\ge1$ and fix $H\in\Hy(N)$.
For $B\in\Bset(N|H)$ and $x\in E(N)\minus H$, the set $B+x$ belongs to $\Bset(N)$ with $(B+x)\cap H=B$ and $(B+x)\minus H=\{x\}$.
Distinct pairs $(B,C)\in\Bset(N|H)^2$ therefore map under $\iota_H$ to vectors with disjoint supports, each having $c_H^2$ entries equal to $1/c_H$ and unit norm, so $\iota_H$ is an isometry.
For $\mathcal G\in\Fl(N|H)$, we have $\Tset(\mathcal G+E(N))=\{B+x:B\in\Tset(\mathcal G),\,x\in E(N)\minus H\}$ and $\tau(\mathcal G+E(N))=c_H\tau(\mathcal G)$, giving $\iota_Ha_{\mathcal G}=a_{\mathcal G+E(N)}$.

Next fix $\mathcal F\in\Fl(N)$ and $(B,C)\in\Bset(N|H)^2$.
Taking the inner product of~\eqref{eq:copying-map-def} with $a_{\mathcal F}$ gives
\begin{align*}
  \langle e_{(B,C)},\iota_H^*a_{\mathcal F}\rangle
  =\frac{1}{c_H\tau(\mathcal F)}\left(\sum_{x\in E(N)\minus H}[B+x\in\Tset(\mathcal F)]\right)\left(\sum_{y\in E(N)\minus H}[C+y\in\Tset(\mathcal F)]\right).
\end{align*}
By \Cref{lem:shadow-flag}, both factors vanish if $H$ misses two or more layers of $\mathcal F$, whereas if $H$ misses a unique layer $L_j(\mathcal F)$, the product equals $|L_j(\mathcal F)|^2[B\in\Tset(\mathcal F|H)][C\in\Tset(\mathcal F|H)]$.
Comparing with~\eqref{eq:d-FH-def} and~\eqref{eq:pair-vectors-def} gives $\iota_H^*a_{\mathcal F}=(d_{\mathcal F,H}/c_H)a_{\mathcal F|H}$, proving~\ref{it:pf-copy}.

For~\ref{it:pf-kappa}, fix $H\in\Hy(N)$, $\mathcal G\in\Fl(N|H)$, and one ordered transversal $T\in\Tset_{\mathrm{ord}}(\mathcal G)$.
For every $x\in E(N)\minus H$ and $1\le j\le s$, the tuple $T^{(x,j)}$ in \Cref{lem:insertion-telescope} spans $\cl_N(H+x)=E(N)$ because $H$ is a hyperplane of $N$.
Summing~\eqref{eq:insertion-telescope} over all $c_H$ elements $x\in E(N)\minus H$ gives
\begin{align}\label{eq:death-sum-unweighted}
  \sum_{(T',e)}\frac{1}{\phi(\Phi(T'))}=\frac{c_H}{\phi(\mathcal G)},
\end{align}
where $(T',e)$ ranges over all pairs of an ordered basis $T'\in\Ord(N)$ of length $s$ and an element $e\in E(N)$ whose death transition on $T'$ leaves $T$.
As counted before~\eqref{eq:death-pair-count}, a parent flag $\mathcal F\in\Fl(N)$ appears as $\Phi(T')$ in~\eqref{eq:death-sum-unweighted} if and only if $H$ misses a unique layer $L_j(\mathcal F)$ and $\mathcal F|H=\mathcal G$, in which case exactly $|L_j(\mathcal F)|^2$ pairs $(T',e)$ have $\Phi(T')=\mathcal F$.
Multiplying~\eqref{eq:death-sum-unweighted} by $\tau(\mathcal G)$ and using $\omega(\mathcal F)d_{\mathcal F,H}=|L_j(\mathcal F)|^2\tau(\mathcal G)/\phi(\mathcal F)$ yields
\begin{align*}
  \sum_{\mathcal F\in\Fl(N):\,\mathcal F|H=\mathcal G}\omega(\mathcal F)d_{\mathcal F,H}=c_H\omega(\mathcal G).
\end{align*}
Applying $\iota_H^*$ to $\kappa_N$ via~\eqref{eq:copy-flag} therefore gives
\begin{align*}
  \iota_H^*\kappa_N
  =\sum_{\mathcal G\in\Fl(N|H)}\left(\frac{1}{c_H}\sum_{\mathcal F\in\Fl(N):\,\mathcal F|H=\mathcal G}\omega(\mathcal F)d_{\mathcal F,H}\right)a_{\mathcal G}
  =\sum_{\mathcal G\in\Fl(N|H)}\omega(\mathcal G)a_{\mathcal G}
  =\kappa_{N|H}.
\end{align*}
For the second identity in~\eqref{eq:copy-kappa}, partitioning $\Fl(N)$ by its penultimate flat $H'\in\Hy(N)$ and using $\omega(\mathcal G+E(N))=(c_{H'}/|E(N)|)\omega(\mathcal G)$ together with $\iota_{H'}a_{\mathcal G}=a_{\mathcal G+E(N)}$ gives
\begin{align*}
  \sum_{H'\in\Hy(N)}c_{H'}\iota_{H'}\kappa_{N|H'}
  =\sum_{H'\in\Hy(N)}\sum_{\mathcal G\in\Fl(N|H')}c_{H'}\omega(\mathcal G)a_{\mathcal G+E(N)}
  =|E(N)|\,\kappa_N,
\end{align*}
proving~\ref{it:pf-kappa}.

For~\ref{it:pf-norm}, we prove $\langle a_{\mathcal F},\kappa_N\rangle=1$ by induction on $s$.
In rank $0$, $\kappa_N=a_{(\varnothing)}$ has unit norm.
For $s\ge1$, express $\mathcal F$ as $\mathcal G+E(N)$ with $H=F_{s-1}\in\Hy(N)$ and $\mathcal G\in\Fl(N|H)$.
Then~\eqref{eq:copy-flag},~\eqref{eq:copy-kappa}, and the induction hypothesis on $N|H$ give
\begin{align*}
  \langle a_{\mathcal F},\kappa_N\rangle
  =\langle\iota_Ha_{\mathcal G},\kappa_N\rangle
  =\langle a_{\mathcal G},\iota_H^*\kappa_N\rangle
  =\langle a_{\mathcal G},\kappa_{N|H}\rangle
  =1.
\end{align*}
Consequently, $\|\kappa_N\|^2=\sum_{\mathcal F\in\Fl(N)}\omega(\mathcal F)\langle a_{\mathcal F},\kappa_N\rangle=\sum_{\mathcal F\in\Fl(N)}\omega(\mathcal F)=b(N)$ by \Cref{lem:flag-weight-sum}.
\end{proof}

We next record the overlap between copying maps of distinct hyperplanes, used in \Cref{sec:compression}.
For $K\lessdot H$ in $\Lat(N)$, recall $c_{H,K}=|H\minus K|$ and let $\iota_{H,K}:U_{N|K}\to U_{N|H}$ denote the copying map of $K\in\Hy(N|H)$.

\begin{lemma}[Overlap of copying maps]\label{lem:copying-overlap}
Let $N$ be a loopless matroid of rank $s\ge1$, let $H,H'\in\Hy(N)$ be distinct hyperplanes, and let $K=H\cap H'$.
\begin{enumerate}[label=(\alph*)]
\item\label{it:ov-zero} If $K\notin\Co(N)$, then $\iota_H^*\iota_{H'}=0$.
\item\label{it:ov-coline} If $K\in\Co(N)$, then
\begin{align*}
  c_Hc_{H'}\iota_H^*\iota_{H'}=c_{H,K}c_{H',K}\iota_{H,K}\iota_{H',K}^*.
\end{align*}
\end{enumerate}
\end{lemma}

\begin{proof}
For $B\in\Bset(N|H)$ and $B'\in\Bset(N|H')$, define the single-basis overlap count
\begin{align*}
  N(B,B')=\sum_{x\in E(N)\minus H}\sum_{x'\in E(N)\minus H'}[B+x=B'+x'].
\end{align*}
By~\eqref{eq:copying-map-def}, for all $(B,C)\in\Bset(N|H)^2$ and $(B',C')\in\Bset(N|H')^2$, we have
\begin{align}\label{eq:overlap-entry}
  \langle e_{(B,C)},c_Hc_{H'}\iota_H^*\iota_{H'}e_{(B',C')}\rangle=N(B,B')N(C,C').
\end{align}

Suppose $B+x=B'+x'$ for some $x\in E(N)\minus H$ and $x'\in E(N)\minus H'$, and let $\widetilde B=B+x\in\Bset(N)$.
Because $H$ and $H'$ are distinct flats of rank $s-1$, their intersection $K=H\cap H'$ has rank at most $s-2$.
Thus $x\ne x'$ (otherwise $B=B'\subseteq K$ would have size $s-1$), so $I=\widetilde B-x-x'=B\cap B'\subseteq K$ is independent of size $s-2$, forcing $r_N(K)=s-2$, that is, $K\in\Co(N)$.
When $K\notin\Co(N)$, we therefore have $N(B,B')=0$ for all $(B,B')$, proving~\ref{it:ov-zero}.

Now assume $K\in\Co(N)$.
In the relation $B+x=B'+x'$ above, $I=B\cap B'$ belongs to $\Bset(N|K)$, the element $z=x'\in B\minus I$ lies in $H\minus K$, and $z'=x\in B'\minus I$ lies in $H'\minus K$, so $(B,B')=(I+z,I+z')$.
Conversely, for any $I\in\Bset(N|K)$, $z\in H\minus K$, and $z'\in H'\minus K$, we have $z'\notin H$ (as $H\cap H'=K$) and $z\notin H'$, so $I+z+z'\in\Bset(N)$, and $(x,x')=(z',z)$ is the unique pair with $(I+z)+x=(I+z')+x'$.
Since $I=B\cap B'$ is uniquely determined by $(B,B')$, we obtain
\begin{align*}
  N(B,B')=\sum_{I\in\Bset(N|K)}\sum_{z\in H\minus K}\sum_{z'\in H'\minus K}[B=I+z]\,[B'=I+z'].
\end{align*}
Substituting this formula for $N(B,B')$ and $N(C,C')$ into~\eqref{eq:overlap-entry} and comparing with~\eqref{eq:copying-map-def} for $\iota_{H,K}$ and $\iota_{H',K}$ gives
\begin{align*}
  N(B,B')N(C,C')=\bigl\langle\iota_{H,K}^*e_{(B,C)},c_{H,K}c_{H',K}\iota_{H',K}^*e_{(B',C')}\bigr\rangle,
\end{align*}
proving~\ref{it:ov-coline}.
\end{proof}

\subsection{Self-adjoint generator on the direct sum of pair spaces}

For our loopless matroid $M$ of rank $r\ge1$ on $E$, abbreviate $U_F=U_{M|F}$, $V_F=V_{M|F}$, and $\kappa_F=\kappa_{M|F}$ for each $F\in\Lat(M)$, and for every covering pair $H\lessdot F$ in $\Lat(M)$ let $\iota_{F,H}:U_H\to U_F$ denote the copying map of $H\in\Hy(M|F)$.
Let
\begin{align*}
  \Vsp=\bigoplus_{F\in\Lat(M)}V_F,\qquad \kappa=(\kappa_F)_{F\in\Lat(M)}\in\Vsp,
\end{align*}
and define the linear readout map $R:\Vsp\to\RR^{\Fl_{\le r}(M)}$ by
\begin{align*}
  (Ru)(\mathcal F)=\langle a_{\mathcal F},u_F\rangle\qquad\text{for }u=(u_F)_{F\in\Lat(M)}\in\Vsp\text{ and }\mathcal F\in\Fl(M|F).
\end{align*}
Because each $u_F\in V_F$ is determined by $(\langle a_{\mathcal F},u_F\rangle)_{\mathcal F\in\Fl(M|F)}$, the map $R$ is injective on $\Vsp$.
By \Cref{lem:pair-frame}\ref{it:pf-norm}, for any flat function $h:\Lat(M)\to\RR$, letting $h\kappa=(h(F)\kappa_F)_{F\in\Lat(M)}\in\Vsp$, we have $(R(h\kappa))(\mathcal F)=h(F)$ for all $\mathcal F\in\Fl(M|F)$, and in particular $R\kappa=\one_{\Fl_{\le r}(M)}$.

For $z>0$, define the fugacity-weighted inner product on $\Vsp$ by
\begin{align*}
  \langle u,v\rangle_z=\sum_{F\in\Lat(M)}z^{j_F}\langle u_F,v_F\rangle\qquad(u,v\in\Vsp),
\end{align*}
and define the pair generator $L_z:\Vsp\to\Vsp$ blockwise for $F\in\Lat(M)$ by
\begin{align}\label{eq:Lgen-def}
  (L_zu)_F
  =\bigl(p_z(n-|F|)+t_z|F|\bigr)u_F
  -p_z\sum_{G\gtrdot F}c_{G,F}\iota_{G,F}^*u_G
  -t_z\sum_{H\lessdot F}c_{F,H}\iota_{F,H}u_H,
\end{align}
which preserves $\Vsp$ by \Cref{lem:pair-frame}\ref{it:pf-copy}.
For each nonempty flat $F\in\Lat(M)\minus\{\varnothing\}$, define the \emph{cover quadratic form} at $F$ on $U_F\times\bigoplus_{H\lessdot F}U_H$ by
\begin{align}\label{eq:QF-def}
  Q_F\bigl(u_F,(v_H)_{H\lessdot F}\bigr)
  =|F|\,\|u_F\|^2-2\left\langle u_F,\sum_{H\lessdot F}c_{F,H}\iota_{F,H}v_H\right\rangle+\sum_{H\lessdot F}c_{F,H}\|v_H\|^2.
\end{align}

\begin{lemma}[Intertwining and Dirichlet-form decomposition of $L_z$]\label{lem:generator-intertwining}
For every $z>0$:
\begin{enumerate}[label=(\alph*)]
\item\label{it:gi-inter} On $\Vsp$, we have $n(I-K_z)R=RL_z$, equivalently $\frac12(I+K_z)R=R\bigl(I-\frac{1}{2n}L_z\bigr)$, and $L_z\kappa=0$.
\item\label{it:gi-sym} The operator $L_z$ is self-adjoint with respect to $\langle\cdot,\cdot\rangle_z$, and for every $u\in\Vsp$,
\begin{align}\label{eq:Dirichlet-QF}
  \langle u,L_zu\rangle_z=t_z\sum_{F\in\Lat(M)\minus\{\varnothing\}}z^{j_F}Q_F\bigl(u_F,(u_H)_{H\lessdot F}\bigr).
\end{align}
\end{enumerate}
\end{lemma}

\begin{proof}
For~\ref{it:gi-inter}, fix $u\in\Vsp$, $F\in\Lat(M)$, and $\mathcal F\in\Fl(M|F)$.
By the definition of $K_z$ and~\eqref{eq:copy-flag},
\begin{align*}
  \bigl(n(I-K_z)Ru\bigr)(\mathcal F)
  &=\bigl(p_z(n-|F|)+t_z|F|\bigr)\langle a_{\mathcal F},u_F\rangle
    -p_z\sum_{G\gtrdot F}c_{G,F}\langle\iota_{G,F}a_{\mathcal F},u_G\rangle\\
  &\quad-t_z\sum_{H\lessdot F}c_{F,H}\langle\iota_{F,H}^*a_{\mathcal F},u_H\rangle
  =\bigl\langle a_{\mathcal F},(L_zu)_F\bigr\rangle
  =(RL_zu)(\mathcal F),
\end{align*}
proving $n(I-K_z)R=RL_z$ and hence $\frac12(I+K_z)R=\bigl(I-\frac{1}{2}(I-K_z)\bigr)R=R\bigl(I-\frac{1}{2n}L_z\bigr)$.
Applying $n(I-K_z)R=RL_z$ to $\kappa$ gives $RL_z\kappa=n(I-K_z)\one_{\Fl_{\le r}(M)}=0$, and injectivity of $R$ on $\Vsp$ yields $L_z\kappa=0$.

For~\ref{it:gi-sym}, every covering pair $H\lessdot F$ satisfies $j_H=j_F+1$ and $z^{j_H}p_z=z^{j_F+1}p_z=z^{j_F}t_z$.
Consequently, for all $u,v\in\Vsp$,
\begin{align*}
  \sum_{F\in\Lat(M)}z^{j_F}p_z\sum_{G\gtrdot F}c_{G,F}\langle u_F,\iota_{G,F}^*v_G\rangle
  &=\sum_{H\lessdot F}z^{j_H}p_zc_{F,H}\langle\iota_{F,H}u_H,v_F\rangle\\
  &=\sum_{F\in\Lat(M)}z^{j_F}t_z\sum_{H\lessdot F}c_{F,H}\langle\iota_{F,H}u_H,v_F\rangle,
\end{align*}
proving $\langle u,L_zv\rangle_z=\langle L_zu,v\rangle_z$.
Letting $v=u$, using $\sum_{F\gtrdot H}c_{F,H}=n-|H|$ for each $H\in\Lat(M)$ gives
\begin{align*}
  \sum_{H\in\Lat(M)}z^{j_H}p_z(n-|H|)\|u_H\|^2
  =\sum_{H\lessdot F}z^{j_H}p_zc_{F,H}\|u_H\|^2
  =t_z\sum_{F\in\Lat(M)\minus\{\varnothing\}}z^{j_F}\sum_{H\lessdot F}c_{F,H}\|u_H\|^2.
\end{align*}
Since $|\varnothing|=0$, combining the diagonal and off-diagonal sums in $\langle u,L_zu\rangle_z$ yields~\eqref{eq:Dirichlet-QF}.
\end{proof}

\subsection{Variance bound for flat projections}

To bound $\langle u,L_zu\rangle_z$ from below by the variance of the flat projections of $u$, we state the two geometric theorems proved in \Cref{sec:hyperplane,sec:compression}.

\begin{theorem}[Poincar\'e inequality on the lattice of flats]\label{thm:flat-poincare}
Let $M$ be a loopless matroid on $E$, and let $z>0$.
For every function $f:\Lat(M)\to\RR$,
\begin{align}\label{eq:flat-poincare}
  \Var_{\pi_z}[f]\le\frac{t_z}{Z_M(z)}\sum_{H\lessdot F}b_Hz^{j_F}(f_F-f_H)^2.
\end{align}
\end{theorem}

\begin{theorem}[Positive pair-space compression]\label{thm:compression}
Let $N$ be a loopless matroid of rank $d\ge1$ on $E(N)$.
For arbitrary vectors $v_H\in U_{N|H}$ ($H\in\Hy(N)$), let $s=\sum_{H\in\Hy(N)}c_H\iota_Hv_H\in U_N$, where $c_H=|E(N)\minus H|$.
Then
\begin{align}\label{eq:compression}
  \|s\|^2-\frac{\langle s,\kappa_N\rangle^2}{b(N)}
  \le|E(N)|\sum_{H\in\Hy(N)}\left(c_H\|v_H\|^2-\frac{\langle v_H,\kappa_{N|H}\rangle^2}{b_N(H)}\right).
\end{align}
\end{theorem}

The right-hand side of~\eqref{eq:flat-poincare} is the Dirichlet form of an auxiliary reversible continuous-time cover chain on $\Lat(M)$, used as a device for the analysis only and never simulated by the algorithm.

For $F\in\Lat(M)$ and $w\in U_F$, define the flat projection $m_F(w)=\langle w,\kappa_F\rangle/b_F$.

\begin{lemma}[Projection of the cover quadratic form]\label{lem:cover-projection}
For every nonempty flat $F\in\Lat(M)\minus\{\varnothing\}$, every $u_F\in U_F$, and all $(v_H)_{H\lessdot F}\in\bigoplus_{H\lessdot F}U_H$,
\begin{align*}
  Q_F\bigl(u_F,(v_H)_{H\lessdot F}\bigr)\ge\sum_{H\lessdot F}b_H\bigl(m_H(v_H)-m_F(u_F)\bigr)^2.
\end{align*}
\end{lemma}

\begin{proof}
Fix $F\ne\varnothing$, so $r_M(F)\ge1$ and $|F|\ge1$.
Polarising $Q_F$ in~\eqref{eq:QF-def}, its symmetric bilinear form evaluated against $(\kappa_F,(\kappa_H)_{H\lessdot F})$ equals
\begin{align*}
  |F|\langle u_F,\kappa_F\rangle-\left\langle u_F,\sum_{H\lessdot F}c_{F,H}\iota_{F,H}\kappa_H\right\rangle-\sum_{H\lessdot F}c_{F,H}\langle\iota_{F,H}^*\kappa_F,v_H\rangle+\sum_{H\lessdot F}c_{F,H}\langle v_H,\kappa_H\rangle=0
\end{align*}
for all $(u_F,(v_H)_{H\lessdot F})$ by \Cref{lem:pair-frame}\ref{it:pf-kappa} applied to $M|F$.
Letting $\alpha=m_F(u_F)$, $\widetilde u_F=u_F-\alpha\kappa_F$, and $\widetilde v_H=v_H-\alpha\kappa_H$ ($H\lessdot F$), bilinearity therefore gives $Q_F(\widetilde u_F,(\widetilde v_H)_{H\lessdot F})=Q_F(u_F,(v_H)_{H\lessdot F})$, with $\langle\widetilde u_F,\kappa_F\rangle=0$.

Let $s=\sum_{H\lessdot F}c_{F,H}\iota_{F,H}\widetilde v_H$ and let $s^\circ=s-(\langle s,\kappa_F\rangle/b_F)\kappa_F$, so $\langle\widetilde u_F,s\rangle=\langle\widetilde u_F,s^\circ\rangle$ and $\|s^\circ\|^2=\|s\|^2-\langle s,\kappa_F\rangle^2/b_F$.
Completing the square in $\widetilde u_F$ inside~\eqref{eq:QF-def} yields
\begin{align*}
  Q_F\bigl(\widetilde u_F,(\widetilde v_H)_{H\lessdot F}\bigr)
  &=|F|\,\left\|\widetilde u_F-\frac{1}{|F|}s^\circ\right\|^2-\frac{1}{|F|}\|s^\circ\|^2+\sum_{H\lessdot F}c_{F,H}\|\widetilde v_H\|^2\\
  &\ge\sum_{H\lessdot F}c_{F,H}\|\widetilde v_H\|^2-\frac{1}{|F|}\left(\|s\|^2-\frac{\langle s,\kappa_F\rangle^2}{b_F}\right).
\end{align*}
Applying \Cref{thm:compression} to $N=M|F$ and $(\widetilde v_H)_{H\lessdot F}$ bounds the subtracted term above by
\begin{align*}
  \sum_{H\lessdot F}\left(c_{F,H}\|\widetilde v_H\|^2-\frac{\langle\widetilde v_H,\kappa_H\rangle^2}{b_H}\right),
\end{align*}
which cancels $\sum_{H\lessdot F}c_{F,H}\|\widetilde v_H\|^2$ and leaves
\begin{equation*}
  Q_F\bigl(u_F,(v_H)_{H\lessdot F}\bigr)
  \ge\sum_{H\lessdot F}\frac{\langle\widetilde v_H,\kappa_H\rangle^2}{b_H}
  =\sum_{H\lessdot F}b_H\bigl(m_H(v_H)-m_F(u_F)\bigr)^2.\qedhere
\end{equation*}
\end{proof}

\begin{corollary}[Dirichlet-form control of flat observables]\label{cor:flat-source}
Let $z>0$ and let $u=(u_F)_{F\in\Lat(M)}\in\Vsp$, with flat projections $m(u)=(m_F(u_F))_{F\in\Lat(M)}$.
Then $\langle u,L_zu\rangle_z\ge0$,
\begin{align}\label{eq:var-m-le-dirichlet}
  \Var_{\pi_z}[m(u)]\le\frac{\langle u,L_zu\rangle_z}{Z_M(z)},
\end{align}
and for every function $h:\Lat(M)\to\RR$ satisfying $\E_{\pi_z}[h]=0$,
\begin{align}\label{eq:flat-source}
  \left|\frac{\langle h\kappa,u\rangle_z}{Z_M(z)}\right|^2\le\Var_{\pi_z}[h]\,\frac{\langle u,L_zu\rangle_z}{Z_M(z)}.
\end{align}
\end{corollary}

\begin{proof}
Combining~\eqref{eq:Dirichlet-QF}, \Cref{lem:cover-projection}, and \Cref{thm:flat-poincare} applied to $f=m(u)$ gives
\begin{align*}
  \frac{\langle u,L_zu\rangle_z}{Z_M(z)}
  \ge\frac{t_z}{Z_M(z)}\sum_{H\lessdot F}b_Hz^{j_F}\bigl(m_F(u_F)-m_H(u_H)\bigr)^2
  \ge\Var_{\pi_z}[m(u)]\ge0,
\end{align*}
proving $\langle u,L_zu\rangle_z\ge0$ and~\eqref{eq:var-m-le-dirichlet}.
For any $h:\Lat(M)\to\RR$ with $\E_{\pi_z}[h]=0$, since $\langle\kappa_F,u_F\rangle=b_Fm_F(u_F)$, we have
\begin{align*}
  \frac{\langle h\kappa,u\rangle_z}{Z_M(z)}
  =\sum_{F\in\Lat(M)}\frac{b_Fz^{j_F}}{Z_M(z)}h(F)m_F(u_F)
  =\E_{\pi_z}\bigl[h\,m(u)\bigr]
  =\Cov_{\pi_z}\bigl[h,m(u)\bigr].
\end{align*}
Applying Cauchy--Schwarz and~\eqref{eq:var-m-le-dirichlet} yields~\eqref{eq:flat-source}.
\end{proof}

\section{Discrete simulated annealing and the FPRAS}\label{sec:annealing}

We now use \Cref{cor:flat-source} to analyse discrete simulated annealing along a cooling schedule $z_0>z_1>\dots>z_{k_*}>0$ driven by the lazy queue $P_z=\frac12(I+Q_z)$.
We first establish symmetry, spectral bounds, and coordinatewise nonnegativity of the lazy propagator $S_z$, together with an exact vector-product formula for $\E[\sqrt{R_W}]$ (\Cref{lem:lazy-operator,lem:path-identities}).
We next bound the Hellinger drift $1-\E[\sqrt{R_W}]$ via a discrete energy telescope (\Cref{prop:annealing-concentration}), and then present the finite-precision algorithm (\Cref{alg:fpras}) and prove \Cref{thm:main}.

\subsection{Symmetric propagation and the square-root moment}

Equip $\Vsp=\bigoplus_{F\in\Lat(M)}V_F$ with the unweighted Euclidean inner product $\langle u,v\rangle=\sum_{F\in\Lat(M)}\langle u_F,v_F\rangle$.
For $z>0$, define $D_z=\operatorname{diag}(z^{j_F}I_{V_F})$, so $\langle u,v\rangle_z=\langle D_z^{1/2}u,D_z^{1/2}v\rangle$, and define the unit stationary vector and lazy propagator on $\Vsp$ by
\begin{align}\label{eq:psi-Sz-def}
  \psi_z=\frac{D_z^{1/2}\kappa}{\sqrt{Z_M(z)}},\qquad
  S_z=I-\frac{1}{2n}D_z^{1/2}L_zD_z^{-1/2}.
\end{align}
Substituting $u=D_z^{-1/2}e$ ($e\in\Vsp$) into~\eqref{eq:flat-source} and multiplying by $Z_M(z)$ gives
\begin{align}\label{eq:source-unweighted}
  |\langle h\psi_z,e\rangle|^2\le2n\Var_{\pi_z}[h]\,\langle e,(I-S_z)e\rangle\qquad\text{for all }e\in\Vsp\text{ and }h:\Lat(M)\to\RR\text{ with }\E_{\pi_z}[h]=0.
\end{align}

\begin{lemma}[Properties of the lazy propagator $S_z$]\label{lem:lazy-operator}
For every $z>0$:
\begin{enumerate}[label=(\alph*)]
\item\label{it:lo-sym} The operator $S_z$ maps $\Vsp$ into $\Vsp$, is self-adjoint on $(\Vsp,\langle\cdot,\cdot\rangle)$, and satisfies $\|\psi_z\|=1$, $S_z\psi_z=\psi_z$, and
\begin{align}\label{eq:Sz-spectrum}
  0\preceq S_z\preceq I,\qquad I-S_z^2\succeq I-S_z\succeq0\quad\text{on }\Vsp.
\end{align}
\item\label{it:lo-nonneg} Viewing $\Vsp\subseteq\bigoplus_{F\in\Lat(M)}U_F$ in the standard basis-pair coordinates, if $v\in\Vsp$ has nonnegative coordinates, then so does $S_zv$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~\ref{it:lo-sym}, \Cref{lem:generator-intertwining} shows that $D_z^{1/2}L_zD_z^{-1/2}$ is self-adjoint on $(\Vsp,\langle\cdot,\cdot\rangle)$ and annihilates $\psi_z$.
Hence $S_z$ is self-adjoint with $S_z\psi_z=\psi_z$.
Moreover, \Cref{lem:pair-frame}\ref{it:pf-norm} and~\eqref{eq:Z-def} give $\|\psi_z\|^2=Z_M(z)^{-1}\sum_{F\in\Lat(M)}b_Fz^{j_F}=1$.
For every $e\in\Vsp$, \Cref{cor:flat-source} gives
\begin{align*}
  2n\langle e,(I-S_z)e\rangle=\bigl\langle D_z^{-1/2}e,L_zD_z^{-1/2}e\bigr\rangle_z\ge0,
\end{align*}
so every eigenvalue of $S_z$ on $\Vsp$ is at most $1$.
Conversely, if $v\in\Vsp\minus\{0\}$ satisfies $S_zv=\mu v$, let $u=D_z^{-1/2}v\ne0$, so $(I-\frac{1}{2n}L_z)u=\mu u$.
By injectivity of $R$ on $\Vsp$ and \Cref{lem:generator-intertwining}\ref{it:gi-inter}, the nonzero vector $g=Ru$ satisfies $\frac12(I+K_z)g=\mu g$.
Because $K_z$ is row-stochastic (\Cref{lem:flag-intertwining}\ref{it:fi-stoch}), $|2\mu-1|\,\|g\|_\infty=\|K_zg\|_\infty\le\|g\|_\infty$, forcing $\mu\ge0$.
Thus every eigenvalue $\mu$ of $S_z$ lies in $[0,1]$, for which $1-\mu^2=(1-\mu)(1+\mu)\ge1-\mu\ge0$, proving~\eqref{eq:Sz-spectrum}.

For~\ref{it:lo-nonneg}, every upper cover $G\gtrdot F$ satisfies $z^{(j_F-j_G)/2}p_z=z^{1/2}p_z=\sqrt{p_zt_z}$, and every lower cover $H\lessdot F$ satisfies $z^{(j_F-j_H)/2}t_z=z^{-1/2}t_z=\sqrt{p_zt_z}$.
Expanding~\eqref{eq:Lgen-def} and~\eqref{eq:psi-Sz-def} gives, for $v\in\Vsp$ and $F\in\Lat(M)$,
\begin{align*}
  (S_zv)_F
  =\left(1-\frac{p_z(n-|F|)+t_z|F|}{2n}\right)v_F
   +\frac{\sqrt{p_zt_z}}{2n}\left(\sum_{G\gtrdot F}c_{G,F}\iota_{G,F}^*v_G+\sum_{H\lessdot F}c_{F,H}\iota_{F,H}v_H\right).
\end{align*}
Here $1-(p_z(n-|F|)+t_z|F|)/(2n)\ge1/2>0$, $\sqrt{p_zt_z}/(2n)>0$, and $\iota_{F,H}$ and $\iota_{G,F}^*$ have nonnegative entries in the standard basis by~\eqref{eq:copying-map-def}, proving~\ref{it:lo-nonneg}.
\end{proof}

Given a cooling schedule $z_0>z_1>\dots>z_{k_*}>0$, consider the stationary-start trajectory $(T_0,T_1,\dots,T_{k_*})$ where $T_0\sim\nu_{z_0}$ and $T_i$ is drawn from $P_{z_i}(T_{i-1},\cdot)=\frac12(I+Q_{z_i})(T_{i-1},\cdot)$ for $1\le i\le k_*$.
Define the annealing weight and normalised ratio
\begin{align*}
  W=\prod_{i=1}^{k_*}\left(\frac{z_i}{z_{i-1}}\right)^{J(T_{i-1})},\qquad
  R_W=\frac{W}{Z_M(z_{k_*})/Z_M(z_0)}.
\end{align*}

\begin{lemma}[Exact finite annealing identities]\label{lem:path-identities}
Along any schedule $z_0>z_1>\dots>z_{k_*}>0$ started at $T_0\sim\nu_{z_0}$, we have
\begin{align}\label{eq:first-moment-W}
  \E[W]=\frac{Z_M(z_{k_*})}{Z_M(z_0)},\qquad \E[R_W]=1,
\end{align}
and, letting $y_0=\psi_{z_0}$ and $y_i=S_{z_i}y_{i-1}$ for $1\le i\le k_*$,
\begin{align}\label{eq:sqrt-moment-W}
  \E\bigl[\sqrt{R_W}\bigr]=\bigl\langle\psi_{z_0},S_{z_1}\cdots S_{z_{k_*}}\psi_{z_{k_*}}\bigr\rangle=\langle\psi_{z_{k_*}},y_{k_*}\rangle.
\end{align}
\end{lemma}

\begin{proof}
For~\eqref{eq:first-moment-W}, let $W_i=\prod_{\ell=1}^i(z_\ell/z_{\ell-1})^{J(T_{\ell-1})}$ and $w_i(T)=\E\bigl[W_i\,[T_i=T]\bigr]$ for $0\le i\le k_*$ and $T\in\Ord(M)$.
We claim $w_i(T)=\rho_{z_i}(T)/Z_M(z_0)$ for every $0\le i\le k_*$.
At $i=0$, $w_0=\nu_{z_0}=\rho_{z_0}/Z_M(z_0)$.
If the claim holds at $i-1$, then using $(z_i/z_{i-1})^{J(T')}\rho_{z_{i-1}}(T')=\rho_{z_i}(T')=Z_M(z_i)\nu_{z_i}(T')$ and $\nu_{z_i}P_{z_i}=\nu_{z_i}$ (\Cref{prop:queue-stationary}) gives
\begin{align*}
  w_i(T)
  =\sum_{T'\in\Ord(M)}w_{i-1}(T')\left(\frac{z_i}{z_{i-1}}\right)^{J(T')}P_{z_i}(T',T)
  =\frac{Z_M(z_i)}{Z_M(z_0)}(\nu_{z_i}P_{z_i})(T)
  =\frac{\rho_{z_i}(T)}{Z_M(z_0)}.
\end{align*}
Summing $w_{k_*}(T)$ over $T\in\Ord(M)$ via \Cref{lem:queue-oracle}\ref{it:qo-norm} proves~\eqref{eq:first-moment-W}.

For~\eqref{eq:sqrt-moment-W}, define $g_i:\Ord(M)\to\RR$ for $0\le i\le k_*$ by
\begin{align*}
  g_i(T)=\E\!\left[\prod_{\ell=i+1}^{k_*}\left(\frac{z_\ell}{z_{\ell-1}}\right)^{J(T_{\ell-1})/2}\,\middle|\,T_i=T\right],
\end{align*}
so $g_{k_*}=\one_{\Ord(M)}$ and $g_{i-1}(T)=(z_i/z_{i-1})^{J(T)/2}(P_{z_i}g_i)(T)$ for $1\le i\le k_*$.
Let $x_{k_*}=\psi_{z_{k_*}}$ and $x_{i-1}=S_{z_i}x_i$ for $1\le i\le k_*$.
We claim that $\Lambda_{\mathrm{lift}}g_i=\sqrt{Z_M(z_{k_*})}\,R(D_{z_i}^{-1/2}x_i)$ for every $0\le i\le k_*$.
At $i=k_*$, we have $\Lambda_{\mathrm{lift}}\one_{\Ord(M)}=\one_{\Fl_{\le r}(M)}=R\kappa=\sqrt{Z_M(z_{k_*})}\,R(D_{z_{k_*}}^{-1/2}\psi_{z_{k_*}})$.
Assuming the claim at $i$, fix $F\in\Lat(M)$ and $\mathcal F\in\Fl(M|F)$.
Since $J(T)=j_F$ whenever $\Phi(T)=\mathcal F$, \Cref{lem:flag-intertwining}\ref{it:fi-stoch} and \Cref{lem:generator-intertwining}\ref{it:gi-inter} yield
\begin{align*}
  (\Lambda_{\mathrm{lift}}g_{i-1})(\mathcal F)
  &=\left(\frac{z_i}{z_{i-1}}\right)^{j_F/2}\bigl(\Lambda_{\mathrm{lift}}P_{z_i}g_i\bigr)(\mathcal F)
   =\left(\frac{z_i}{z_{i-1}}\right)^{j_F/2}\bigl(\tfrac12(I+K_{z_i})\Lambda_{\mathrm{lift}}g_i\bigr)(\mathcal F)\\
  &=\sqrt{Z_M(z_{k_*})}\,\left(\frac{z_i}{z_{i-1}}\right)^{j_F/2}R\Bigl(\bigl(I-\tfrac{1}{2n}L_{z_i}\bigr)D_{z_i}^{-1/2}x_i\Bigr)(\mathcal F)\\
  &=\sqrt{Z_M(z_{k_*})}\,R\bigl(D_{z_{i-1}}^{-1/2}S_{z_i}x_i\bigr)(\mathcal F)
   =\sqrt{Z_M(z_{k_*})}\,R\bigl(D_{z_{i-1}}^{-1/2}x_{i-1}\bigr)(\mathcal F),
\end{align*}
completing the backward induction.
At $i=0$, \Cref{lem:flag-intertwining}\ref{it:fi-stat} and $\sum_{\mathcal F\in\Fl(M|F)}\omega(\mathcal F)a_{\mathcal F}=\kappa_F$ give
\begin{align*}
  \E\bigl[\sqrt{W}\bigr]
  =\nu_{z_0}^\top g_0
  =\mu_{z_0}^\top(\Lambda_{\mathrm{lift}}g_0)
  =\frac{\sqrt{Z_M(z_{k_*})}}{Z_M(z_0)}\sum_{F\in\Lat(M)}z_0^{j_F}\bigl\langle\kappa_F,\bigl(D_{z_0}^{-1/2}x_0\bigr)_F\bigr\rangle
  =\sqrt{\frac{Z_M(z_{k_*})}{Z_M(z_0)}}\,\langle\psi_{z_0},x_0\rangle.
\end{align*}
Dividing by $\sqrt{Z_M(z_{k_*})/Z_M(z_0)}$ gives the first equality in~\eqref{eq:sqrt-moment-W}, and self-adjointness of each $S_{z_i}$ (\Cref{lem:lazy-operator}\ref{it:lo-sym}) gives $(S_{z_1}\cdots S_{z_{k_*}})^*\psi_{z_0}=S_{z_{k_*}}\cdots S_{z_1}\psi_{z_0}=y_{k_*}$, proving the second.
\end{proof}

\subsection{Discrete Hellinger drift bound}

\begin{proposition}[Concentration of the discrete annealing estimator]\label{prop:annealing-concentration}
Along any cooling schedule $z_0>z_1>\dots>z_{k_*}>0$ started at $T_0\sim\nu_{z_0}$, we have
\begin{align}\label{eq:hellinger-drift}
  0\le1-\E\bigl[\sqrt{R_W}\bigr]\le nr\max_{1\le i\le k_*}\log\frac{z_{i-1}}{z_i},
\end{align}
and for every $0<\eta\le1$,
\begin{align}\label{eq:RW-tail}
  \Pr\bigl[|R_W-1|>\eta\bigr]\le\frac{12nr}{\eta^2}\max_{1\le i\le k_*}\log\frac{z_{i-1}}{z_i}.
\end{align}
\end{proposition}

\begin{proof}
Let $h_{\mathrm{tot}}=1-\E[\sqrt{R_W}]$.
We bound $h_{\mathrm{tot}}$ in three steps.
First we telescope $1-\langle\psi_{z_i},y_i\rangle$ against the one-step Dirichlet energies via~\eqref{eq:source-unweighted}.
Next we sum those energies using $\|y_{i-1}\|^2-\|y_i\|^2$, and finally we bound the step overlaps $\langle\psi_{z_{i-1}},\psi_{z_i}\rangle$ via \Cref{lem:corank-var}.

Let $\psi_i=\psi_{z_i}$ and $S_i=S_{z_i}$.
For $0\le i\le k_*$, let $d_i=1-\langle\psi_i,y_i\rangle$, and for $1\le i\le k_*$, define
\begin{align*}
  \gamma_i=\langle\psi_{i-1},\psi_i\rangle,\qquad
  \eta_i=\psi_{i-1}-\gamma_i\psi_i,\qquad
  e_i=y_{i-1}-\psi_i,\qquad
  \mathcal E_i=\bigl\langle e_i,(I-S_i)e_i\bigr\rangle.
\end{align*}
At $i=0$, $d_0=1-\|\psi_0\|^2=0$.
Applying \Cref{lem:path-identities} to the prefix schedule $z_0>\dots>z_i$ together with Jensen's inequality $\E[\sqrt{R_{W_i}}]\le\sqrt{\E[R_{W_i}]}=1$ gives $1-d_i=\langle\psi_i,y_i\rangle\in[0,1]$, so $0\le d_i\le1$ and $h_{\mathrm{tot}}=d_{k_*}\ge0$.
Because $\psi_{i-1}$ and $\psi_i$ are unit vectors with nonnegative coordinates, $0\le\gamma_i\le1$.

Since $S_i$ is self-adjoint with $S_i\psi_i=\psi_i$, we have $\langle\psi_i,y_i\rangle=\langle S_i\psi_i,y_{i-1}\rangle=\langle\psi_i,y_{i-1}\rangle$.
Moreover, $\langle\eta_i,\psi_i\rangle=\langle\psi_{i-1},\psi_i\rangle-\gamma_i\|\psi_i\|^2=0$, so $\langle\eta_i,y_{i-1}\rangle=\langle\eta_i,e_i\rangle$.
By \Cref{lem:lazy-operator}\ref{it:lo-nonneg}, $y_{i-1}=S_{i-1}\cdots S_1\psi_0$ has nonnegative coordinates, so $\langle\psi_i,y_{i-1}\rangle\ge0$ and $(1-\gamma_i)\langle\psi_i,y_{i-1}\rangle\ge0$.
Subtracting $d_{i-1}$ from $d_i$ therefore gives
\begin{align}\label{eq:di-step}
  d_i-d_{i-1}
  =\langle\psi_{i-1}-\psi_i,y_{i-1}\rangle
  =\langle\eta_i,e_i\rangle-(1-\gamma_i)\langle\psi_i,y_{i-1}\rangle
  \le|\langle\eta_i,e_i\rangle|.
\end{align}
By~\eqref{eq:psi-Sz-def}, $\eta_i=h_i\psi_i$ for the flat function
\begin{align*}
  h_i(F)=\sqrt{\frac{Z_M(z_i)}{Z_M(z_{i-1})}\left(\frac{z_{i-1}}{z_i}\right)^{j_F}}-\gamma_i,
\end{align*}
which satisfies $\E_{\pi_{z_i}}[h_i]=\langle\eta_i,\psi_i\rangle=0$ and $\Var_{\pi_{z_i}}[h_i]=\|\eta_i\|^2=1-\gamma_i^2$.
Applying~\eqref{eq:source-unweighted} yields
\begin{align}\label{eq:eta-e-bound}
  |\langle\eta_i,e_i\rangle|^2\le2n(1-\gamma_i^2)\mathcal E_i.
\end{align}

Next, express $y_{i-1}=\psi_i+e_i$ and $y_i=S_i(\psi_i+e_i)=\psi_i+S_ie_i$.
Since $(I-S_i)\psi_i=0$ and $S_i$ is self-adjoint, $\langle\psi_i,(I-S_i)e_i\rangle=0$, so~\eqref{eq:Sz-spectrum} gives
\begin{align*}
  \|y_{i-1}\|^2-\|y_i\|^2
  =\|\psi_i+e_i\|^2-\|\psi_i+S_ie_i\|^2
  =\bigl\langle e_i,(I-S_i^2)e_i\bigr\rangle
  \ge\bigl\langle e_i,(I-S_i)e_i\bigr\rangle
  =\mathcal E_i.
\end{align*}
Note that $0\le\|\psi_{k_*}-y_{k_*}\|^2=1-2\langle\psi_{k_*},y_{k_*}\rangle+\|y_{k_*}\|^2=2h_{\mathrm{tot}}-(1-\|y_{k_*}\|^2)$, so $1-\|y_{k_*}\|^2\le2h_{\mathrm{tot}}$.
Summing $\|y_{i-1}\|^2-\|y_i\|^2\ge\mathcal E_i$ over $1\le i\le k_*$ with $\|y_0\|^2=1$ gives $\sum_{i=1}^{k_*}\mathcal E_i\le1-\|y_{k_*}\|^2\le2h_{\mathrm{tot}}$.
Summing~\eqref{eq:di-step} and applying~\eqref{eq:eta-e-bound} and Cauchy--Schwarz therefore yields
\begin{align*}
  h_{\mathrm{tot}}
  =\sum_{i=1}^{k_*}(d_i-d_{i-1})
  \le\sum_{i=1}^{k_*}\sqrt{2n(1-\gamma_i^2)\mathcal E_i}
  \le\sqrt{4nh_{\mathrm{tot}}\sum_{i=1}^{k_*}(1-\gamma_i^2)},
\end{align*}
which implies (immediately if $h_{\mathrm{tot}}=0$, and upon dividing by $\sqrt{h_{\mathrm{tot}}}$ if $h_{\mathrm{tot}}>0$)
\begin{align}\label{eq:htot-gamma}
  h_{\mathrm{tot}}\le4n\sum_{i=1}^{k_*}(1-\gamma_i^2).
\end{align}

To bound $1-\gamma_i^2$, let $\widetilde\psi(s)=\psi_{e^{-s}}$ for $s\in\RR$.
For each $F\in\Lat(M)$, differentiating $\widetilde\psi_F(s)=Z_M(e^{-s})^{-1/2}e^{-sj_F/2}\kappa_F$ using $\frac{\mathrm d}{\mathrm ds}\log Z_M(e^{-s})=-\E_{\pi_{e^{-s}}}[J]$ gives
\begin{align*}
  \frac{\mathrm d}{\mathrm ds}\widetilde\psi_F(s)=-\frac{1}{2}\bigl(j_F-\E_{\pi_{e^{-s}}}[J]\bigr)\widetilde\psi_F(s),\qquad
  \left\|\frac{\mathrm d}{\mathrm ds}\widetilde\psi(s)\right\|^2=\frac{1}{4}\Var_{\pi_{e^{-s}}}[J].
\end{align*}
Let $\Delta_i=\log(z_{i-1}/z_i)>0$.
Using $1-\gamma_i^2=(1-\gamma_i)(1+\gamma_i)\le2(1-\gamma_i)=\|\psi_i-\psi_{i-1}\|^2$ and Cauchy--Schwarz on $\psi_i-\psi_{i-1}=\int_{-\log z_{i-1}}^{-\log z_i}(\mathrm d\widetilde\psi/\mathrm ds)\,\mathrm ds$, we obtain
\begin{align*}
  1-\gamma_i^2\le\frac{\Delta_i}{4}\int_{-\log z_{i-1}}^{-\log z_i}\Var_{\pi_{e^{-s}}}[J]\,\mathrm ds.
\end{align*}
Summing over $1\le i\le k_*$ and applying \Cref{lem:corank-var} (under $z=e^{-s}$, so $\mathrm d/\mathrm ds=-z\,\mathrm d/\mathrm dz$) gives
\begin{align*}
  \sum_{i=1}^{k_*}(1-\gamma_i^2)
  &\le\frac{1}{4}\left(\max_{1\le i\le k_*}\Delta_i\right)\int_{-\log z_0}^{-\log z_{k_*}}\Var_{\pi_{e^{-s}}}[J]\,\mathrm ds\\
  &=\frac{1}{4}\left(\max_{1\le i\le k_*}\Delta_i\right)\bigl(\E_{\pi_{z_0}}[J]-\E_{\pi_{z_{k_*}}}[J]\bigr)
  \le\frac{r}{4}\max_{1\le i\le k_*}\Delta_i.
\end{align*}
Substituting this bound into~\eqref{eq:htot-gamma} proves~\eqref{eq:hellinger-drift}.

Finally,~\eqref{eq:first-moment-W} gives $\E[(\sqrt{R_W}-1)^2]=\E[R_W]-2\E[\sqrt{R_W}]+1=2h_{\mathrm{tot}}$.
For $0<\eta\le1$, whenever $|R_W-1|>\eta$, we have
\begin{align*}
  \bigl|\sqrt{R_W}-1\bigr|=\frac{|R_W-1|}{\sqrt{R_W}+1}>\frac{\eta}{\sqrt{1+\eta}+1}\ge\frac{\eta}{\sqrt2+1},
\end{align*}
because $R_W>1+\eta$ implies $\sqrt{R_W}-1>\sqrt{1+\eta}-1=\eta/(\sqrt{1+\eta}+1)$, while $0\le R_W<1-\eta$ implies $\sqrt{R_W}+1<\sqrt{1+\eta}+1$.
Since $2(\sqrt2+1)^2=6+4\sqrt2<12$, Markov's inequality gives $\Pr[|R_W-1|>\eta]\le12h_{\mathrm{tot}}/\eta^2$, proving~\eqref{eq:RW-tail}.
\end{proof}

\subsection{Finite-precision algorithm and proof of \texorpdfstring{\Cref{thm:main}}{Theorem 1.1}}

\Cref{alg:fpras} gives the complete finite-precision estimator.
All rounded logarithms in lines~\ref{ln:fp-seps} and~\ref{ln:fp-bits} ($s_\eps$, $b_*$, and $h$) are integer comparisons against powers of two, and $k_*$ in line~\ref{ln:fp-kstar} is determined by rational multiplication $z_i=z_{i-1}q$.

\begin{algorithm}[ht]
\caption{FPRAS for the number of NBC bases of a matroid}\label{alg:fpras}
\begin{algorithmic}[1]
\Require Matroid $M$ on $E=\{0,\dots,n-1\}$ given by an independence oracle, rational $0<\eps\le1$, $0<\delta<1$
\If{$n=0$} \Return $1$ \EndIf\label{ln:fp-empty}
\For{$e=0,\dots,n-1$}\label{ln:fp-loop-start}
  \If{$\{e\}$ is dependent in $M$} \Return $0$ \EndIf
\EndFor\label{ln:fp-loop-end}
\State Compute the rank $r\gets r_M(E)$ by scanning $E$ and greedily adding elements preserving independence.\label{ln:fp-rank}
\State Let $s_\eps\gets\max\{1,\lceil\log_2(1/\eps)\rceil\}$ and $\eps_0\gets2^{-s_\eps}$.\label{ln:fp-seps}
\State Let $z_0\gets100n/\eps_0$, $z_*\gets\eps_0/(100r)$, $\ell\gets100000nr/\eps_0^2$, and $q\gets1-1/\ell$.
\State Let $k_*\ge1$ be the least integer with $z_0q^{k_*}\le z_*$, and let $z_i\gets z_0q^i$ for $0\le i\le k_*$.\label{ln:fp-kstar}
\State Let $b_*\gets\lceil\log_2(8192k_*(n+1))\rceil$ and $h\gets2\lceil\log_2(1/\delta)\rceil+1$.\label{ln:fp-bits}
\For{$m=1,\dots,h$}
  \State Initialise $T\gets()$ and integer corank sum $s_{\mathrm{tot}}\gets0$.\label{ln:fp-trial-start}
  \For{$i=1,\dots,k_*$}
    \State $s_{\mathrm{tot}}\gets s_{\mathrm{tot}}+(r-|T|)$
    \State Draw one fair bit $\beta\in\{0,1\}$.
    \If{$\beta=1$}
      \State Draw $j_1,j_2\in\{0,\dots,2^{b_*}-1\}$ independently and uniformly using $2b_*$ fair bits.\label{ln:fp-draw-lbl}
      \State Let $e\gets\lfloor nj_1/2^{b_*}\rfloor$ and $\xi\gets[j_2<\lfloor2^{b_*}/(1+z_i)\rfloor]$.\label{ln:fp-draw-coin}
      \State $T\gets\mathsf{QueueUpdate}(T,e,\xi)$ \Comment{\Cref{alg:queue-update}}
    \EndIf
  \EndFor
  \State $\widehat Y_m\gets z_0^rq^{s_{\mathrm{tot}}}$\label{ln:fp-trial-end}
\EndFor
\State \Return the median $\widehat b$ of $(\widehat Y_1,\dots,\widehat Y_h)$.
\end{algorithmic}
\end{algorithm}

\begin{proof}[Proof of \Cref{thm:main}]
We verify exactness on degenerate inputs, bound the failure probability of one trial by coupling to the ideal trajectory of \Cref{prop:annealing-concentration}, and conclude via the median bound and query accounting.

If $n=0$, then $M$ has one empty NBC basis and line~\ref{ln:fp-empty} returns $1$.
If $M$ contains a loop $e$, then $b(M)=0$ and lines~\ref{ln:fp-loop-start}--\ref{ln:fp-loop-end} return $0$ in at most $n$ oracle calls.
Otherwise $M$ is loopless with $n\ge1$ and rank $1\le r\le n$ found in line~\ref{ln:fp-rank} using $n$ further oracle calls ($2n$ preprocessing calls in total).
By line~\ref{ln:fp-seps}, we have $\eps_0\in(0,1/2]$, $\eps_0\le\eps$, and $1/\eps_0=O(1/\eps)$.

Fix one trial $m\in\{1,\dots,h\}$ in lines~\ref{ln:fp-trial-start}--\ref{ln:fp-trial-end}.
We compare it to the ideal trajectory $(T_0^{\mathrm{id}},\dots,T_{k_*}^{\mathrm{id}})$ started from $T_0^{\mathrm{id}}\sim\nu_{z_0}$ and updated by exact transitions $P_{z_i}$, whose output is $Y^{\mathrm{id}}=z_0^rW=z_0^rq^{\sum_{i=1}^{k_*}J(T_{i-1}^{\mathrm{id}})}$.
First, since $\ell\ge400000\ge2$, we have
\begin{align*}
  \log\frac{z_{i-1}}{z_i}=-\log\!\left(1-\frac{1}{\ell}\right)=\sum_{j=1}^\infty\frac{1}{j\ell^j}\le\frac{1}{\ell-1}\le\frac{2}{\ell}.
\end{align*}
Applying~\eqref{eq:RW-tail} with $\eta=\eps_0/3\in(0,1/6]$ gives
\begin{align}\label{eq:err-ideal}
  \Pr\bigl[|R_W-1|>\eps_0/3\bigr]
  \le\frac{12nr}{(\eps_0/3)^2}\cdot\frac{2}{\ell}
  =\frac{216nr}{\eps_0^2\ell}
  =\frac{216}{100000}<\frac{1}{128}.
\end{align}

Second, consider the intermediate trajectory $(T_0',\dots,T_{k_*}')$ started deterministically at $T_0'=()$ and updated by exact transitions $P_{z_i}$, with output $Y'=z_0^rq^{\sum_{i=1}^{k_*}J(T_{i-1}')}$.
By~\eqref{eq:rho-nu-def} and \Cref{lem:endpoint-bounds}, at $z_0=100n/\eps_0$ we have
\begin{align*}
  \nu_{z_0}(())=\frac{z_0^r}{Z_M(z_0)}\ge\bigl(1+z_0^{-1}\bigr)^{-n}\ge e^{-n/z_0}=e^{-\eps_0/100}.
\end{align*}
Coupling $T_0'\equiv()$ and $T_0^{\mathrm{id}}\sim\nu_{z_0}$ to agree whenever $T_0^{\mathrm{id}}=()$, and sharing all subsequent transitions, bounds the total variation distance between $Y'$ and $Y^{\mathrm{id}}$ by
\begin{align}\label{eq:err-init}
  1-\nu_{z_0}(())\le1-e^{-\eps_0/100}\le\frac{\eps_0}{100}\le\frac{1}{200}.
\end{align}

Third, compare $(T_0',\dots,T_{k_*}')$ to the actual trial, which evolves by the transition kernel $\widehat P_{z_i}$ using $b_*$-bit dyadic draws in lines~\ref{ln:fp-draw-lbl}--\ref{ln:fp-draw-coin}.
For each $e\in\{0,\dots,n-1\}$, we have $\lfloor nj_1/2^{b_*}\rfloor=e$ if and only if $j_1\in[e2^{b_*}/n,(e+1)2^{b_*}/n)$.
Because any half-open interval of length $L=2^{b_*}/n$ contains an integer count in $(L-1,L+1)$, we have $|\Pr[\lfloor nj_1/2^{b_*}\rfloor=e]-1/n|<2^{-b_*}$, so the dyadic label draw lies within total variation distance $\frac12n2^{-b_*}<n2^{-b_*}$ of the uniform law on $E$.
The birth probability $\widehat p_i=2^{-b_*}\lfloor2^{b_*}p_{z_i}\rfloor$ satisfies $0\le p_{z_i}-\widehat p_i<2^{-b_*}$.
Since $j_1$, $j_2$, and the fair bit $\beta$ are independent, every $T\in\Ord(M)$ satisfies
\begin{align*}
  d_{\mathrm{TV}}\bigl(\widehat P_{z_i}(T,\cdot),P_{z_i}(T,\cdot)\bigr)<(n+1)2^{-b_*}.
\end{align*}
Coupling step by step across $i=1,\dots,k_*$ gives
\begin{align}\label{eq:err-bits}
  d_{\mathrm{TV}}\bigl(\widehat Y_m,Y'\bigr)\le k_*(n+1)2^{-b_*}\le\frac{1}{8192}.
\end{align}

On the event $|R_W-1|\le\eps_0/3$, \Cref{lem:endpoint-bounds} and $z_{k_*}\le z_*=\eps_0/(100r)$ yield
\begin{align*}
  1\le\frac{Z_M(z_0)}{z_0^r}\le\bigl(1+z_0^{-1}\bigr)^n\le e^{\eps_0/100},\qquad
  1\le\frac{Z_M(z_{k_*})}{b(M)}\le(1+z_{k_*})^r\le e^{\eps_0/100},
\end{align*}
so $e^{-\eps_0/100}\le\frac{z_0^rZ_M(z_{k_*})}{Z_M(z_0)b(M)}\le e^{\eps_0/100}$.
Since $Y^{\mathrm{id}}/b(M)=R_W\cdot\frac{z_0^rZ_M(z_{k_*})}{Z_M(z_0)b(M)}$ and $0<\eps_0\le1/2$ (giving $e^{-\eps_0/100}\ge1-\eps_0/100$ and $e^{\eps_0/100}\le(1-\eps_0/100)^{-1}\le1+\eps_0/50$), we obtain
\begin{align*}
  \frac{Y^{\mathrm{id}}}{b(M)}\ge\left(1-\frac{\eps_0}{3}\right)\left(1-\frac{\eps_0}{100}\right)>1-\eps_0\ge1-\eps,\qquad
  \frac{Y^{\mathrm{id}}}{b(M)}\le\left(1+\frac{\eps_0}{3}\right)\left(1+\frac{\eps_0}{50}\right)<1+\eps_0\le1+\eps.
\end{align*}
Combining~\eqref{eq:err-ideal},~\eqref{eq:err-init}, and~\eqref{eq:err-bits}, each trial $\widehat Y_m$ falls outside $[(1-\eps)b(M),(1+\eps)b(M)]$ with probability at most $1/128+1/200+1/8192<1/16$.

Because $h=2\lceil\log_2(1/\delta)\rceil+1$ is odd, the median $\widehat b$ falls outside $[(1-\eps)b(M),(1+\eps)b(M)]$ only if at least $(h+1)/2$ independent trials fail, which by a union bound over the at most $2^h$ subsets of $\{1,\dots,h\}$ has probability at most
\begin{align*}
  2^h\left(\frac{1}{16}\right)^{(h+1)/2}=2^{-h-2}<\delta.
\end{align*}

Finally, $-\log q=-\log(1-1/\ell)\ge1/\ell$, so for $k_0=\lceil\ell\log(z_0/z_*)\rceil$ we have $z_0q^{k_0}\le z_0e^{-k_0/\ell}\le z_*$, giving
\begin{align*}
  k_*\le\ell\log\frac{z_0}{z_*}+1
  =\frac{100000nr}{\eps_0^2}\log\!\left(\frac{10000nr}{\eps_0^2}\right)+1
  =O\!\left(nr\eps^{-2}\log\!\left(2+\frac{nr}{\eps}\right)\right).
\end{align*}
Each of the $h=O(\log(2/\delta))$ trials executes $k_*$ iterations, calling \Cref{alg:queue-update} at most once per iteration with at most $1+\lceil\log_2r\rceil$ oracle queries (\Cref{lem:queue-oracle}\ref{it:qo-cost}).
Together with at most $2n$ preprocessing queries in lines~\ref{ln:fp-loop-start}--\ref{ln:fp-rank}, this yields the stated worst-case oracle complexity.
Each trial uses $k_*(1+2b_*)$ random bits, maintains $0\le s_{\mathrm{tot}}\le rk_*$, and performs exact rational arithmetic on integers of $O(rk_*\log\ell)=\mathrm{poly}(n,1/\eps)$ bits, completing the proof of \Cref{thm:main}.
\end{proof}

\section{Hyperplane quadratic forms and the flat Poincar\'e inequality}\label{sec:hyperplane}

In this section we prove positive semidefiniteness of two quadratic forms on the hyperplanes of any loopless matroid $N$---the unweighted form $\Omega_N$ and the corank-weighted form $\Gamma_N^{\mathrm{w}}$ (\Cref{cor:hyperplane-positivity})---and deduce the flat Poincar\'e inequality (\Cref{thm:flat-poincare}).
Under deletion and contraction of an element $q$, the form $\Omega_N$ acquires a negative squared discrepancy $-V_q(N,u)$ between the hyperplane means of $N\minus q$ and $N/q$ (\Cref{lem:omega-dc}), whereas fixing a single root element breaks the symmetry needed by $\Gamma_N^{\mathrm{w}}$.
We overcome both difficulties by introducing an affine family $F_v(N)$ indexed by element weights $v\in\RR^{E(N)}$ via Crapo's beta invariant~\cite{Cra67}.
Cut-vector invariance (\Cref{lem:cut-invariance}) eliminates $-V_q(N,u)$ when $v_q=0$ (\Cref{lem:Fv-recursion}), and averaging over two elements of a circuit establishes $F_v(N)\succeq0$ for all $v\in[1,\infty)^{E(N)}$ (\Cref{thm:affine-positivity}).

\subsection{Deletion--contraction counts and Crapo's beta invariant}

Let $N$ be a finite loopless matroid of rank $r_0=r_N(E(N))$ on $E(N)$, and recall $\chi_N$ and $b_N(A,X)$ from~\eqref{eq:char-poly-def}--\eqref{eq:b-interval-def}.
Define Crapo's beta invariant by $\beta(N)=0$ when $r_0=0$ and $\beta(N)=(-1)^{r_0-1}\chi_N'(1)$ when $r_0\ge1$.
For a weight vector $v=(v_e)_{e\in E(N)}\in\RR^{E(N)}$ and $S\subseteq E(N)$, let $v(S)=\sum_{e\in S}v_e$.

\begin{lemma}[Deletion and contraction of $\chi_N$, $b(N)$, and $\beta(N)$]\label{lem:dc-counts}
Let $N$ be a loopless matroid of rank $r_0\ge1$ on $E(N)$, and let $q\in E(N)$.
\begin{enumerate}[label=(\alph*)]
\item\label{it:dc-coloop} If $q$ is a coloop of $N$, then $N\minus q=N/q$ is loopless of rank $r_0-1$,
\begin{align*}
  \chi_N(t)=(t-1)\chi_{N/q}(t),\qquad
  b(N)=b(N\minus q)=b(N/q),
\end{align*}
and $\beta(N)=1$ when $r_0=1$, whereas $\beta(N)=0$ when $r_0\ge2$.
\item\label{it:dc-ordinary} If $q$ is not a coloop of $N$ and $\{q\}\in\Lat(N)$, then $r_0\ge2$, both $D=N\minus q$ (of rank $r_0$) and $C=N/q$ (of rank $r_0-1$) are loopless, and
\begin{align*}
  \chi_N(t)=\chi_D(t)-\chi_C(t),\qquad
  b(N)=b(D)+b(C),\qquad
  \beta(N)=\beta(D)+\beta(C).
\end{align*}
\end{enumerate}
\end{lemma}

\begin{proof}
For~\ref{it:dc-coloop}, suppose $q$ is a coloop of $N$.
Every $S\subseteq E(N)-q$ satisfies $r_N(S+q)=r_N(S)+1$, so $N\minus q$ and $N/q$ share the rank function $r_N(S)$ on $E(N)-q$ and are loopless of rank $r_0-1$.
Splitting the subset sum~\eqref{eq:char-subset-nbc} for $\chi_N(t)$ according to whether $q\in S$ gives
\begin{align*}
  \chi_N(t)
  =\sum_{S\subseteq E(N)-q}(-1)^{|S|}\bigl(t^{r_0-r_N(S)}-t^{r_0-1-r_N(S)}\bigr)
  =(t-1)\chi_{N/q}(t).
\end{align*}
Evaluating at $t=0$ gives $(-1)^{r_0}b(N)=-(-1)^{r_0-1}b(N/q)$, so $b(N)=b(N/q)=b(N\minus q)$.
When $r_0=1$, we have $E(N)=\{q\}$, $\chi_N(t)=t-1$, and $\beta(N)=1$.
When $r_0\ge2$, the matroid $N/q$ is loopless of positive rank $r_0-1\ge1$, so $\chi_{N/q}(1)=\sum_{X\in\Lat(N/q)}\mu_{N/q}(\varnothing,X)=0$, which gives $\chi_N'(1)=\chi_{N/q}(1)=0$ and $\beta(N)=0$.

For~\ref{it:dc-ordinary}, suppose $q$ is not a coloop of $N$ and $\{q\}\in\Lat(N)$.
Because $\{q\}$ has rank $1$ and $q$ is not a coloop, $r_N(E(N)-q)=r_0\ge2$.
Hence $D=N\minus q$ is loopless of rank $r_0$, and for every $x\in E(N)-q$ we have $x\notin\cl_N(\{q\})=\{q\}$, giving $r_C(\{x\})=r_N(\{q,x\})-1=1$, so $C=N/q$ is loopless of rank $r_0-1\ge1$.
Splitting~\eqref{eq:char-subset-nbc} into subsets avoiding $q$ and subsets $S'+q$ ($S'\subseteq E(N)-q$, where $r_N(S'+q)=r_C(S')+1$) gives
\begin{align*}
  \chi_N(t)
  =\sum_{S\subseteq E(N)-q}(-1)^{|S|}t^{r_0-r_D(S)}-\sum_{S'\subseteq E(N)-q}(-1)^{|S'|}t^{(r_0-1)-r_C(S')}
  =\chi_D(t)-\chi_C(t).
\end{align*}
Evaluating at $t=0$ gives $(-1)^{r_0}b(N)=(-1)^{r_0}b(D)-(-1)^{r_0-1}b(C)$, so $b(N)=b(D)+b(C)$.
Differentiating at $t=1$ and multiplying by $(-1)^{r_0-1}$ gives $\beta(N)=\beta(D)-(-1)\beta(C)=\beta(D)+\beta(C)$.
\end{proof}

\begin{lemma}[Properties of $\beta(N)$]\label{lem:beta}
Let $N$ be a loopless matroid of rank $r_0=r_N(E(N))$ on $E(N)$.
\begin{enumerate}[label=(\alph*)]
\item\label{it:beta-formulas} We have
\begin{align}\label{eq:beta-rank-sum}
  \beta(N)=(-1)^{r_0}\sum_{X\in\Lat(N)}\mu_N(\varnothing,X)r_N(X),
\end{align}
and if $r_0\ge1$ and $p\in E(N)$, then
\begin{align}\label{eq:beta-point-sum}
  \beta(N)=(-1)^{r_0-1}\sum_{X\in\Lat(N):\,p\notin X}\mu_N(\varnothing,X)
  =(-1)^{r_0}\sum_{X\in\Lat(N):\,p\in X}\mu_N(\varnothing,X).
\end{align}
\item\label{it:beta-nonneg} The invariant $\beta(N)$ depends only on the ranked lattice $\Lat(N)$ and satisfies $\beta(N)\ge0$.
\item\label{it:beta-conv} For every weight vector $v\in\RR^{E(N)}$,
\begin{align}\label{eq:beta-conv}
  \sum_{X\in\Lat(N)}\bigl(v(X)-1\bigr)\beta(N|X)b_N(X,E(N))=\bigl(v(E(N))-r_0\bigr)b(N).
\end{align}
\end{enumerate}
\end{lemma}

\begin{proof}
For~\ref{it:beta-formulas},~\eqref{eq:beta-rank-sum} holds at $r_0=0$ since $E(N)=\varnothing$ and $r_N(\varnothing)=0$.
When $r_0\ge1$, M\"obius inversion gives $\sum_{X\in\Lat(N)}\mu_N(\varnothing,X)=0$, so differentiating~\eqref{eq:char-poly-def} at $q=1$ yields
\begin{align*}
  \chi_N'(1)=\sum_{X\in\Lat(N)}(r_0-r_N(X))\mu_N(\varnothing,X)=-\sum_{X\in\Lat(N)}r_N(X)\mu_N(\varnothing,X),
\end{align*}
and multiplying by $(-1)^{r_0-1}$ proves~\eqref{eq:beta-rank-sum}.
Differentiating~\eqref{eq:cone-char} at $q=1$ gives
\begin{align*}
  \chi_N'(1)=\sum_{X\in\Lat(N):\,p\notin X}\mu_N(\varnothing,X),
\end{align*}
which proves the first equality in~\eqref{eq:beta-point-sum}, and subtracting from $\sum_{X\in\Lat(N)}\mu_N(\varnothing,X)=0$ gives the second.

For~\ref{it:beta-nonneg},~\eqref{eq:beta-rank-sum} shows that $\beta(N)$ depends only on $\Lat(N)$ and $r_N$.
We prove $\beta(N)\ge0$ by induction on $|E(N)|$.
If $r_0=0$, then $\beta(N)=0$.
Suppose $r_0\ge1$.
If $N$ has distinct parallel elements $e$ and $e'$, then every flat of $N$ contains both $e,e'$ or neither, so $X\mapsto X-e$ is a rank-preserving isomorphism from $\Lat(N)$ onto $\Lat(N\minus e)$ and $\beta(N)=\beta(N\minus e)\ge0$ by the induction hypothesis.
Otherwise $N$ is simple.
Pick any $q\in E(N)$, so $\{q\}\in\Lat(N)$.
If $q$ is a coloop of $N$, then $\beta(N)\in\{0,1\}$ by \Cref{lem:dc-counts}\ref{it:dc-coloop}.
If $q$ is not a coloop of $N$, then \Cref{lem:dc-counts}\ref{it:dc-ordinary} and the induction hypothesis give $\beta(N)=\beta(N\minus q)+\beta(N/q)\ge0$, proving~\ref{it:beta-nonneg}.

For~\ref{it:beta-conv}, fix a nonempty flat $X\in\Lat(N)$ (so $r_N(X)\ge1$).
Summing the second expression in~\eqref{eq:beta-point-sum} for $N|X$ weighted by $v_e$ over $e\in X$, and subtracting~\eqref{eq:beta-rank-sum} for $N|X$, yields
\begin{align}\label{eq:beta-local-id}
  \bigl(v(X)-1\bigr)(-1)^{r_N(X)}\beta(N|X)=\sum_{Y\in\Lat(N):\,Y\le X}\bigl(v(Y)-r_N(Y)\bigr)\mu_N(\varnothing,Y).
\end{align}
Both sides of~\eqref{eq:beta-local-id} also vanish at $X=\varnothing$.
Multiplying~\eqref{eq:beta-local-id} by $\mu_N(X,E(N))$, summing over $X\in\Lat(N)$, and using $\sum_{X:\,Y\le X\le E(N)}\mu_N(X,E(N))=[Y=E(N)]$ leaves $(v(E(N))-r_0)\mu_N(\varnothing,E(N))$.
Multiplying by $(-1)^{r_0}$ and using~\eqref{eq:b-interval-def} proves~\eqref{eq:beta-conv}.
\end{proof}

\subsection{Hyperplane forms, cut invariance, and deletion--contraction of \texorpdfstring{$\Omega_N$}{Omega\_N}}

Let $N$ be a loopless matroid on $E(N)$.
For $u=(u_H)_{H\in\Hy(N)}\in\RR^{\Hy(N)}$ and $K\in\Co(N)$ (recall $h_K=|\Hy_K(N)|\ge2$ from \Cref{lem:pencil}\ref{it:pencil-size}), define
\begin{align}\label{eq:Omega-def}
  \sigma_N(u)&=\sum_{H\in\Hy(N)}b_N(H)u_H,\qquad
  Q_K^N(u)=\sum_{H\in\Hy_K(N)}u_H^2-\frac{\bigl(\sum_{H\in\Hy_K(N)}u_H\bigr)^2}{h_K-1},\notag\\
  \Omega_N(u)&=\sum_{K\in\Co(N)}b_N(K)Q_K^N(u)-\sum_{H\in\Hy(N)}b_N(H)u_H^2+\frac{\sigma_N(u)^2}{b(N)},
\end{align}
where empty sums are zero in ranks $0$ and $1$ (in rank $1$, $\Hy(N)=\{\varnothing\}$ with $b_N(\varnothing)=b(N)=1$, so $\Omega_N(u)=-u_\varnothing^2+u_\varnothing^2=0$).
For a flat $A\in\Lat(N)$, let $\sigma_{N/A}(u)=\sum_{H\in\Hy(N):\,A\le H}b_N(A,H)u_H$ and let $\Omega_{N/A}(u)$ denote $\Omega_{N/A}$ evaluated on the restriction of $u$ to the hyperplanes of $N$ containing $A$:
\begin{align}\label{eq:Omega-quotient}
  \Omega_{N/A}(u)=\sum_{K\in\Co(N):\,A\le K}b_N(A,K)Q_K^N(u)-\sum_{H\in\Hy(N):\,A\le H}b_N(A,H)u_H^2+\frac{\sigma_{N/A}(u)^2}{b(N/A)},
\end{align}
noting that $\Omega_{N/A}=0$ whenever $r_N(A)\ge r_N(E(N))-1$.
By \Cref{prop:nbc-char}\ref{it:nbc-tutte}, $\Omega_N$ and $\Omega_{N/A}$ depend only on the ranked lattice $\Lat(N)$ and $u$.
Let $\Omega_{N/A}(u,w)$ denote the symmetric bilinear form polarising $\Omega_{N/A}(u)$.
For each $p\in E(N)$, define the \emph{cut vector} $c^{(p)}\in\RR^{\Hy(N)}$ by $c_H^{(p)}=[p\notin H]$.

\begin{lemma}[Cut-vector invariance]\label{lem:cut-invariance}
Let $N$ be a loopless matroid on $E(N)$.
For every $A\in\Lat(N)$, $p\in E(N)$, and $u\in\RR^{\Hy(N)}$, we have $\Omega_{N/A}(u,c^{(p)})=0$.
Consequently, every linear combination $F=\sum_{A\in\Lat(N)}\lambda_A\Omega_{N/A}$ satisfies $F(u-\xi c^{(p)})=F(u)$ for all $\xi\in\RR$ and $u\in\RR^{\Hy(N)}$.
\end{lemma}

\begin{proof}
Consider first $A=\varnothing$.
In rank at most $1$, $\Omega_N=0$ identically, so assume $r_N(E(N))\ge2$.
Let $c=c^{(p)}$ and polarise $Q_K^N$ as $Q_K^N(u,w)$.
For a coline $K\in\Co(N)$, if $p\in K$, then $c$ vanishes on $\Hy_K(N)$ and $Q_K^N(u,c)=0$.
If $p\notin K$, then by \Cref{lem:pencil}\ref{it:pencil-partition} a unique hyperplane $H_p(K)=\cl_N(K+p)\in\Hy_K(N)$ contains $p$, while the remaining $h_K-1$ hyperplanes in $\Hy_K(N)$ have $c_H=1$.
Hence $\sum_{H\in\Hy_K(N)}c_H=h_K-1$ and
\begin{align*}
  Q_K^N(u,c)
  =\sum_{H\in\Hy_K(N)}u_Hc_H-\frac{\bigl(\sum_{H\in\Hy_K(N)}u_H\bigr)(h_K-1)}{h_K-1}
  =-u_{H_p(K)}.
\end{align*}
Grouping the colines $K\not\ni p$ by $H=H_p(K)\ni p$ and applying the first identity in~\eqref{eq:hyperplane-point-sum} to $N|H$ gives
\begin{align*}
  \sum_{K\in\Co(N)}b_N(K)Q_K^N(u,c)
  =-\sum_{H\in\Hy(N):\,p\in H}u_H\sum_{K\in\Hy(N|H):\,p\notin K}b_N(K)
  =-\sum_{H\in\Hy(N):\,p\in H}b_N(H)u_H.
\end{align*}
Meanwhile,~\eqref{eq:hyperplane-point-sum} on $N$ gives $\sigma_N(c)=\sum_{H:\,p\notin H}b_N(H)=b(N)$, so
\begin{align*}
  -\sum_{H\in\Hy(N)}b_N(H)u_Hc_H+\frac{\sigma_N(u)\sigma_N(c)}{b(N)}
  =-\sum_{H\in\Hy(N):\,p\notin H}b_N(H)u_H+\sigma_N(u)
  =\sum_{H\in\Hy(N):\,p\in H}b_N(H)u_H,
\end{align*}
cancelling the coline sum and proving $\Omega_N(u,c^{(p)})=0$.

For general $A\in\Lat(N)$, if $p\in A$, then $c^{(p)}$ vanishes on $\{H\in\Hy(N):A\le H\}$ and $\Omega_{N/A}(u,c^{(p)})=0$.
If $p\notin A$, then the restriction of $c^{(p)}$ to $\{H\in\Hy(N):A\le H\}$ is the cut vector of $p\in E(N)\minus A$ in $N/A$, so $\Omega_{N/A}(u,c^{(p)})=0$ by the $A=\varnothing$ case applied to $N/A$.
Bilinearity gives $F(u-\xi c^{(p)})=F(u)-2\xi F(u,c^{(p)})+\xi^2F(c^{(p)},c^{(p)})=F(u)$.
\end{proof}

Now let $N$ be loopless of rank $r_0\ge2$, let $q\in E(N)$ be a non-coloop with $\{q\}\in\Lat(N)$, and let $D=N\minus q$ and $C=N/q$, which are loopless of ranks $r_0$ and $r_0-1$ by \Cref{lem:dc-counts}\ref{it:dc-ordinary}.
Every flat $A\in\Lat(D)$ lifts to $\cl_N(A)\in\Lat(N)$ (which equals $A$ or $A+q$), and every flat $Y\in\Lat(C)$ lifts to $Y+q\in\Lat(N)$, preserving corank in both cases.

\begin{lemma}[Flat lifts and counts]\label{lem:flat-lifts}
With $N$, $q$, $D$, and $C$ as above, every flat $F\in\Lat(N)$ is the lift of the following flats of $D$ and $C$ of the same corank as $F$:
\begin{enumerate}[label=(\alph*)]
\item\label{it:fl-avoid} If $q\notin F$: the flat $F\in\Lat(D)$ and no flat of $C$, with $b_N(F)=b_D(F)$.
\item\label{it:fl-noncoloop} If $q\in F$ and $q$ is not a coloop of $N|F$: both $F-q\in\Lat(D)$ and $F-q\in\Lat(C)$, with $b_N(F)=b_D(F-q)+b_C(F-q)$.
\item\label{it:fl-coloop} If $q\in F$ and $q$ is a coloop of $N|F$: the flat $F-q\in\Lat(C)$ and no flat of $D$, with $b_N(F)=b_C(F-q)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Every $A\in\Lat(D)$ with $\cl_N(A)=F$ satisfies $A=\cl_N(A)-q=F-q$.
When $q\notin F$, we have $F\in\Lat(D)$ with $\cl_N(F)=F$ and $N|F=D|F$, giving~\ref{it:fl-avoid}.
When $q\in F$, the set $F-q$ is the unique flat of $C$ lifting to $F$, whereas $F-q\in\Lat(D)$ satisfies $\cl_N(F-q)=F$ if and only if $q$ is not a coloop of $N|F$.
Since $\{q\}\in\Lat(N|F)$ with $(N|F)\minus q=D|(F-q)$ and $(N|F)/q=C|(F-q)$, applying \Cref{lem:dc-counts} to $N|F$ gives the count relations in~\ref{it:fl-noncoloop} and~\ref{it:fl-coloop}.
\end{proof}

For $u\in\RR^{\Hy(N)}$, define the induced vectors $u^D\in\RR^{\Hy(D)}$ and $u^C\in\RR^{\Hy(C)}$ by assigning to each hyperplane the value of its lift in $N$:
\begin{align*}
  u_H^D=u_{\cl_N(H)}\quad(H\in\Hy(D)),\qquad
  u_Y^C=u_{Y+q}\quad(Y\in\Hy(C)).
\end{align*}
Define the set of $q$-closed flats avoiding $q$ by
\begin{align*}
  \mathcal E_q(N)=\{G\in\Lat(N):q\notin G\text{ and }G+q\in\Lat(N)\},
\end{align*}
noting that $\varnothing\in\mathcal E_q(N)$ since $\{q\}\in\Lat(N)$.
If $K\in\Co(N)\cap\mathcal E_q(N)$, then $K\in\Co(D)$, so $|\Hy_K(D)|\ge2$ by \Cref{lem:pencil}\ref{it:pencil-size}.
For each $H'\in\Hy_K(D)$, its lift $\cl_N(H')\in\Hy_K(N)$ satisfies $\cl_N(H')-q=H'\ne K$, so $\cl_N(H')$ is distinct from $K+q$, and $\Hy_K(N)=\{\cl_N(H'):H'\in\Hy_K(D)\}\sqcup\{K+q\}$.
Hence $h_K=|\Hy_K(N)|=|\Hy_K(D)|+1\ge3$.
Define the nonnegative quantities
\begin{align*}
  \Delta_{q,K}(u)&=\frac{\bigl((h_K-1)u_{K+q}-\sum_{H\in\Hy_K(N)}u_H\bigr)^2}{(h_K-1)(h_K-2)}\qquad\bigl(K\in\Co(N)\cap\mathcal E_q(N)\bigr),\\
  \Delta_q(N,u)&=\sum_{K\in\Co(N)\cap\mathcal E_q(N)}b_N(K)\Delta_{q,K}(u),\\
  V_q(N,u)&=\frac{b(D)b(C)}{b(N)}\left(\frac{\sigma_D(u^D)}{b(D)}-\frac{\sigma_C(u^C)}{b(C)}\right)^2.
\end{align*}

\begin{lemma}[Deletion and contraction of $\Omega_N$]\label{lem:omega-dc}
Let $N$ be a loopless matroid of rank $r_0\ge2$, let $q\in E(N)$ be a non-coloop with $\{q\}\in\Lat(N)$, and let $D=N\minus q$ and $C=N/q$.
For every $u\in\RR^{\Hy(N)}$,
\begin{align}\label{eq:omega-dc}
  \Omega_N(u)-\Omega_D(u^D)-\Omega_C(u^C)=\Delta_q(N,u)-V_q(N,u).
\end{align}
\end{lemma}

\begin{proof}
We match the hyperplane terms via \Cref{lem:flat-lifts}, compare the coline forms $b_N(K)Q_K^N(u)$ according to whether $q\in K$ or $q\notin K$, and combine the squared-sum terms.

Applying all three cases of \Cref{lem:flat-lifts} to the hyperplanes of $N$ gives $\sigma_N(u)=\sigma_D(u^D)+\sigma_C(u^C)$ and
\begin{align}\label{eq:hyperplane-norm-dc}
  \sum_{H\in\Hy(N)}b_N(H)u_H^2=\sum_{H\in\Hy(D)}b_D(H)(u_H^D)^2+\sum_{Y\in\Hy(C)}b_C(Y)(u_Y^C)^2.
\end{align}

Next consider a coline $K\in\Co(N)$, noting that lifting from $\Lat(D)$ and $\Lat(C)$ preserves strict inclusion in both directions because $A=\cl_N(A)-q$ for $A\in\Lat(D)$ and $Y=(Y+q)-q$ for $Y\in\Lat(C)$.
\begin{itemize}
\item If $q\in K$ and $q$ is not a coloop of $N|K$, then $q\in\cl_N(K-q)\subseteq\cl_N(H-q)$ for every $H\in\Hy_K(N)$, so $q$ is not a coloop of $N|H$ either.
By \Cref{lem:flat-lifts}\ref{it:fl-noncoloop}, the pencils of $K-q$ in $D$ and $C$ both match $\Hy_K(N)$ with identical induced values, and $b_N(K)=b_D(K-q)+b_C(K-q)$.
\item If $q\in K$ and $q$ is a coloop of $N|K$, then $K-q$ lies in $\Co(C)$ only, every $H\in\Hy_K(N)$ contains $q$ so $\Hy_{K-q}(C)$ matches $\Hy_K(N)$, and $b_N(K)=b_C(K-q)$ by \Cref{lem:flat-lifts}\ref{it:fl-coloop}.
\item Suppose $q\notin K$, so $K\in\Co(D)$ only and $b_N(K)=b_D(K)$ by \Cref{lem:flat-lifts}\ref{it:fl-avoid}.
Let $H_0=\cl_N(K+q)$ be the unique hyperplane in $\Hy_K(N)$ containing $q$, while the remaining $h_K-1$ hyperplanes in $\Hy_K(N)$ avoid $q$ and belong to $\Hy_K(D)$.
If $K\notin\mathcal E_q(N)$, then $H_0\ne K+q$, so $q$ is not a coloop of $N|H_0$ (otherwise $H_0-q$ would be a flat of rank $r_0-2$ containing $K$, forcing $H_0-q=K$).
Hence $H_0-q$ also lies in $\Hy_K(D)$ with induced value $u_{H_0}$, and $Q_K^N(u)=Q_K^D(u^D)$.
If $K\in\mathcal E_q(N)$, then $H_0=K+q$ falls under \Cref{lem:flat-lifts}\ref{it:fl-coloop}, so $\Hy_K(D)=\Hy_K(N)\minus\{K+q\}$ has size $\ell_K-1$ where $\ell_K=h_K-1\ge2$.
Letting $s=\sum_{H\in\Hy_K(N)}u_H$ and $y=u_{K+q}$, the values of $u^D$ on $\Hy_K(D)$ sum to $s-y$, and
\begin{align*}
  Q_K^N(u)-Q_K^D(u^D)
  =y^2-\frac{s^2}{\ell_K}+\frac{(s-y)^2}{\ell_K-1}
  =\frac{\ell_K(\ell_K-1)y^2-(\ell_K-1)s^2+\ell_K(s-y)^2}{\ell_K(\ell_K-1)}
  =\Delta_{q,K}(u).
\end{align*}
\end{itemize}
Summing $b_N(K)Q_K^N(u)$ over $K\in\Co(N)$ and subtracting~\eqref{eq:hyperplane-norm-dc} leaves $\Delta_q(N,u)$ after subtracting the $D$- and $C$-counterparts.

Finally, since $b(N)=b(D)+b(C)$ and $\sigma_N(u)=\sigma_D(u^D)+\sigma_C(u^C)$, applying the algebraic identity
\begin{align*}
  \frac{(x_1+x_2)^2}{b_1+b_2}-\frac{x_1^2}{b_1}-\frac{x_2^2}{b_2}=-\frac{b_1b_2}{b_1+b_2}\left(\frac{x_1}{b_1}-\frac{x_2}{b_2}\right)^2
\end{align*}
with $x_1=\sigma_D(u^D)$, $x_2=\sigma_C(u^C)$, $b_1=b(D)>0$, and $b_2=b(C)>0$ gives
\begin{align*}
  \frac{\sigma_N(u)^2}{b(N)}-\frac{\sigma_D(u^D)^2}{b(D)}-\frac{\sigma_C(u^C)^2}{b(C)}=-V_q(N,u),
\end{align*}
proving~\eqref{eq:omega-dc}.
\end{proof}

\subsection{The affine family and hyperplane positivity}

For any loopless matroid $N$ and weight vector $v\in\RR^{E(N)}$, define $q_v(N)=v(E(N))-r_N(E(N))$, $\eta_v^N(A)=(v(A)-1)\beta(N|A)$ for $A\in\Lat(N)$, and the affine family of quadratic forms
\begin{align}\label{eq:Fv-def}
  F_v(N)(u)=\bigl(q_v(N)+1\bigr)\Omega_N(u)-\sum_{A\in\Lat(N)}\eta_v^N(A)\Omega_{N/A}(u).
\end{align}
Notice that $\eta_v^N(\varnothing)=0$ since $\beta(N|\varnothing)=0$.

\begin{lemma}[Recursion for $F_w(N)$ when $w_q=0$]\label{lem:Fv-recursion}
Let $N$ be a simple matroid of rank $r_0\ge2$ on $E(N)$, let $q\in E(N)$ be a non-coloop of $N$, let $D=N\minus q$ and $C=N/q$, and let $w\in\RR^{E(N)}$ satisfy $w_q=0$.
Abbreviating $F_{w|_{E(N)-q}}(D)$ and $F_{w|_{E(N)-q}}(C)$ by $F_w(D)$ and $F_w(C)$, we have for every $u\in\RR^{\Hy(N)}$,
\begin{equation}\label{eq:Fv-recursion}
\begin{aligned}
  &F_w(N)(u)-F_w(D)(u^D)-F_w(C)(u^C)\\
  &\quad=\sum_{K\in\Co(N)\cap\mathcal E_q(N)}\bigl(w(E(N)\minus K)-1\bigr)b_N(K)\Delta_{q,K}(u)\\
  &\qquad-\bigl(q_w(N)+1\bigr)V_q(N,u)+\sum_{G\in\mathcal E_q(N)\minus\{\varnothing\}}\eta_w^N(G)V_q(N/G,u).
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
We first compare the contraction sums $\Phi_w^N(u)=\sum_{F\in\Lat(N)}\eta_w^N(F)\Omega_{N/F}(u)$, $\Phi_w^D(u^D)$, and $\Phi_w^C(u^C)$, and then combine the result with \Cref{lem:omega-dc} and \Cref{lem:beta}\ref{it:beta-conv}.

Because $N$ is simple, $\{q\}$ is a rank-$1$ flat of $N$.
Since $w_q=0$, the flat $F=\{q\}$ in $\Phi_w^N(u)$ has $\eta_w^N(\{q\})=(0-1)\beta(N|\{q\})=-1$ and contributes $-\Omega_{N/q}(u)=-\Omega_C(u^C)$.
By \Cref{lem:flat-lifts}, every flat $A\in\Lat(D)\minus\{\varnothing\}$ lifts uniquely to $\cl_N(A)\in\Lat(N)\minus\{\varnothing,\{q\}\}$ and every flat $Y\in\Lat(C)\minus\{\varnothing\}$ lifts uniquely to $Y+q\in\Lat(N)\minus\{\varnothing,\{q\}\}$.
If $Y+q$ has $q$ as a coloop of $N|(Y+q)$, then $G=Y$ belongs to $\mathcal E_q(N)\minus\{\varnothing\}$ and we group $Y\in\Lat(C)$ with $G\in\Lat(N)$ instead of $G+q$.
We examine the remaining flats in three cases:
\begin{itemize}
\item \emph{Case 1: $F\in\Lat(N)$ with $q\in F$ and $q$ not a coloop of $N|F$.}
Since $N|F$ is simple and $q$ is not a coloop of $N|F$, \Cref{lem:dc-counts}\ref{it:dc-ordinary} gives $\beta(N|F)=\beta(D|(F-q))+\beta(C|(F-q))$.
Because $w_q=0$, we have $w(F)=w(F-q)$ and hence $\eta_w^N(F)=\eta_w^D(F-q)+\eta_w^C(F-q)$.
Moreover, $\cl_N(F-q)=F$ implies $D/(F-q)=N/F=C/(F-q)$, and every $H\in\Hy(N)$ containing $F$ has $q\in\cl_N(F-q)\subseteq\cl_N(H-q)$, so $u_{H-q}^D=u_{H-q}^C=u_H$ and the three terms cancel.
\item \emph{Case 2: $F\in\Lat(N)\minus\{\{q\}\}$ with $q\in F$ and $q$ a coloop of $N|F$.}
Here $r_N(F)\ge2$ because $N$ is simple and $F\ne\{q\}$, so $\beta(N|F)=0$ by \Cref{lem:dc-counts}\ref{it:dc-coloop} and $F$ contributes $0$ to $\Phi_w^N(u)$ (while $F-q\in\Lat(C)$ was grouped with $G=F-q$ below).
\item \emph{Case 3: $G\in\Lat(N)\minus\{\varnothing\}$ with $q\notin G$.}
Here $D|G=N|G$, so $\eta_w^D(G)=\eta_w^N(G)$, and $D/G=(N/G)\minus q$.
For every $H'\in\Hy(D)$ containing $G$, we have $\cl_{N/G}(H'\minus G)=\cl_N(H')\minus G$, so the restriction of $u^D$ to $\Hy(D/G)$ coincides with the vector induced on $(N/G)\minus q$ from $u|_{\Hy(N/G)}$.

If $G\notin\mathcal E_q(N)$, then $G$ receives no flat from $C$, and $\cl_{N/G}(\{q\})=\cl_N(G+q)\minus G\supsetneq\{q\}$, so $q$ is parallel to another element of $N/G$.
Deleting $q$ induces a rank-preserving lattice isomorphism $\Lat(N/G)\to\Lat(D/G)$, giving $\Omega_{N/G}(u)=\Omega_{D/G}(u^D)$ and cancelling the two terms.

If $G\in\mathcal E_q(N)\minus\{\varnothing\}$, then $G$ also receives the paired contraction flat $G\in\Lat(C)$, which satisfies $C|G=(N|(G+q))/q=N|G$, $\eta_w^C(G)=\eta_w^N(G)$, and $C/G=N/(G+q)=(N/G)/q$ with matching induced vector $u^C$.
Note that $r_N(G)\le r_0-2$ (since $r_N(G)=r_0-1$ would give $r_N(G+q)=r_0$, forcing $G+q=E(N)$ and making $q$ a coloop of $N$).
In $N/G$, the rank is $r_0-r_N(G)\ge2$, $q$ is not a coloop, and $\{q\}=(G+q)\minus G$ is a flat, so \Cref{lem:omega-dc} applied to $N/G$ gives
\begin{align*}
  \Omega_{N/G}(u)-\Omega_{D/G}(u^D)-\Omega_{C/G}(u^C)=\Delta_q(N/G,u)-V_q(N/G,u).
\end{align*}
\end{itemize}
Summing over all flats yields
\begin{equation}\label{eq:Phi-w-dc}
\begin{aligned}
  &\Phi_w^N(u)-\Phi_w^D(u^D)-\Phi_w^C(u^C)\\
  &\quad=-\Omega_C(u^C)+\sum_{G\in\mathcal E_q(N)\minus\{\varnothing\}}\eta_w^N(G)\bigl(\Delta_q(N/G,u)-V_q(N/G,u)\bigr).
\end{aligned}
\end{equation}

Since $w_q=0$, we have $q_w(D)=q_w(N)$ and $q_w(C)=w(E(N)-q)-(r_0-1)=q_w(N)+1$, so the term $-\Omega_C(u^C)$ in~\eqref{eq:Phi-w-dc} combines with $-(q_w(C)+1)\Omega_C(u^C)$ to produce $-(q_w(N)+1)\Omega_C(u^C)$.
Applying \Cref{lem:omega-dc} to $N$ and subtracting~\eqref{eq:Phi-w-dc} gives
\begin{equation}\label{eq:Fw-raw-diff}
\begin{aligned}
  F_w(N)(u)-F_w(D)(u^D)-F_w(C)(u^C)
  &=\bigl(q_w(N)+1\bigr)\bigl(\Delta_q(N,u)-V_q(N,u)\bigr)\\
  &\quad-\sum_{G\in\mathcal E_q(N)\minus\{\varnothing\}}\eta_w^N(G)\bigl(\Delta_q(N/G,u)-V_q(N/G,u)\bigr).
\end{aligned}
\end{equation}
For each $G\in\mathcal E_q(N)\minus\{\varnothing\}$, the colines in $\Co(N/G)\cap\mathcal E_q(N/G)$ correspond to the colines $K\in\Co(N)\cap\mathcal E_q(N)$ with $G\le K$, with weight $b_N(G,K)$ and the same $\Delta_{q,K}(u)$.
Conversely, if $K\in\Co(N)\cap\mathcal E_q(N)$ and $G\in\Lat(N)$ satisfies $G\le K$, then $q\notin G$ and $q$ is a coloop of $N|(K+q)$, so any $x\in\cl_N(G+q)-q\subseteq K$ satisfies $r_N(G+x)+1=r_N(G+x+q)=r_N(G+q)=r_N(G)+1$, giving $x\in G$ and hence $G\in\mathcal E_q(N)$.
Using $\eta_w^N(\varnothing)=0$ and \Cref{lem:beta}\ref{it:beta-conv} inside $N|K$ (where $r_N(K)=r_0-2$), the coefficient of $\Delta_{q,K}(u)$ in~\eqref{eq:Fw-raw-diff} equals
\begin{align*}
  &\bigl(q_w(N)+1\bigr)b_N(K)-\sum_{G\in\Lat(N):\,G\le K}\eta_w^N(G)b_N(G,K)\\
  &\qquad=\bigl(w(E(N))-r_0+1-(w(K)-(r_0-2))\bigr)b_N(K)
  =\bigl(w(E(N)\minus K)-1\bigr)b_N(K),
\end{align*}
which proves~\eqref{eq:Fv-recursion}.
\end{proof}

\begin{theorem}[Positivity of the affine family]\label{thm:affine-positivity}
For every loopless matroid $N$, every weight vector $v\in\RR^{E(N)}$ satisfying $v_e\ge1$ for all $e\in E(N)$, and every $u\in\RR^{\Hy(N)}$, we have $F_v(N)(u)\ge0$.
\end{theorem}

\begin{proof}
We induct on $|E(N)|$ simultaneously over all weight vectors $v\in[1,\infty)^{E(N)}$.

Suppose first that $N$ has two distinct parallel elements $e$ and $e'$.
Let $N'=N\minus e$, and define $v'\in\RR^{E(N')}$ by $v'_{e'}=v_e+v_{e'}\ge2$ and $v'_x=v_x\ge1$ for $x\in E(N)\minus\{e,e'\}$.
Because every flat $X\in\Lat(N)$ contains both $e,e'$ or neither, the map $X\mapsto X-e$ is a rank-preserving isomorphism from $\Lat(N)$ onto $\Lat(N')$ satisfying $v'(X-e)=v(X)$ for every $X\in\Lat(N)$.
Hence $F_v(N)(u)=F_{v'}(N')(u')\ge0$ by \Cref{lem:beta}\ref{it:beta-nonneg} and the induction hypothesis, where $u'_{H-e}=u_H$.

Assume now that $N$ is simple.
If $N$ is free ($r_N(E(N))=|E(N)|$, which includes $|E(N)|\le1$), then in rank $0$ we have $F_v(N)=0$, while for $|E(N)|\ge1$ the hyperplanes of $N$ are $E(N)-p$ ($p\in E(N)$) and the cut vectors $(c^{(p)})_{p\in E(N)}$ form the standard basis of $\RR^{\Hy(N)}$.
By \Cref{lem:cut-invariance}, $\Omega_{N/A}=0$ for all $A\in\Lat(N)$, so $F_v(N)=0$.

Otherwise $N$ is simple and not free, so $N$ contains a circuit $Z$.
Because $N$ is simple, $|Z|\ge3$ (forcing $r_0=r_N(E(N))\ge2$), and every $q\in Z$ is a non-coloop of $N$.

\emph{Step 1: Auxiliary weights vanishing at one element.}
Fix any $q\in Z$, let $D=N\minus q$ and $C=N/q$, and let $w\in\RR^{E(N)}$ satisfy $w_q=0$ and $w_x\ge1$ for all $x\in E(N)-q$.
Notice that $(c^{(q)})^C=0$ on $\Hy(C)$, so $\sigma_C((c^{(q)})^C)=0$, while $\sigma_D((c^{(q)})^D)=\sigma_N(c^{(q)})=b(N)>0$ by~\eqref{eq:hyperplane-point-sum}.
Define
\begin{align*}
  \xi=\frac{b(D)}{b(N)}\left(\frac{\sigma_D(u^D)}{b(D)}-\frac{\sigma_C(u^C)}{b(C)}\right),\qquad
  \overline u=u-\xi c^{(q)}.
\end{align*}
Linearity of $u\mapsto(u^D,u^C)$ gives $\sigma_C(\overline u^C)=\sigma_C(u^C)$ and
\begin{align*}
  \frac{\sigma_D(\overline u^D)}{b(D)}
  =\frac{\sigma_D(u^D)-\xi b(N)}{b(D)}
  =\frac{\sigma_C(u^C)}{b(C)}
  =\frac{\sigma_C(\overline u^C)}{b(C)},
\end{align*}
so $V_q(N,\overline u)=0$.
For every $K\in\Co(N)\cap\mathcal E_q(N)$, since $|\Hy_K(D)|\ge2$, the set $E(D)\minus K=(E(N)\minus K)-q$ has at least $2$ elements, so $w(E(N)\minus K)=w(E(D)\minus K)\ge2$ and $w(E(N)\minus K)-1\ge1$.
For every $G\in\mathcal E_q(N)\minus\{\varnothing\}$, we have $q\notin G$, so $w(G)\ge|G|\ge1$ and $\eta_w^N(G)=(w(G)-1)\beta(N|G)\ge0$ by \Cref{lem:beta}\ref{it:beta-nonneg}.
Applying \Cref{lem:cut-invariance} to $F_w(N)$ and \Cref{lem:Fv-recursion} at $\overline u$ therefore yields
\begin{align*}
  F_w(N)(u)=F_w(N)(\overline u)\ge F_w(D)(\overline u^D)+F_w(C)(\overline u^C)\ge0,
\end{align*}
where the last inequality applies the induction hypothesis to the loopless matroids $D$ and $C$ on $E(N)-q$.

\emph{Step 2: Two-element averaging.}
Pick two distinct elements $q_1,q_2\in Z$.
Given $v\in[1,\infty)^{E(N)}$, define $v^{(1)},v^{(2)}\in\RR^{E(N)}$ by letting $v^{(1)}_{q_1}=0$, $v^{(1)}_{q_2}=2v_{q_2}$, and $v^{(1)}_x=v_x$ for $x\in E(N)\minus\{q_1,q_2\}$, and defining $v^{(2)}$ by interchanging $q_1$ and $q_2$.
Step~1 gives $F_{v^{(1)}}(N)(u)\ge0$ and $F_{v^{(2)}}(N)(u)\ge0$.
Since $v=\frac12(v^{(1)}+v^{(2)})$ and $v\mapsto F_v(N)(u)$ is affine in $v$, we obtain $F_v(N)(u)=\frac12F_{v^{(1)}}(N)(u)+\frac12F_{v^{(2)}}(N)(u)\ge0$.
\end{proof}

Define the corank-weighted hyperplane form on a loopless matroid $N$ by
\begin{align}\label{eq:Gamma-w-def}
  \Gamma_N^{\mathrm{w}}(u)=\sum_{K\in\Co(N)}(d_K-1)b_N(K)Q_K^N(u)-\sum_{H\in\Hy(N)}c_Hb_N(H)u_H^2+\frac{\bigl(\sum_{H\in\Hy(N)}c_Hb_N(H)u_H\bigr)^2}{b(N)},
\end{align}
where $c_H=|E(N)\minus H|$ and $d_K=|E(N)\minus K|$.

\begin{corollary}[Unweighted and corank-weighted hyperplane positivity]\label{cor:hyperplane-positivity}
For every loopless matroid $N$ and every $u\in\RR^{\Hy(N)}$,
\begin{enumerate}[label=(\alph*)]
\item\label{it:hp-unweighted} $\Omega_N(u)\ge0$, and
\item\label{it:hp-weighted} $\Gamma_N^{\mathrm{w}}(u)\ge F_{\one}(N)(u)\ge0$.
\end{enumerate}
\end{corollary}

\begin{proof}
Let $q(N)=|E(N)|-r_N(E(N))=q_{\one}(N)$ and $\eta_N(A)=(|A|-1)\beta(N|A)=\eta_{\one}^N(A)\ge0$.
By \Cref{thm:affine-positivity} at $v=\one$, we have $F_{\one}(N)(u)\ge0$.

For~\ref{it:hp-unweighted}, we induct on $r_N(E(N))$.
In rank $0$, $\Omega_N=0$.
In rank at least $1$, rearranging~\eqref{eq:Fv-def} at $v=\one$ (using $\eta_N(\varnothing)=0$ and $q(N)+1\ge1$) gives
\begin{align*}
  \bigl(q(N)+1\bigr)\Omega_N(u)=F_{\one}(N)(u)+\sum_{A\in\Lat(N)\minus\{\varnothing\}}\eta_N(A)\Omega_{N/A}(u)\ge0
\end{align*}
since $F_{\one}(N)(u)\ge0$, $\eta_N(A)\ge0$, and each $N/A$ ($A\ne\varnothing$) has strictly smaller rank so $\Omega_{N/A}(u)\ge0$ by the induction hypothesis.
Dividing by $q(N)+1\ge1$ proves~\ref{it:hp-unweighted}.

For~\ref{it:hp-weighted}, substitute~\eqref{eq:Omega-def} and~\eqref{eq:Omega-quotient} into~\eqref{eq:Fv-def} at $v=\one$.
For any flat $X\in\Lat(N)$, applying \Cref{lem:beta}\ref{it:beta-conv} at $v=\one$ inside $N|X$ gives $\sum_{A\le X}\eta_N(A)b_N(A,X)=(|X|-r_N(X))b_N(X)$, so
\begin{align*}
  \bigl(q(N)+1\bigr)b_N(X)-\sum_{A\le X}\eta_N(A)b_N(A,X)
  =\bigl(|E(N)\minus X|-(r_N(E(N))-r_N(X))+1\bigr)b_N(X),
\end{align*}
which equals $(d_K-1)b_N(K)$ for $X=K\in\Co(N)$ and $c_Hb_N(H)$ for $X=H\in\Hy(N)$.
Thus $F_{\one}(N)(u)$ and $\Gamma_N^{\mathrm{w}}(u)$ share the exact same coline and $-u_H^2$ sums.
Letting $\sigma^{\mathrm{w}}(u)=\sum_{H\in\Hy(N)}c_Hb_N(H)u_H$, their difference is
\begin{align}\label{eq:Gamma-minus-Fone}
  \Gamma_N^{\mathrm{w}}(u)-F_{\one}(N)(u)
  =\frac{\sigma^{\mathrm{w}}(u)^2}{b(N)}+\sum_{A\in\Lat(N)}\eta_N(A)\frac{\sigma_{N/A}(u)^2}{b(N/A)}-\bigl(q(N)+1\bigr)\frac{\sigma_N(u)^2}{b(N)}.
\end{align}
Taking $X=H\in\Hy(N)$ above gives $\sum_{A\le H}\eta_N(A)b_N(A,H)=(q(N)+1-c_H)b_N(H)$.
Multiplying by $u_H$ and summing over $H\in\Hy(N)$ yields
\begin{align*}
  \sigma^{\mathrm{w}}(u)+\sum_{A\in\Lat(N)}\eta_N(A)\sigma_{N/A}(u)&=\bigl(q(N)+1\bigr)\sigma_N(u),\\
  b(N)+\sum_{A\in\Lat(N)}\eta_N(A)b(N/A)&=\bigl(q(N)+1\bigr)b(N),
\end{align*}
where the second identity is~\eqref{eq:beta-conv} on $N$ at $v=\one$.
By Cauchy--Schwarz across $b(N)>0$ and the positive terms $\eta_N(A)b(N/A)>0$,
\begin{align*}
  \frac{\sigma^{\mathrm{w}}(u)^2}{b(N)}+\sum_{A\in\Lat(N)}\eta_N(A)\frac{\sigma_{N/A}(u)^2}{b(N/A)}
  \ge\frac{\bigl((q(N)+1)\sigma_N(u)\bigr)^2}{(q(N)+1)b(N)}
  =\bigl(q(N)+1\bigr)\frac{\sigma_N(u)^2}{b(N)},
\end{align*}
so the right-hand side of~\eqref{eq:Gamma-minus-Fone} is nonnegative, proving~\ref{it:hp-weighted}.
\end{proof}

\subsection{Proof of \texorpdfstring{\Cref{thm:flat-poincare}}{Theorem 4.4}}\label{sec:flat-poincare-proof}

\begin{proof}[Proof of \Cref{thm:flat-poincare}]
We clear denominators in~\eqref{eq:flat-poincare} to obtain a polynomial inequality in $z$, extract the coefficient of each power $z^k$, and prove nonnegativity of the degree-$k$ coefficient by applying \Cref{cor:hyperplane-positivity}\ref{it:hp-unweighted} to a truncation of $M\oplus M$.

Recall $\Var_{\pi_z}[f]=\frac12\sum_{(F,G)\in\Lat(M)^2}\pi_z(F)\pi_z(G)(f_F-f_G)^2$.
Because $t_zz^{j_F}=z^{j_F+1}/(1+z)=z^{j_H}/(1+z)$ on every cover $H\lessdot F$, multiplying~\eqref{eq:flat-poincare} by $2(1+z)Z_M(z)^2$ shows that~\eqref{eq:flat-poincare} is equivalent to
\begin{align}\label{eq:poincare-poly}
  2Z_M(z)\sum_{H\lessdot F}b_Hz^{j_H}(f_F-f_H)^2
  \ge(1+z)\sum_{(F,G)\in\Lat(M)^2}b_Fb_Gz^{j_F+j_G}(f_F-f_G)^2.
\end{align}
Let $w_j=\sum_{F\in\Lat(M):\,j_F=j}b_F$ for $j\in\mathbb Z$ (with $w_j=0$ outside $0\le j\le r$), so $Z_M(z)=\sum_{j=0}^rw_jz^j$.
For $0\le k\le2r+1$, the coefficients of $z^k$ on the right- and left-hand sides of~\eqref{eq:poincare-poly} are $p_{k-1}(f)+p_k(f)$ and $2e_k(f)$, respectively, where
\begin{align*}
  p_k(f)=\sum_{\substack{(F,G)\in\Lat(M)^2\\j_F+j_G=k}}b_Fb_G(f_F-f_G)^2,\qquad
  e_k(f)=\sum_{H\lessdot F}b_Hw_{k-j_H}(f_F-f_H)^2,
\end{align*}
and $p_{-1}(f)=p_{2r+1}(f)=0$.
It suffices to show that $2e_k(f)-p_k(f)-p_{k-1}(f)\ge0$ for every $0\le k\le2r+1$.

Notice first that $p_0(f)=b_E^2(f_E-f_E)^2=0$ and $p_{2r}(f)=b_\varnothing^2(f_\varnothing-f_\varnothing)^2=0$.
Hence both $2e_k(f)$ and $p_{k-1}(f)+p_k(f)$ vanish at $k=0$ and at $k=2r+1$.
At $k=1$, only $j_H=1$ ($H\lessdot E$, with $w_0=b_E$) contributes to $e_1(f)$, giving
\begin{align*}
  2e_1(f)=2\sum_{H\lessdot E}b_Hb_E(f_E-f_H)^2=p_1(f)=p_0(f)+p_1(f).
\end{align*}

Now fix $2\le k\le2r$ and let $s=2r-k+2\in\{2,\dots,2r\}$.
The direct sum $M\oplus M$ is loopless of rank $2r$, with flats $(F,G)\in\Lat(M)^2$ of rank $2r-(j_F+j_G)$ and NBC counts $b_{M\oplus M}(F,G)=b_Fb_G$.
Let $N=\Tr_s(M\oplus M)$.
By \Cref{lem:truncation}, $N$ is loopless of rank $s$, its hyperplanes (rank $s-1=2r-k+1$) and colines (rank $s-2=2r-k$) are
\begin{align*}
  \Hy(N)&=\bigl\{(F,G)\in\Lat(M)^2:j_F+j_G=k-1\bigr\},\\
  \Co(N)&=\bigl\{(F,G)\in\Lat(M)^2:j_F+j_G=k\bigr\},
\end{align*}
and $b_N(F,G)=b_Fb_G$ on both sets.
Define $u\in\RR^{\Hy(N)}$ by $u_{(F,G)}=f_F-f_G$.
Interchanging $F$ and $G$ sends $u_{(F,G)}$ to $-u_{(F,G)}$, so $\sigma_N(u)=0$, while
\begin{align*}
  \sum_{H\in\Hy(N)}b_N(H)u_H^2=\sum_{\substack{(F,G)\in\Lat(M)^2\\j_F+j_G=k-1}}b_Fb_G(f_F-f_G)^2=p_{k-1}(f).
\end{align*}

Next fix a coline $K=(F,G)\in\Co(N)$ (so $j_F+j_G=k$).
Its pencil $\Hy_K(N)$ consists of the covers $(F',G)$ with $F'\gtrdot F$ and $(F,G')$ with $G'\gtrdot G$, of total size $h_K\ge2$.
Let $d=f_F-f_G$, let $\Delta_H=u_H-d$ for $H\in\Hy_K(N)$, and let $s_\Delta=\sum_{H\in\Hy_K(N)}\Delta_H$.
Note that $\Delta_{(F',G)}=f_{F'}-f_F$ and $\Delta_{(F,G')}=-(f_{G'}-f_G)$.
Expanding $u_H=d+\Delta_H$ inside $Q_K^N(u)$ gives
\begin{equation}\label{eq:QK-shift}
\begin{aligned}
  Q_K^N(u)
  &=\sum_{H\in\Hy_K(N)}(d+\Delta_H)^2-\frac{(h_Kd+s_\Delta)^2}{h_K-1}\\
  &=\sum_{H\in\Hy_K(N)}\Delta_H^2+\frac{(h_K-1)(h_Kd^2+2ds_\Delta)-(h_Kd+s_\Delta)^2}{h_K-1}\\
  &=\sum_{H\in\Hy_K(N)}\Delta_H^2-d^2-\frac{(d+s_\Delta)^2}{h_K-1}.
\end{aligned}
\end{equation}
Multiply~\eqref{eq:QK-shift} by $b_N(K)=b_Fb_G$ and sum over $K=(F,G)\in\Co(N)$.
The covers $(F',G)$ contribute
\begin{align*}
  \sum_{\substack{(F,G)\in\Lat(M)^2\\j_F+j_G=k}}b_Fb_G\sum_{F'\gtrdot F}(f_{F'}-f_F)^2
  =\sum_{F\lessdot F'}b_F(f_{F'}-f_F)^2\sum_{\substack{G\in\Lat(M)\\j_G=k-j_F}}b_G
  =e_k(f),
\end{align*}
by symmetry the covers $(F,G')$ contribute a second $e_k(f)$, and $-d^2$ contributes $-p_k(f)$.
Substituting these sums and $\sigma_N(u)=0$ into $\Omega_N(u)$ and applying \Cref{cor:hyperplane-positivity}\ref{it:hp-unweighted} gives
\begin{equation*}
  2e_k(f)-p_k(f)-p_{k-1}(f)
  =\Omega_N(u)+\sum_{K\in\Co(N)}b_N(K)\frac{(f_F-f_G+s_\Delta)^2}{h_K-1}\ge0.\qedhere
\end{equation*}
\end{proof}

\section{Proof of the positive pair-space compression inequality}\label{sec:compression}

We conclude by proving \Cref{thm:compression} by induction on the rank $d$ of $N$.
The induction has four ingredients.
First, dualising~\eqref{eq:compression} in rank $d-1$ bounds the norm lost when a vector orthogonal to $\kappa_{N|H}$ is projected onto the colines below $H$ (\Cref{lem:dual-defect}).
Second, expanding $\|s\|^2$ via the copying overlap identity (\Cref{lem:copying-overlap}) organises all cross terms into coline pencils.
Third, a scalar Cauchy--Schwarz inequality on each coline absorbs the orthogonal coline projections (\Cref{lem:one-coline}).
Finally, the corank-weighted hyperplane inequality $\Gamma_N^{\mathrm{w}}\succeq0$ (\Cref{cor:hyperplane-positivity}\ref{it:hp-weighted}) closes the induction.

\begin{lemma}[Dual defect consequence]\label{lem:dual-defect}
Let $N$ be a loopless matroid of rank $d\ge1$ on $E(N)$ for which~\eqref{eq:compression} holds, and let $w\in U_N$ satisfy $\langle w,\kappa_N\rangle=0$.
Letting $w_H=\iota_H^*w$ and $c_H=|E(N)\minus H|$ for $H\in\Hy(N)$, we have $\langle w_H,\kappa_{N|H}\rangle=0$ whenever $c_H=1$, and
\begin{align}\label{eq:dual-defect}
  |E(N)|\,\|w\|^2-\sum_{H\in\Hy(N)}c_H\|w_H\|^2
  \ge\sum_{H\in\Hy(N):\,c_H\ge2}\frac{c_H}{c_H-1}\frac{\langle w_H,\kappa_{N|H}\rangle^2}{b_N(H)}.
\end{align}
\end{lemma}

\begin{proof}
Suppose first that $H\in\Hy(N)$ satisfies $c_H=1$, so $E(N)\minus H=\{x\}$ for a single element $x$.
Because $r_N(E(N)-x)=r_N(H)=d-1$, the element $x$ is a coloop of $N$ and $\Bset(N)=\{B+x:B\in\Bset(N|H)\}$.
By~\eqref{eq:copying-map-def}, $\iota_He_{(B,C)}=e_{(B+x,C+x)}$ maps the orthonormal basis of $U_{N|H}$ bijectively onto the orthonormal basis of $U_N$, so $\iota_H\iota_H^*=I_{U_N}$.
Applying $\iota_H$ to $\iota_H^*\kappa_N=\kappa_{N|H}$ (\Cref{lem:pair-frame}\ref{it:pf-kappa}) gives $\iota_H\kappa_{N|H}=\kappa_N$, and therefore
\begin{align*}
  \langle w_H,\kappa_{N|H}\rangle=\langle w,\iota_H\kappa_{N|H}\rangle=\langle w,\kappa_N\rangle=0.
\end{align*}

Now let $m_N=|E(N)|$.
For arbitrary test vectors $z_H\in U_{N|H}$ ($H\in\Hy(N)$), define
\begin{align*}
  s=\sum_{H\in\Hy(N)}c_H\iota_Hz_H,\qquad
  s^\circ=s-\frac{\langle s,\kappa_N\rangle}{b(N)}\kappa_N.
\end{align*}
Since $\langle w,\kappa_N\rangle=0$, we have $\langle w,s^\circ\rangle=\langle w,s\rangle=\sum_{H\in\Hy(N)}c_H\langle w_H,z_H\rangle$.
Combining $2\langle w,s^\circ\rangle-\|s^\circ\|^2=\|w\|^2-\|w-s^\circ\|^2\le\|w\|^2$ with~\eqref{eq:compression} gives
\begin{align}\label{eq:dual-var-ineq}
  \sum_{H\in\Hy(N)}\left[2c_H\langle w_H,z_H\rangle-m_N\left(c_H\|z_H\|^2-\frac{\langle z_H,\kappa_{N|H}\rangle^2}{b_N(H)}\right)\right]\le\|w\|^2.
\end{align}

To maximise each $H$-summand on the left-hand side of~\eqref{eq:dual-var-ineq}, let $\ell_H=\langle w_H,\kappa_{N|H}\rangle$ and choose $z_H=\frac{1}{m_N}(w_H+\theta_H\kappa_{N|H})$, where $\theta_H=0$ if $c_H=1$ and $\theta_H=\ell_H/\bigl((c_H-1)b_N(H)\bigr)$ if $c_H\ge2$.
When $c_H=1$, we have $\ell_H=\theta_H=0$ and $\langle z_H,\kappa_{N|H}\rangle=0$, so the $H$-summand in~\eqref{eq:dual-var-ineq} equals $(c_H/m_N)\|w_H\|^2$.
When $c_H\ge2$, using $\|\kappa_{N|H}\|^2=b_N(H)$ gives $\langle z_H,\kappa_{N|H}\rangle=(\ell_H+\theta_Hb_N(H))/m_N$, and the $H$-summand in~\eqref{eq:dual-var-ineq} evaluates to
\begin{align*}
  &\frac{2c_H}{m_N}\bigl(\|w_H\|^2+\theta_H\ell_H\bigr)
   -\frac{1}{m_N}\left[c_H\bigl(\|w_H\|^2+2\theta_H\ell_H+\theta_H^2b_N(H)\bigr)-\frac{(\ell_H+\theta_Hb_N(H))^2}{b_N(H)}\right]\\
  &\qquad=\frac{1}{m_N}\left[c_H\|w_H\|^2+\frac{\ell_H^2}{b_N(H)}+2\theta_H\ell_H-(c_H-1)b_N(H)\theta_H^2\right]\\
  &\qquad=\frac{1}{m_N}\left[c_H\|w_H\|^2+\frac{c_H}{c_H-1}\frac{\ell_H^2}{b_N(H)}\right].
\end{align*}
Substituting these values into~\eqref{eq:dual-var-ineq}, multiplying by $m_N$, and rearranging yields~\eqref{eq:dual-defect}.
\end{proof}

\begin{lemma}[One-coline scalar inequality]\label{lem:one-coline}
Let $K\in\Co(N)$ be a coline of a loopless matroid $N$, and let $d_K=|E(N)\minus K|$, $h_K=|\Hy_K(N)|\ge2$, $c_H=|E(N)\minus H|$, and $c_{H,K}=|H\minus K|$ for $H\in\Hy_K(N)$.
For any real numbers $(u_H)_{H\in\Hy_K(N)}$ and $(t_H)_{H\in\Hy_K(N)}$ satisfying $t_H=0$ whenever $c_{H,K}=1$,
\begin{equation}\label{eq:one-coline}
\begin{aligned}
  &\sum_{\substack{H\in\Hy_K(N)\\c_{H,K}\ge2}}\frac{c_Hc_{H,K}}{c_{H,K}-1}t_H^2
   +\sum_{\{H,H'\}\subseteq\Hy_K(N)}c_{H,K}c_{H',K}(u_H-u_{H'}+t_H-t_{H'})^2\\
  &\qquad-2\sum_{H\in\Hy_K(N)}c_{H,K}u_Ht_H\\
  &\quad\ge\sum_{H\in\Hy_K(N)}(d_K+c_{H,K}-1)u_H^2-\frac{d_K-1}{h_K-1}\left(\sum_{H\in\Hy_K(N)}u_H\right)^2.
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
By \Cref{lem:pencil}\ref{it:pencil-partition}, $\sum_{H\in\Hy_K(N)}c_{H,K}=d_K$, and $c_H=|E(N)\minus H|=d_K-c_{H,K}$ for every $H\in\Hy_K(N)$.
Let $y_H=u_H+t_H$ for $H\in\Hy_K(N)$, and let $p_H=(c_{H,K}-1)u_H+c_{H,K}t_H$ when $c_{H,K}\ge2$.
Expanding the sum over unordered pairs gives
\begin{align}\label{eq:one-coline-pairs}
  \sum_{\{H,H'\}\subseteq\Hy_K(N)}c_{H,K}c_{H',K}(y_H-y_{H'})^2
  =d_K\sum_{H\in\Hy_K(N)}c_{H,K}y_H^2-\left(\sum_{H\in\Hy_K(N)}c_{H,K}y_H\right)^2.
\end{align}
When $c_{H,K}=1$, we have $t_H=0$ and hence $c_{H,K}y_H=u_H$.
When $c_{H,K}\ge2$, we have $c_{H,K}y_H=u_H+p_H$.
Summing over $H\in\Hy_K(N)$ gives
\begin{align*}
  \sum_{H\in\Hy_K(N)}c_{H,K}y_H=\sum_{H\in\Hy_K(N)}u_H+\sum_{\substack{H\in\Hy_K(N)\\c_{H,K}\ge2}}p_H.
\end{align*}
Because $h_K\ge2$ and $\sum_{H\in\Hy_K(N)}c_{H,K}=d_K$, the positive weights $(h_K-1)$ and $(c_{H,K}-1)$ (for $c_{H,K}\ge2$) sum to $(h_K-1)+\sum_{H\in\Hy_K(N)}(c_{H,K}-1)=d_K-1\ge1$.
Applying Cauchy--Schwarz yields
\begin{align}\label{eq:one-coline-cs}
  \left(\sum_{H\in\Hy_K(N)}c_{H,K}y_H\right)^2
  \le(d_K-1)\left[\frac{\bigl(\sum_{H\in\Hy_K(N)}u_H\bigr)^2}{h_K-1}+\sum_{\substack{H\in\Hy_K(N)\\c_{H,K}\ge2}}\frac{p_H^2}{c_{H,K}-1}\right].
\end{align}

Substitute~\eqref{eq:one-coline-pairs} and~\eqref{eq:one-coline-cs} into the left-hand side of~\eqref{eq:one-coline}.
The term $-\frac{d_K-1}{h_K-1}(\sum_Hu_H)^2$ matches the last term of~\eqref{eq:one-coline}, and each $H\in\Hy_K(N)$ with $c_{H,K}=1$ (and $t_H=0$) contributes $d_Ku_H^2=(d_K+c_{H,K}-1)u_H^2$.
For each $H\in\Hy_K(N)$ with $c_{H,K}\ge2$, let $c=c_{H,K}$, so $c_H=d_K-c$ and $p_H=(c-1)u_H+ct_H$.
Its remaining contribution is
\begin{align*}
  &\frac{(d_K-c)c}{c-1}t_H^2+d_Kc(u_H+t_H)^2-2cu_Ht_H-\frac{d_K-1}{c-1}\bigl((c-1)u_H+ct_H\bigr)^2\\
  &\qquad=\bigl(d_Kc-(d_K-1)(c-1)\bigr)u_H^2+2c\bigl(d_K-1-(d_K-1)\bigr)u_Ht_H\\
  &\qquad\quad+\frac{c}{c-1}\bigl((d_K-c)+d_K(c-1)-(d_K-1)c\bigr)t_H^2\\
  &\qquad=(d_K+c-1)u_H^2,
\end{align*}
since $(d_K-c)+d_K(c-1)-(d_K-1)c=0$.
Summing over $H\in\Hy_K(N)$ proves~\eqref{eq:one-coline}.
\end{proof}

\begin{proof}[Proof of \Cref{thm:compression}]
Let $m_N=|E(N)|$.
We induct on $d=r_N(E(N))\ge1$.
In the base case $d=1$, we have $\Hy(N)=\{\varnothing\}$, $c_\varnothing=m_N$, $b(N)=b_N(\varnothing)=1$, and $U_{N|\varnothing}=\RR\kappa_{N|\varnothing}$ with $\kappa_N=\iota_\varnothing\kappa_{N|\varnothing}$.
Every $v_\varnothing=\alpha\kappa_{N|\varnothing}$ gives $s=m_N\alpha\kappa_N$, for which the left-hand side of~\eqref{eq:compression} is $m_N^2\alpha^2-m_N^2\alpha^2=0$ and the right-hand side is $m_N(m_N-1)\alpha^2\ge0$.

Assume now that $d\ge2$ and that~\eqref{eq:compression} holds for every loopless matroid of rank $d-1$.
Let $\mathcal D_N(v)=m_N\sum_{H\in\Hy(N)}c_H\|v_H\|^2-\|s\|^2$.
We first decompose $\mathcal D_N(v)$ into within-hyperplane coline defects and across-pencil coline differences, then bound both parts in terms of the flat means $g_H$ and orthogonal projections $t_{H,K}$, and finally apply \Cref{lem:one-coline} and \Cref{cor:hyperplane-positivity}\ref{it:hp-weighted}.

For each $H\in\Hy(N)$, decompose $v_H=g_H\kappa_{N|H}+v_H^\circ$ where $g_H=\langle v_H,\kappa_{N|H}\rangle/b_N(H)$ and $\langle v_H^\circ,\kappa_{N|H}\rangle=0$.
For each coline $K\in\Co(N)$ with $K\lessdot H$, let $v_{H|K}=\iota_{H,K}^*v_H$ and $t_{H,K}=\langle\iota_{H,K}^*v_H^\circ,\kappa_{N|K}\rangle/b_N(K)$.
Since $\iota_{H,K}^*\kappa_{N|H}=\kappa_{N|K}$ (\Cref{lem:pair-frame}\ref{it:pf-kappa}), we have
\begin{align}\label{eq:vHK-split}
  v_{H|K}=g_H\kappa_{N|K}+\iota_{H,K}^*v_H^\circ.
\end{align}
Applying \Cref{lem:dual-defect} to $v_H^\circ$ in the rank-$(d-1)$ loopless matroid $N|H$ gives $t_{H,K}=0$ whenever $c_{H,K}=1$, and applying~\eqref{eq:copy-kappa} in $N|H$ gives
\begin{align}\label{eq:tHK-row}
  \sum_{K\in\Co(N):\,K\lessdot H}c_{H,K}b_N(K)t_{H,K}
  =\left\langle v_H^\circ,\sum_{K\lessdot H}c_{H,K}\iota_{H,K}\kappa_{N|K}\right\rangle
  =\bigl\langle v_H^\circ,|H|\kappa_{N|H}\bigr\rangle=0.
\end{align}

Because each $\iota_H$ is an isometry, expanding $\|s\|^2$ via \Cref{lem:copying-overlap} gives
\begin{align*}
  \|s\|^2
  =\sum_{H\in\Hy(N)}c_H^2\|v_H\|^2+2\sum_{K\in\Co(N)}\sum_{\{H,H'\}\subseteq\Hy_K(N)}c_{H,K}c_{H',K}\langle v_{H|K},v_{H'|K}\rangle.
\end{align*}
For each $K\in\Co(N)$, using $2\langle a,b\rangle=\|a\|^2+\|b\|^2-\|a-b\|^2$ and $\sum_{H'\in\Hy_K(N)\minus\{H\}}c_{H',K}=d_K-c_{H,K}=c_H$ (\Cref{lem:pencil}\ref{it:pencil-partition}), we rewrite the inner sum over $\{H,H'\}\subseteq\Hy_K(N)$ as
\begin{align*}
  \sum_{H\in\Hy_K(N)}c_Hc_{H,K}\|v_{H|K}\|^2-\sum_{\{H,H'\}\subseteq\Hy_K(N)}c_{H,K}c_{H',K}\|v_{H|K}-v_{H'|K}\|^2.
\end{align*}
Interchanging the sums over $K$ and $H$ in the first term and using $m_Nc_H-c_H^2=c_H|H|$ yields
\begin{equation}\label{eq:E0-decomp}
\begin{aligned}
  \mathcal D_N(v)
  &=\sum_{H\in\Hy(N)}c_H\left(|H|\,\|v_H\|^2-\sum_{K\lessdot H}c_{H,K}\|v_{H|K}\|^2\right)\\
  &\quad+\sum_{K\in\Co(N)}\sum_{\{H,H'\}\subseteq\Hy_K(N)}c_{H,K}c_{H',K}\|v_{H|K}-v_{H'|K}\|^2.
\end{aligned}
\end{equation}

We now bound both sums in~\eqref{eq:E0-decomp}.
For each $H\in\Hy(N)$, we have $\|v_H\|^2=g_H^2b_N(H)+\|v_H^\circ\|^2$, and~\eqref{eq:vHK-split} gives $\|v_{H|K}\|^2=g_H^2b_N(K)+2g_Hb_N(K)t_{H,K}+\|\iota_{H,K}^*v_H^\circ\|^2$.
Since $\sum_{K\lessdot H}c_{H,K}b_N(K)=|H|b_N(H)$ (\eqref{eq:hyperplane-point-sum} in $N|H$), the $g_H^2$ terms cancel, and~\eqref{eq:tHK-row} cancels the $2g_H$ cross terms.
Applying \Cref{lem:dual-defect} to $v_H^\circ$ in $N|H$ therefore gives
\begin{align*}
  |H|\,\|v_H\|^2-\sum_{K\lessdot H}c_{H,K}\|v_{H|K}\|^2
  =|H|\,\|v_H^\circ\|^2-\sum_{K\lessdot H}c_{H,K}\|\iota_{H,K}^*v_H^\circ\|^2
  \ge\sum_{\substack{K\lessdot H\\c_{H,K}\ge2}}\frac{c_{H,K}}{c_{H,K}-1}b_N(K)t_{H,K}^2.
\end{align*}
For each coline $K\in\Co(N)$ and pair $\{H,H'\}\subseteq\Hy_K(N)$,~\eqref{eq:vHK-split} gives $\langle v_{H|K}-v_{H'|K},\kappa_{N|K}\rangle=b_N(K)(g_H-g_{H'}+t_{H,K}-t_{H',K})$, so Cauchy--Schwarz against $\|\kappa_{N|K}\|^2=b_N(K)$ yields
\begin{align*}
  \|v_{H|K}-v_{H'|K}\|^2\ge b_N(K)(g_H-g_{H'}+t_{H,K}-t_{H',K})^2.
\end{align*}
Also, multiplying~\eqref{eq:tHK-row} by $-2g_H$ and summing over $H\in\Hy(N)$ gives
\begin{align*}
  -2\sum_{K\in\Co(N)}b_N(K)\sum_{H\in\Hy_K(N)}c_{H,K}g_Ht_{H,K}
  =-2\sum_{H\in\Hy(N)}g_H\sum_{K\lessdot H}c_{H,K}b_N(K)t_{H,K}=0.
\end{align*}
Substituting both lower bounds into~\eqref{eq:E0-decomp}, reordering the first sum by $K\in\Co(N)$, and adding this zero sum yields
\begin{align*}
  \mathcal D_N(v)
  &\ge\sum_{K\in\Co(N)}b_N(K)\Biggl[\sum_{\substack{H\in\Hy_K(N)\\c_{H,K}\ge2}}\frac{c_Hc_{H,K}}{c_{H,K}-1}t_{H,K}^2-2\sum_{H\in\Hy_K(N)}c_{H,K}g_Ht_{H,K}\\
  &\qquad\qquad\qquad+\sum_{\{H,H'\}\subseteq\Hy_K(N)}c_{H,K}c_{H',K}(g_H-g_{H'}+t_{H,K}-t_{H',K})^2\Biggr].
\end{align*}

Applying \Cref{lem:one-coline} to each coline $K\in\Co(N)$ with $u_H=g_H$ and $t_H=t_{H,K}$ gives
\begin{align}\label{eq:E0-g-bound}
  \mathcal D_N(v)\ge\sum_{K\in\Co(N)}b_N(K)\left[\sum_{H\in\Hy_K(N)}(d_K+c_{H,K}-1)g_H^2-\frac{d_K-1}{h_K-1}\left(\sum_{H\in\Hy_K(N)}g_H\right)^2\right].
\end{align}
Split $d_K+c_{H,K}-1=(d_K-1)+c_{H,K}$.
Summing the $c_{H,K}g_H^2$ part first over $K\lessdot H$ via $\sum_{K\lessdot H}c_{H,K}b_N(K)=|H|b_N(H)=(m_N-c_H)b_N(H)$ gives
\begin{align*}
  \sum_{K\in\Co(N)}b_N(K)\sum_{H\in\Hy_K(N)}c_{H,K}g_H^2
  =m_N\sum_{H\in\Hy(N)}b_N(H)g_H^2-\sum_{H\in\Hy(N)}c_Hb_N(H)g_H^2.
\end{align*}
Comparing with~\eqref{eq:Gamma-w-def} shows that the right-hand side of~\eqref{eq:E0-g-bound} equals
\begin{align*}
  \Gamma_N^{\mathrm{w}}(g)+m_N\sum_{H\in\Hy(N)}b_N(H)g_H^2-\frac{1}{b(N)}\left(\sum_{H\in\Hy(N)}c_Hb_N(H)g_H\right)^2.
\end{align*}
By \Cref{cor:hyperplane-positivity}\ref{it:hp-weighted}, $\Gamma_N^{\mathrm{w}}(g)\ge0$.
Since $b_N(H)g_H^2=\langle v_H,\kappa_{N|H}\rangle^2/b_N(H)$ and
\begin{align*}
  \sum_{H\in\Hy(N)}c_Hb_N(H)g_H=\sum_{H\in\Hy(N)}c_H\langle v_H,\iota_H^*\kappa_N\rangle=\langle s,\kappa_N\rangle,
\end{align*}
rearranging the definition of $\mathcal D_N(v)$ proves~\eqref{eq:compression}.
\end{proof}

\bibliographystyle{alpha}
\bibliography{refs}

\end{document}